\documentclass[11pt, a4paper]{article}

\usepackage[margin = 1in]{geometry}
\usepackage{palatino}
\usepackage[T1]{fontenc}

\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsfonts}
\usepackage{amsthm}
\usepackage{graphicx}
\usepackage{comment}
\usepackage{thm-restate}
\usepackage{hyperref}
\usepackage{cite}
\usepackage{enumerate}
\usepackage{tabularx}
\usepackage{array}
\usepackage{booktabs}
\usepackage{microtype}
\usepackage{environ}
\usepackage{url}
\usepackage{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta, positioning, calc, fit, backgrounds, shapes.geometric, decorations.pathreplacing}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\usepackage[linesnumbered,noend,ruled,vlined]{algorithm2e}
\SetKwInput{KwInput}{Input}
\SetKwInput{KwOutput}{Output}
\SetKw{KwTo}{to}
\SetKw{KwDownTo}{downto}

\usepackage[framemethod=tikz]{mdframed}
\newenvironment{wrapper}
{
    \smallskip
    \begin{center}
        \begin{minipage}{\linewidth}
            \begin{mdframed}[hidealllines=true, backgroundcolor=gray!18, leftmargin=0cm, innerleftmargin=0.4cm, innerrightmargin=0.4cm, innertopmargin=0.35cm, innerbottommargin=0.35cm, roundcorner=10pt]
                \centering
}
{
            \end{mdframed}
        \end{minipage}
    \end{center}
    \smallskip
}

\newcommand{\E}{\mathbb{E}}

\newcommand{\M}{\mathcal{M}}
\newcommand{\N}{\mathcal{N}}
\newcommand{\I}{\mathcal{I}}

\newcommand{\cB}{\mathcal{B}}

\newcommand{\cD}{\mathcal{D}}

\newcommand{\cP}{\mathcal{P}}

\newcommand{\bZ}{\mathbb{Z}}
\newcommand{\bR}{\mathbb{R}}
\newcommand{\bF}{\mathbb{F}}
\newcommand{\tO}{\widetilde{O}}
\newcommand{\eps}{\varepsilon}
\newcommand{\poly}{\mathrm{poly}}
\newcommand{\polylog}{\mathrm{polylog}}
\newcommand{\conv}{\mathrm{conv}}
\newcommand{\cc}{\mathrm{cc}}
\newcommand{\rk}{\mathrm{rk}}
\newcommand{\cl}{\mathrm{cl}}
\newcommand{\dist}{\mathrm{dist}}

\newcommand{\one}{\mathbf{1}}
\newcommand{\proj}{\Pi}

\hypersetup{
    colorlinks=true,
    linkcolor=blue!60!black,
    citecolor=green!45!black,
    urlcolor=blue!60!black
}

\title{Weighted Matroid Intersection in \texorpdfstring{$n^{1+o(1)}\sqrt{r}\log(W)$}{n\^{}\{1+o(1)\} sqrt(r) log(W)} Independence Queries}

\author{Prompter: Tatsuya Terao\thanks{
Research Institute for Mathematical Sciences, Kyoto University.
E-mail: ttatsuya@kurims.kyoto-u.ac.jp
}}

\date{}

\begin{document}

\maketitle

\begin{abstract}
We study the \emph{weighted matroid intersection} problem in the independence-oracle model: given two arbitrary matroids $\M_1 = (E, \I_1)$ and $\M_2 = (E, \I_2)$ on a common ground set $E$ of $n \ge 1$ elements together with integer weights $w_e \in [-W, W]$ ($W \ge 1$), the goal is to find a maximum-weight common independent set $I \in \I_1 \cap \I_2$.
Let $r = \max\{|I| : I \in \I_1 \cap \I_2\}$ denote the unweighted maximum intersection size (regardless of the weights); the algorithm is given neither $r$ nor a rank oracle, and accesses $\M_1, \M_2$ solely through independence queries.

We present a Las Vegas algorithm that solves exact weighted matroid intersection using $n^{1+o(1)}\sqrt{r}\log(W)$ expected independence queries.
\end{abstract}

\vspace{0.5em}
\begin{quotation}
\small
\noindent\textbf{Acknowledgments.}
All I did was have a brief conversation with ChatGPT~6.3 Astra.
On the day ChatGPT~6.3 Astra was released, it produced an $n r^{2/3 + o(1)}$ independence-query algorithm in one shot; I then tried prompting ChatGPT with Jo's preprint~\cite{jo2026faster} and Assadi, Bernstein, and Wrzos-Kaminska's preprint~\cite{assadi2026better} for a further speedup.
I have no intention of claiming these results as my own, of course, but I felt they might be meaningful to share, so I decided to make this manuscript publicly available.
If you cite this manuscript, there is no need to include my name (Tatsuya Terao) in the citation.
I would also welcome anyone writing a paper on this manuscript from a human understanding (though I am not sure if anyone would want to do so\ldots).
We note that this draft was prepared by ChatGPT and Gemini Neon.

\smallskip
\noindent I also obtained a Lean formalization, though as I am not familiar with Lean, I am not confident whether it has been formalized correctly.
\end{quotation}

\thispagestyle{empty}
\newpage
\setcounter{page}{1}

% ============================================================================
% introduction.tex
% ============================================================================
\section{Introduction} \label{sec:intro}

Matroid intersection is one of the cornerstones of combinatorial optimization.
Given two matroids $\M_1 = (E, \I_1)$ and $\M_2 = (E, \I_2)$ on a common ground set $E$ of $n = |E| \ge 1$ elements, the \emph{unweighted (cardinality) matroid intersection} problem asks for a common independent set $I \in \I_1 \cap \I_2$ of maximum size $r = \max\{|J| : J \in \I_1 \cap \I_2\}$.
In the \emph{weighted matroid intersection} problem, each element $e \in E$ also carries an integer weight $w_e$ with $|w_e| \le W$ ($W \ge 1$), and the goal is to find a common independent set $I \in \I_1 \cap \I_2$ maximizing $w(I) = \sum_{e \in I} w_e$.
This framework simultaneously generalizes bipartite matching, arborescences in directed graphs, rainbow spanning trees, and linear-algebraic intersection problems.

Because arbitrary matroids have doubly exponential description size, algorithms for general matroid intersection are studied in oracle models.
The most standard and weakest of these is the \emph{independence-oracle model}, where a single query tests whether a given subset $S \subseteq E$ belongs to $\I_1$ or to $\I_2$.
A stronger model provides a \emph{rank oracle}, which returns the rank $\rk_{\M_i}(S) = \max\{|I| : I \subseteq S,\ I \in \I_i\}$ in a single query.
Throughout this paper, we work strictly in the independence-oracle model: the algorithm is given neither a rank oracle nor prior knowledge of $r$.

\subparagraph*{Prior work on matroid intersection in oracle models.}
Edmonds~\cite{edmonds1970submodular, edmonds1979matroid} gave the first polynomial-time algorithm for matroid intersection along with its foundational min--max characterization and polytopal description, using $O(n r^2)$ independence queries in the unweighted case; Frank~\cite{frank1981weighted} and Brezovec, Cornu\'ejols, and Glover~\cite{brezovec1986two} established $O(n r^2)$ independence-query bounds for exact weighted matroid intersection (with arbitrary real weights).
Cunningham~\cite{cunningham1986improved} broke the cubic barrier for unweighted matroid intersection, obtaining an $O(n r^{3/2})$ independence-query exact algorithm (and an $O(nr/\eps)$ algorithm for $(1-\eps)$-approximation) by finding shortest augmenting paths in blocking phases.

For nearly three decades, $O(n r^{3/2})$ remained the best independence-query bound for exact unweighted matroid intersection, and $O(n r^2)$ remained best for exact weighted matroid intersection with large weights.
Lee, Sidford, and Wong~\cite{lee2015faster} initiated a wave of modern improvements by applying fast cutting-plane methods to achieve $\tO(n^2 \log(nW))$ independence queries (and $\tO(nr \log(nW))$ rank queries) for exact weighted matroid intersection.\footnote{Throughout the paper, $\tO(\cdot)$ suppresses polylogarithmic factors in $n$.}
For weighted matroid intersection with small integer weights or $(1-\eps)$-approximation, Huang, Kakimura, and Kamiyama~\cite{huang2019exact} gave an $O(n r^{3/2} W)$ exact algorithm and an $O(n r^{3/2} \eps^{-1} \log r)$ approximation algorithm, while Chekuri and Quanrud~\cite{chekuri2016fast} obtained an $O(n r \eps^{-2} \log^2(1/\eps))$ independence-query $(1-\eps)$-approximation.

In the unweighted case, Chakrabarty, Lee, Sidford, Singla, and Wong~\cite{chakrabarty2019faster} and Nguy\~{\^e}n~\cite{nguyen2019note} improved the independence-query bound to $\tO(nr)$, while~\cite{chakrabarty2019faster} achieved $\tO(n\sqrt{r})$ queries in the stronger \emph{rank-oracle} model (together with an $\tO(n^{3/2}/\eps^{3/2})$ independence-query $(1-\eps)$-approximation).
Subsequently, Blikstad, van den Brand, Mukhopadhyay, and Nanongkai~\cite{blikstad2021breaking_STOC} broke the quadratic $O(n^2)$ barrier for exact unweighted matroid intersection, obtaining $\tO(n^{6/5} r^{3/5})$ (and $\tO(n^{9/5})$ worst-case) independence queries, and Blikstad~\cite{blikstad2021breaking_ICALP} broke the $\tO(nr)$ barrier across \emph{all} ranks $r$, giving an $\tO(n r^{3/4})$ exact algorithm and an $\tO(n\sqrt{r}/\eps)$ $(1-\eps)$-approximation.

In recent years, rapid progress has occurred on exact, approximate, and weighted matroid intersection.
For exact unweighted matroid intersection, Jo~\cite{jo2026faster} very recently broke Blikstad's $\tO(n r^{3/4})$ barrier to obtain a Las Vegas algorithm using $O(n r^{2/3}\log n)$ independence queries in expectation and with high probability (and also improved the rank-oracle bound of~\cite{chakrabarty2019faster} to $O(n\sqrt{r})$ deterministic and $O(n\sqrt{r}/\sqrt{\log r})$ expected Las Vegas queries, while achieving $\tO(n^{7/11})$ independence rounds and $\tO(\sqrt{n})$ rank rounds in parallel, extending to integer weights with a $\log W$ factor in~\cite[Section~12]{jo2026faster}).
For approximate unweighted matroid intersection, Quanrud~\cite{quanrud2024adaptive} obtained $\tO(n/\eps + r^{3/2}/\eps^3)$ independence queries via adaptive sparsification, and Blikstad and Tu~\cite{blikstad2025efficient} introduced a batch-update auction framework achieving $\tO(n/\eps + r/\eps^5)$ randomized independence queries (along with sublinear-round exact parallel algorithms).
For deterministic nearly-linear independence-query approximations, Terao~\cite{terao2025deterministic} gave an $O(n/\eps + r\log r)$-query $(2/3 - \eps)$-approximation for unweighted matroid intersection, and Huang and Kobayashi~\cite{huang2026auction} gave the first deterministic near-linear independence-query $(1 - \eps)$-approximation for unweighted matroid intersection using $O(n\eps^{-2}\log r)$ queries via an auction framework (see also the submitted manuscript of Huang, Kobayashi, and Terao~\cite{huang2027auction}, which achieves deterministic $(1 - \eps)$-approximation for weighted matroid intersection as well using $O(n\eps^{-2}\log^2 n)$ independence queries).
For \emph{exact} weighted matroid intersection, Tu~\cite{tu2022subquadratic} obtained the first subquadratic bound of $\tO(n r^{3/4} \log W)$ in the \emph{rank-oracle} model; in the weaker \emph{independence-oracle} model, Ene and Nguy\~{\^e}n~\cite{ene2026faster} recently gave a randomized scaling algorithm using $\tO(nr \log W)$ independence queries.

Despite these advances, two fundamental barriers persisted in the independence-oracle model:
\begin{enumerate}[(1)]
    \item For exact \emph{unweighted} matroid intersection, no independence-query algorithm was known to break $O(n r^{2/3}\log n)$~\cite{jo2026faster} (improving upon $\tO(n r^{3/4})$~\cite{blikstad2021breaking_ICALP}), leaving a polynomial gap to the $O(n\sqrt{r})$ rank-oracle regime~\cite{chakrabarty2019faster, jo2026faster}.
    \item For exact \emph{weighted} matroid intersection, no independence-query algorithm was known to break $\tO(nr \log W)$~\cite{ene2026faster} at general ranks $r$ (or even $\tO(n^2 \log W)$~\cite{lee2015faster} without scaling to $r$), and even in the rank-oracle model the best bound stood at $\tO(n r^{3/4}\log W)$~\cite{tu2022subquadratic}.
\end{enumerate}

This state of affairs naturally raises the following question.

\vspace{-1mm}
\begin{wrapper}
Can exact weighted (and unweighted) matroid intersection be solved across every rank $r$ in $n^{1+o(1)}\sqrt{r+1}\log(2W)$ independence queries---without a rank oracle or prior knowledge of $r$?
\end{wrapper}
\vspace{-1mm}

\subsection{Our results} \label{subsec:results}

We answer this question affirmatively by giving a Las Vegas algorithm for exact weighted matroid intersection that achieves $n^{1+o(1)}\sqrt{r+1}\log(2W)$ expected independence queries at every rank $r$, together with a direct unweighted variant yielding $n^{1+o(1)}/\eps$ expected independence queries for $(1-\eps)$-approximation.

For precision and clarity, we make the subpolynomial factors hidden in $n^{1+o(1)}$ explicit throughout the paper by defining
\begin{equation} \label{eq:AB_def}
    A(n) = \exp\!\left(O\!\left(\sqrt{\log(2n)}\right)\right),
    \qquad
    B(n) = \exp\!\left(O\!\left((\log(2n))^{2/3}(\log\log(4n))^{1/3}\right)\right).
\end{equation}
Here and throughout, the implicit constants inside $A(n)$ and $B(n)$ may vary between occurrences and are absolute constants independent of $r$ and $W$.
All of our algorithms are \emph{Las Vegas}: whenever they terminate, they are deterministically guaranteed to output an exact optimal solution (or a certified $(1-\eps)$-approximate solution in the approximation variant), with randomness affecting only the query count and local computation time.

Our main theorem resolves exact weighted matroid intersection at every rank.

\begin{restatable}[Weighted matroid intersection]{theorem}{thmweighted} \label{thm:weighted}
Let $\M_1 = (E, \I_1)$ and $\M_2 = (E, \I_2)$ be arbitrary matroids on $n \ge 1$ common elements, given by independence oracles without a rank oracle or prior knowledge of $r = \max\{|I| : I \in \I_1 \cap \I_2\}$.
For arbitrary integer weights $w \in \bZ^E$ satisfying $|w_e| \le W$ ($W \ge 1$), there is a Las Vegas algorithm that finds a maximum-weight common independent set in
\begin{equation*}
    n B(n) \sqrt{r + 1} \log(2W) = n^{1+o(1)} \sqrt{r + 1} \log(2W)
\end{equation*}
expected independence queries, where $B(n) = \exp\bigl(O((\log(2n))^{2/3}(\log\log(4n))^{1/3})\bigr)$.
The expected local computation time is polynomial in the input bit length $n \log(2W)$ (with large constant exponents).
\end{restatable}

In the unit-weight case ($w_e = 1$ for all $e \in E$), Theorem~\ref{thm:weighted} immediately yields $n B(n) \sqrt{r} = n^{1+o(1)}\sqrt{r}$ expected independence queries for every $r \ge 1$, while $r = 0$ is handled by a single $O(n)$-query greedy scan.
We also present a direct unweighted variant (without weight scaling) that relies only on reachability rather than weighted distances in the completion phase, and cleanly isolates a $(1-\eps)$-approximation running in $n A(n)/\eps$ expected queries.

\begin{restatable}[Unweighted exact and approximate matroid intersection]{corollary}{corunweighted} \label{cor:unweighted}
In the independence-oracle model without a rank oracle or knowledge of $r$:
\begin{enumerate}[(i)]
    \item \emph{(Exact unweighted.)} A maximum-cardinality common independent set can be found by a Las Vegas algorithm in $n B(n) \sqrt{r} = n^{1+o(1)}\sqrt{r}$ expected independence queries for $r \ge 1$ (and $O(n)$ queries when $r = 0$), using only reachability (rather than general weighted distances) during completion.
    \item \emph{(Unweighted $(1-\eps)$-approximation.)} For any $0 < \eps < 1$, a common independent set of size at least $(1 - \eps) r$ can be found by a Las Vegas algorithm in $n A(n) / \eps = n^{1+o(1)} / \eps$ expected independence queries, where $A(n) = \exp\bigl(O(\sqrt{\log(2n)})\bigr)$.
\end{enumerate}
\end{restatable}

Notably, Corollary~\ref{cor:unweighted}(ii) achieves \emph{linear} dependence on $1/\eps$ with no dependence on $r$ (even when $r = \Theta(n)$), improving the $1/\eps$ dependence over the $\tO(n/\eps + r/\eps^5)$ randomized bound of~\cite{blikstad2025efficient} and the $O(n\eps^{-2}\log r)$ deterministic auction bound of Huang and Kobayashi~\cite{huang2026auction} (and~\cite{huang2027auction}) at the expense of the subpolynomial factor $A(n) = \exp(O(\sqrt{\log(2n)}))$ in place of $\polylog(n)$.
Moreover, for unweighted $(1-\eps)$-approximation, the capped-distance engine of Section~\ref{sec:capped_distances} is not needed at all (for $\eps \ge 1/n$; smaller $\eps < 1/n$ simply invoke the exact algorithm).

Table~\ref{tab:comparison} summarizes our bounds alongside selected previous independence-oracle results.

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.28}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{3.95cm} >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{4.25cm}@{}}
\toprule
\textbf{Problem (indep.\ oracle)} & \textbf{Selected previous bounds} & \textbf{This paper (Las Vegas)} \\
\midrule
Exact unweighted & $O(nr^{3/2})$~\cite{cunningham1986improved}; $\tO(nr)$~\cite{chakrabarty2019faster, nguyen2019note}; $\tO(n^{6/5}r^{3/5})$~\cite{blikstad2021breaking_STOC}; $\tO(nr^{3/4})$~\cite{blikstad2021breaking_ICALP}; $O(nr^{2/3}\log n)$~\cite{jo2026faster} & $n B(n)\sqrt{r} = n^{1+o(1)}\sqrt{r}$ ($r \ge 1$) (Cor.~\ref{cor:unweighted}(i)) \\
Exact weighted ($|w_e| \le W$) & $O(nr^2)$~\cite{brezovec1986two}; $\tO(n^2\log(nW))$~\cite{lee2015faster}; $O(nr^{3/2}W)$~\cite{huang2019exact}; $\tO(nr\log W)$~\cite{ene2026faster} & $n B(n)\sqrt{r+1}\log(2W) = n^{1+o(1)}\sqrt{r+1}\log(2W)$ (Thm.~\ref{thm:weighted}) \\
Unweighted $(1-\eps)$-approx. & $\tO(n\sqrt{r}/\eps)$~\cite{blikstad2021breaking_ICALP}; $\tO(n/\eps + r^{3/2}/\eps^3)$~\cite{quanrud2024adaptive}; $\tO(n/\eps + r/\eps^5)$~\cite{blikstad2025efficient}; $O(n\eps^{-2}\log r)$~\cite{huang2026auction, huang2027auction} & $n A(n)/\eps = n^{1+o(1)}/\eps$ (Cor.~\ref{cor:unweighted}(ii)) \\
\bottomrule
\end{tabularx}
\caption{Comparison of selected previous independence-oracle query bounds and our results. Here $n = |E|$ is the ground-set size, $r = \max\{|I| : I \in \I_1 \cap \I_2\}$ is the unweighted maximum intersection size, $W \ge 1$ bounds $|w_e|$, $A(n) = \exp(O(\sqrt{\log(2n)}))$, and $B(n) = \exp(O((\log(2n))^{2/3}(\log\log(4n))^{1/3}))$.}
\label{tab:comparison}
\end{table}

\subsection{Additional related work} \label{subsec:related_work}

Our algorithm draws inspiration from and connects four distinct lines of recent research:
\begin{itemize}
    \item \emph{Weighted exchange graphs and weighted completion.}
    Our exact completion phase (Section~\ref{sec:completion}) operates on the two-layer weighted exchange graph of Jo~\cite[Section~12]{jo2026faster} and follows the weighted completion paradigm of Blikstad and Tu~\cite{blikstad2025efficient}, generalizing Frank's weight-splitting optimality framework~\cite{frank1981weighted}.
    A key new ingredient in our completion phase is that the price-displacement bound from integral price splitting yields an a priori \emph{polynomial} shortest-path distance cap $M = k + 2k(H+1)$ that is completely independent of $W$, even though individual prices and arc lengths can be as large as $\Theta(W \cdot \poly(n))$.
    \item \emph{Semi-streaming load balancing and approximate intersection.}
    The approximation perspective underlying our fractional-difference and price-splitting formulation was motivated by the matching and load-balancing work of Assadi, Bernstein, and Wrzos-Kaminska~\cite[Sections~3.3 and~5]{assadi2026better}.
    \item \emph{DAG projections for directed distances.}
    Our exact capped-distance algorithm in the one-sided bipartite row-test model (Section~\ref{sec:capped_distances}) adapts the distance-projection method of Haeupler, Jiang, and Saranurak~\cite{haeupler2026dag}.
    Crucially, we show that both forward and reverse relaxations of directed bipartite layers with separable arc lengths $\alpha(u) + \beta(v)$ can be executed in $O(\log(2n))$ row tests per participating vertex, allowing the entire recursive circuit-projection and deterministic-cut hierarchy to be implemented directly in the independence-oracle model without ever materializing the dense exchange graph.
    \item \emph{Continuous and kinetic methods for matroid optimization.}
    Continuous optimization over matroid polytopes has played a major role in faster matroid intersection algorithms since~\cite{lee2015faster, chakrabarty2019faster}.
    In contrast to cutting-plane or interior-point approaches, our integral price-splitting engine (Sections~\ref{sec:price_splitting_proof}--\ref{sec:proximal}) uses a $b$-ary random-bonus tree paired with dyadic random walks to construct smoothed matroid support functions whose subgradients can be evaluated via nested-minor variance reduction at a cost scaling with $n$ rather than $nr$, even at small rank $k$.
\end{itemize}

\subsection{Organization of the paper} \label{subsec:organization}

Section~\ref{sec:preliminaries} fixes notation, recalls matroid support functions, optimal-face matroids, and critical-price gap identities, and verifies that every minor/direct-sum/truncation oracle call used in the paper reduces to at most one input independence query.
Section~\ref{sec:overview} gives a self-contained technical overview of all algorithmic and analytical ingredients, including conceptual figures explaining how the square-root rank bound emerges.
Section~\ref{sec:reduction} presents the padding and bit-scaling reduction at a single weight bit, states the Integral Price-Splitting Lemma (Lemma~\ref{lem:price_splitting}), and sets up the fractional-difference invariant.
Section~\ref{sec:forest} turns a small fractional difference into two actual optimal bases via $\bF_2$ cycle-space halving on the bipartite optimal-face multigraph and linear-query leaf peeling on the resulting forest.
Section~\ref{sec:completion} states the Capped-Distances Lemma (Lemma~\ref{lem:capped_distances}), executes exact completion via simultaneous exchanges in Jo's weighted exchange graph to prove Theorem~\ref{thm:weighted}, and derives the direct unweighted algorithms of Corollary~\ref{cor:unweighted}.

The remaining four sections prove our two technical lemmas in full detail.
Section~\ref{sec:price_splitting_proof} proves Lemma~\ref{lem:price_splitting} via multi-scale smoothed averaging, the common circular-gap rounding shift, Las Vegas verification, and exact finite rational arithmetic.
Section~\ref{sec:kinetic} constructs and analyzes the dyadic random walks (proving the uniform near-tie count bound) and the $b$-ary perturbation tree for small rank (proving the Snapshot Lemma).
Section~\ref{sec:proximal} implements the single-scale proximal optimization step by sampling nested minors with variance reduction, completing the proof of Lemma~\ref{lem:price_splitting}.
Finally, Section~\ref{sec:capped_distances} proves the Distance Theorem (and hence Lemma~\ref{lem:capped_distances}) via DAG-projection circuits and deterministic middle-third cuts.
Standard matroid definitions are collected in Appendix~\ref{appendix:matroids} for completeness.

% ============================================================================
% preliminaries.tex
% ============================================================================
\section{Preliminaries} \label{sec:preliminaries}

In this section, we establish our notation, oracle model, optimal-face matroid characterization, critical-price threshold identities, and oracle-accounting conventions.
Standard definitions of matroids, circuits, rank, and minors are reviewed in Appendix~\ref{appendix:matroids}.

\subparagraph*{Notation and query model.}
Throughout the paper, $\log$ denotes the base-$2$ logarithm ($\log_2$), and $\ln$ denotes the natural logarithm.
For a positive integer $N$, we write $[N] = \{1, \dots, N\}$.
For a finite ground set $E$ and a subset $X \subseteq E$, we identify $X$ with its incidence vector $\chi_X \in \{0, 1\}^E$ when convenient, and for a vector $a \in \bR^E$ we write $a(X) = \sum_{e \in X} a_e = a \cdot \chi_X$.
For vectors $x, y \in \bR^E$, $x \cdot y = \sum_{e \in E} x_e y_e$ denotes the Euclidean inner product, $\|x\|_1 = \sum_{e \in E} |x_e|$, $\|x\|_2 = (\sum_{e \in E} x_e^2)^{1/2}$, and $\|x\|_\infty = \max_{e \in E} |x_e|$.
For two sets $X, Y$, $X \triangle Y = (X \setminus Y) \cup (Y \setminus X)$ denotes their symmetric difference, and $X - x + y$ abbreviates $(X \setminus \{x\}) \cup \{y\}$.
We say that a parameter $0 < \sigma \le 1/2$ has \emph{polynomial inverse precision} (relative to the local ground-set size $m$) if $1/\sigma \le m^{O(1)}$.

We are given two matroids $\M_1 = (E, \I_1)$ and $\M_2 = (E, \I_2)$ on a common ground set $E$ of size $n \ge 1$.
A single \emph{independence query} specifies $i \in \{1, 2\}$ and a subset $S \subseteq E$, and asks whether $S \in \I_i$.
We write $r = \max\{|I| : I \in \I_1 \cap \I_2\}$ for the unweighted maximum common independent set size, regardless of the element weights $w_e$.
Neither $r$ nor a rank oracle is given to the algorithm.
All algorithms we design are \emph{Las Vegas}: every termination is deterministically certified to return a valid optimal (or $(1-\eps)$-approximate) answer, and our query and local-work bounds hold in expectation.

\subparagraph*{Support functions, base polytopes, and optimal-face matroids.}
For a matroid $\M = (E, \I)$ of rank $k$ and a score vector $a \in \bR^E$, let
\begin{equation*}
    h_\M(a) = \max_{X \text{ basis of } \M} a(X)
\end{equation*}
denote its \emph{basis support function}, and let
\begin{equation*}
    P_\M(a) = \conv\bigl\{\chi_X : X \text{ is a basis of } \M \text{ with } a(X) = h_\M(a)\bigr\} \subseteq [0, 1]^E
\end{equation*}
denote the convex hull of the incidence vectors of all $a$-maximizing bases of $\M$ (the \emph{optimal face} of the base polytope $P_\M := P_\M(0)$ in direction $a$).
For two input matroids $\M_1, \M_2$, we abbreviate $h_{\M_i}$ to $h_i$.
For two sets $U, V \subseteq \bR^E$, their Minkowski difference is $U - V = \{u - v : u \in U,\ v \in V\}$.

Given a score vector $a \in \bR^E$, partition $E$ into its distinct score level sets $E_1, E_2, \dots, E_q$ ordered by strictly decreasing score values $v_1 > v_2 > \dots > v_q$ (so $a_e = v_j$ for every $e \in E_j$).
Define the \emph{optimal-face matroid} $\M[a]$ on the same ground set $E$ as the direct sum
\begin{equation} \label{eq:opt_face_def}
    \M[a] = \bigoplus_{j = 1}^{q} \bigl(\M / (E_1 \cup \cdots \cup E_{j - 1})\bigr)\big|_{E_j},
\end{equation}
where $\M / C$ denotes contraction of $C$ and $\N|_{S}$ denotes restriction to $S$ (deleting $E \setminus S$).
Even rank-zero blocks are retained as components of the direct sum whenever $E_j \neq \emptyset$.

\begin{lemma}[Greedy prefix saturation] \label{lem:prefix_saturation}
For any matroid $\M = (E, \I)$ and score vector $a \in \bR^E$, the bases of $\M[a]$ are precisely the bases of $\M$ maximizing $a(X)$.
Moreover, for any nondecreasing function $\phi : \bR \to \bR$ applied coordinatewise to $a$, every basis of $\M[a]$ is also a basis of $\M[\phi(a)]$.
\end{lemma}

\begin{proof}
Let $E_{\le j} = E_1 \cup \cdots \cup E_j$ for $1 \le j \le q$ (with $E_{\le 0} = \emptyset$).
For every $e \in E$, we can write $a_e = v_q + \sum_{j = 1}^{q - 1} (v_j - v_{j + 1}) \one[e \in E_{\le j}]$, where $v_j - v_{j + 1} > 0$.
Hence, for any basis $X$ of $\M$ (of cardinality $k = \rk_\M(E)$),
\begin{equation*}
    a(X) = k v_q + \sum_{j = 1}^{q - 1} (v_j - v_{j + 1}) |X \cap E_{\le j}|.
\end{equation*}
Every basis $X$ satisfies $|X \cap E_{\le j}| \le \rk_\M(E_{\le j})$ for all $j$, and the greedy basis obtained by scanning $E_1, \dots, E_q$ in order attains equality for every $j$ simultaneously.
Because each coefficient $v_j - v_{j + 1}$ is strictly positive, a basis $X$ of $\M$ maximizes $a(X)$ if and only if $|X \cap E_{\le j}| = \rk_\M(E_{\le j})$ for every $j \in [q]$.
Equivalently, $X \cap E_{\le j - 1}$ is a basis of $\M|_{E_{\le j - 1}}$ and $(X \cap E_{\le j - 1}) \cup (X \cap E_j)$ is a basis of $\M|_{E_{\le j}}$ for each $j$, which by definition of contraction holds if and only if $X \cap E_j$ is a basis of $(\M / E_{\le j - 1})|_{E_j}$ for every $j \in [q]$---that is, $X$ is a basis of $\M[a]$.

For the second assertion, applying a nondecreasing map $\phi$ coordinatewise can only merge consecutive score levels of $a$, so every prefix of score levels of $\phi(a)$ is a prefix $E_{\le j}$ of score levels of $a$.
Hence any basis maximizing $a$ attains maximum rank on every prefix of levels of $\phi(a)$, and thus maximizes $\phi(a)$.
\end{proof}

Observe also that optimizing a linear score over a direct sum $\M = \bigoplus_r \N_r$ separates completely over its blocks: $\M[c] = \bigoplus_r \N_r[c|_{E(\N_r)}]$.

\subparagraph*{Critical prices and the basis-exchange pairing.}
Let $\M = (E, \I)$ be a matroid on $|E| = n$ elements and let $z \in \bR^E$ be a score vector.
For every element $i \in E$ that is neither a loop nor a coloop of $\M$, define its \emph{critical price} (or \emph{threshold}) as
\begin{equation} \label{eq:critical_price}
    q_i(z_{-i}) = \max_{\substack{C \text{ circuit of } \M \\ i \in C}} \;\min_{j \in C \setminus \{i\}} z_j,
\end{equation}
where $z_{-i}$ denotes the restriction of $z$ to $E \setminus \{i\}$.
For loops and coloops we adopt the convention that their critical gap is $+\infty$.
The next lemma collects the fundamental properties of $q_i$ and the single-exchange characterization of the critical gap $|z_i - q_i(z_{-i})|$.

\begin{lemma}[Critical prices and basis-exchange pairing] \label{lem:critical_price_gap}
Let $\M = (E, \I)$ be a matroid with score vector $z \in \bR^E$.
\begin{enumerate}[(i)]
    \item \emph{(Basis-exchange pairing.)} For any two bases $B, B'$ of $\M$, there exists a bijection $\pi : B \setminus B' \to B' \setminus B$ such that $B - x + \pi(x)$ is a basis of $\M$ for every $x \in B \setminus B'$.
    In particular, a basis $B$ maximizes $z$ if and only if $z_x \ge z_y$ for every valid single exchange $B - x + y$.
    \item \emph{(Threshold behavior and Lipschitz continuity.)} For any non-loop, non-coloop element $i \in E$, the function $q_i(z_{-i})$ is $1$-Lipschitz in the $\ell_\infty$ norm.
    If $z_i > q_i(z_{-i})$, then $i$ belongs to every $z$-maximizing basis; if $z_i < q_i(z_{-i})$, then $i$ is excluded from every $z$-maximizing basis.
    When all coordinates of $z_{-i}$ are distinct, $q_i(z_{-i})$ equals $z_{j^*}$ for a unique element $j^* \neq i$, and the witnessing index $j^*$ is locally constant in a neighborhood of $z_{-i}$.
    \item \emph{(Gap identity.)} For any $z$-maximizing basis $B$ and any non-loop, non-coloop element $i \in E$, the gap $|z_i - q_i(z_{-i})|$ equals both the minimum loss $h_\M(z) - z(B')$ over all bases $B'$ with $\one[i \in B'] \neq \one[i \in B]$, and the minimum loss $z_x - z_y$ over all single exchanges $B - x + y$ changing the membership status of $i$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(i)} Consider the bipartite graph between $B \setminus B'$ and $B' \setminus B$ having an edge $(x, y)$ whenever $B - x + y$ is a basis---equivalently, whenever $x$ lies in the fundamental circuit $C(B, y)$ of $y$ in $B$.
For any subset $Y \subseteq B' \setminus B$, let $N(Y) \subseteq B \setminus B'$ be its neighborhood.
Every $y \in Y$ is spanned by $C(B, y) \setminus \{y\} \subseteq N(Y) \cup (B \cap B')$, so $Y \cup (B \cap B') \subseteq \cl_\M(N(Y) \cup (B \cap B'))$.
Since $Y \cup (B \cap B') \subseteq B'$ is independent,
\begin{equation*}
    |Y| + |B \cap B'| \le \rk_\M\bigl(N(Y) \cup (B \cap B')\bigr) \le |N(Y)| + |B \cap B'|,
\end{equation*}
so $|N(Y)| \ge |Y|$.
Since $|B \setminus B'| = |B' \setminus B|$, Hall's marriage theorem yields the desired bijection $\pi$.
Consequently, for any basis $B'$, $z(B) - z(B') = \sum_{x \in B \setminus B'} (z_x - z_{\pi(x)})$, which is nonnegative whenever every single exchange valid in $B$ has $z_x \ge z_y$.

\emph{(ii)} Both $\min$ and $\max$ over coordinates are $1$-Lipschitz in $\ell_\infty$, so $q_i$ is $1$-Lipschitz in $\ell_\infty$.
Run the greedy algorithm in nonincreasing order of $z$ (breaking ties arbitrarily): greedy accepts $i$ if and only if $i$ is not spanned by elements processed before $i$.
If $z_i > q_i(z_{-i})$, then every circuit $C \ni i$ contains some $j \in C \setminus \{i\}$ with $z_j < z_i$, which must be processed strictly after $i$; hence $i$ is never spanned by its predecessors and belongs to every maximizing basis.
If $z_i < q_i(z_{-i})$, then some circuit $C \ni i$ satisfies $z_j > z_i$ for all $j \in C \setminus \{i\}$, so $C \setminus \{i\}$ precedes $i$ in every maximizing order and spans $i$; hence $i$ is excluded from every maximizing basis.
At distinct scores $z_{-i}$, the maximin~\eqref{eq:critical_price} equals a unique coordinate $z_{j^*}$, and since the strict linear order of $z_{-i}$ is invariant in a small neighborhood, $j^*$ is locally constant.

\emph{(iii)} Let $h_1 = \max_{B' \ni i} z(B')$ and $h_0 = \max_{B' \not\ni i} z(B')$ (both finite because $i$ is neither a loop nor a coloop).
Varying the $i$-th coordinate to $t \in \bR$ while fixing $z_{-i}$, the maximum weight of a basis containing $i$ is $h_1 - z_i + t$, while the maximum weight of a basis avoiding $i$ remains $h_0$.
By~(ii), $h_1 - z_i + t > h_0$ for all $t > q_i(z_{-i})$ and $h_1 - z_i + t < h_0$ for all $t < q_i(z_{-i})$.
Continuity at $t = q_i(z_{-i})$ forces $h_1 - z_i + q_i(z_{-i}) = h_0$, so $h_1 - h_0 = z_i - q_i(z_{-i})$.
Since $h_\M(z) = \max\{h_1, h_0\}$, the least loss over all bases changing the status of $i$ is $\max\{h_1, h_0\} - \min\{h_1, h_0\} = |h_1 - h_0| = |z_i - q_i(z_{-i})|$.

To attain this loss by a single exchange from a fixed $z$-maximizing basis $B$, let $B'$ be a basis changing the status of $i$ with $z(B) - z(B') = |z_i - q_i(z_{-i})|$, and let $\pi : B \setminus B' \to B' \setminus B$ be the pairing from~(i).
Every pair $(x, \pi(x))$ has nonnegative loss $z_x - z_{\pi(x)} \ge 0$, and their sum is $z(B) - z(B') = |z_i - q_i(z_{-i})|$.
Because $i \in B \triangle B'$, there is a unique pair $(x^*, \pi(x^*))$ containing $i$ (either $i = x^*$ or $i = \pi(x^*)$).
The single exchange $B - x^* + \pi(x^*)$ changes the status of $i$, so its loss is at least $|z_i - q_i(z_{-i})|$ and at most the sum $|z_i - q_i(z_{-i})|$, hence exactly $|z_i - q_i(z_{-i})|$.
\end{proof}

\subparagraph*{Oracle accounting for derived matroids.}
Throughout the paper, we work with matroids derived from $\M_1$ and $\M_2$ by four operations: adding free dummy elements, truncating to a fixed rank $k$, forming direct sums of optimal-face blocks, and taking minors (contracting a subset of a known independent set and deleting arbitrary elements).
We record once and for all why every independence test in our algorithms reduces to at most one query to an input oracle.

\begin{lemma}[Insertion oracle reduction] \label{lem:oracle_accounting}
Suppose a matroid $\N$ is built from an input matroid $\M$ on $E$ by adding free dummy elements $D$, truncating to rank $k$, and inductively applying direct sums, deletions, and contractions in which each contracted set is stored via a known independent basis of that contracted set.
Then every \emph{insertion query}---asking whether $S \cup \{e\} \in \I(\N)$ given a known independent set $S \in \I(\N)$ and an element $e \notin S$---can be answered using at most one independence query to $\M$.
\end{lemma}

\begin{proof}
We proceed by structural induction on the operations creating $\N$.
\begin{itemize}
    \item \emph{Free dummies and truncation.} For $\N = (\M \oplus U_{|D|,|D|})|_k$ and known $S \in \I(\N)$, $S \cup \{e\} \in \I(\N)$ holds if and only if $|S| < k$ and (when $e \in E$) $(S \cap E) \cup \{e\} \in \I(\M)$.
    The size check costs zero queries, a dummy element $e \in D$ costs zero queries, and $e \in E$ costs one query to $\M$.
    \item \emph{Direct sum.} If $\N = \bigoplus_r \N_r$ and $e$ lies in block $\N_r$, then $S \cup \{e\} \in \I(\N)$ if and only if $(S \cap E(\N_r)) \cup \{e\} \in \I(\N_r)$, where $S \cap E(\N_r) \in \I(\N_r)$ is known independent.
    \item \emph{Deletion.} Restricting to a subset simply restricts the labels tested, without adding queries.
    \item \emph{Contraction.} If $\N = \N' / C$ and we store a basis $B_C$ of $C$ in $\N'$, then for known $S \in \I(\N)$ we know $S \cup B_C \in \I(\N')$, and $S \cup \{e\} \in \I(\N)$ if and only if $(S \cup B_C) \cup \{e\} \in \I(\N')$, reducing to a single insertion query in $\N'$.
\end{itemize}
By induction, every insertion query into $\N$ requires at most one query to $\M$.
\end{proof}

Crucially, every single oracle call in our entire paper---greedy scans, optimal-face prefix scans, tree-pruning scans, circuit-vs-subset tests $(B \setminus U) + y \in \I$ (where $B \setminus U \subseteq B$ is a known independent subset of a basis $B$), and basis verification by consecutive intersections---is an insertion into a known independent set.
Moreover, when splitting a block $\N$ into optimal-face minors $\N[a']$, a single greedy scan over $E(\N)$ in nonincreasing order of $a'$ supplies a basis $B_{\le j}$ for every contracted prefix $E_1 \cup \cdots \cup E_j$ simultaneously at a total cost of $|E(\N)|$ queries (hence at most $m$ queries across all blocks per refinement).

% ============================================================================
% overview.tex
% ============================================================================
\section{Technical Overview} \label{sec:overview}

In this section, we present a self-contained overview of the algorithmic and structural ideas behind Theorem~\ref{thm:weighted} and Corollary~\ref{cor:unweighted}.
Our algorithm processes the binary representation of the integer weights from most significant bit to least significant bit over $\lceil \log(W + 1) \rceil$ scaling phases.
After an initial $O(n)$-query greedy scan that determines a rank estimate $k \in [r, 2r]$ and pads both matroids to equal rank $k$ on $m = n + k \le 2n$ elements, the entire problem reduces to restoring an exact primal--dual invariant across a single weight bit.

\subparagraph*{Why the square root $\sqrt{r}$ appears.}
At a single weight bit, we balance two complementary tasks controlled by a precision parameter $\tau \in (0, 1)$:
\begin{enumerate}[(1)]
    \item \emph{Approximate primal--dual alignment via integral price splitting.}
    Compute integral prices $a, b$ summing \emph{exactly} to the current bit-prefix weights $u$, together with two bases $A, B$ maximizing $a$ in $\M_1$ and $b$ in $\M_2$, respectively, that disagree on only $O(\tau r)$ elements ($k - |A \cap B| = O(\tau r)$).
    We accomplish this using $O(\log^2(2n))$ calls to an \emph{integral price-splitting} primitive (Lemma~\ref{lem:price_splitting}), each costing $n A(n)/\tau$ expected queries.
    \item \emph{Exact completion via capped distances.}
    Starting from the optimal pair $(A, B)$, iteratively remove disagreement pairs $(A \setminus B, B \setminus A)$ one by one via simultaneous exchanges along shortest paths in the weighted exchange graph of Jo~\cite[Section~12]{jo2026faster}, updating the prices $(a, b)$ by shortest-path potentials while preserving $a + b = u$.
    Each augmentation takes $n B(n)$ expected queries via a new \emph{capped-distances} primitive (Lemma~\ref{lem:capped_distances}).
\end{enumerate}
The total expected query cost at a single weight bit is therefore $O(\log^2(2n)) \cdot n A(n)/\tau + O(\tau r) \cdot n B(n)$.
Choosing $\tau = \Theta(1/\sqrt{r + 1})$ balances the two rank-dependent terms, yielding $n B(n) \sqrt{r + 1}$ expected queries per bit (absorbing polylogarithmic factors and $A(n)$ into $B(n)$).
Table~\ref{tab:one_bit_ops} summarizes the two operations at a single weight bit, and Figure~\ref{fig:pipeline} illustrates the full single-bit pipeline.

\begin{table}[htbp]
\centering
\small
\renewcommand{\arraystretch}{1.22}
\begin{tabular}{@{}lcc@{}}
\toprule
\textbf{Operation (at one weight bit)} & \textbf{Number of calls} & \textbf{Expected queries per call} \\
\midrule
Integral price splitting (Lemma~\ref{lem:price_splitting}) & $O(\log^2(2n))$ (in expectation) & $n A(n)\sqrt{r + 1}$ \\
Capped distances (Lemma~\ref{lem:capped_distances}) & $O(\sqrt{r + 1})$ & $n B(n)$ \\
\bottomrule
\end{tabular}
\caption{The two core operations executed at each bit of the weight-scaling algorithm. The first call count is in expectation and includes all optimal-face refinements and epoch retries.}
\label{tab:one_bit_ops}
\end{table}

\begin{figure}[t]
\centering
\begin{tikzpicture}[
    scale=0.84, transform shape,
    >=Stealth,
    box/.style={rectangle, draw=black!80, fill=blue!5, rounded corners=3pt, minimum height=1.05cm, align=center, font=\small, inner sep=6pt},
    engine/.style={rectangle, draw=green!50!black, fill=green!7, rounded corners=3pt, minimum height=0.72cm, align=center, font=\scriptsize, inner sep=4pt}
]
    \node[box, fill=gray!8] (in) at (0, 0) {Bit prefix $v$\\[-1pt]\scriptsize $(\bar{a}+\bar{b}=v,\, Z)$};
    \node[box] (ps) at (3.7, 0) {Price splitting\\[-1pt]\scriptsize $a+b=u$, $\|d'\|_1 \le \sigma k$};
    \node[box] (fr) at (7.9, 0) {Face refinement\\[-1pt]\scriptsize Forest $\Rightarrow A, B$\\[-1pt]\scriptsize $k - |A \cap B| \le O(\sqrt{k})$};
    \node[box] (ec) at (12.3, 0) {Exact completion\\[-1pt]\scriptsize $O(\sqrt{k})$ exchanges\\[-1pt]\scriptsize Cap $M = \poly(m)$};
    \node[box, fill=gray!8] (out) at (15.7, 0) {Next prefix $u$\\[-1pt]\scriptsize $(a'+b'=u,\, Z')$};

    \node[engine] (l1) at (5.8, -1.65) {Lemma~\ref{lem:price_splitting}: $O(\log^2(2m))$ calls, $m A(m)/\sigma$ queries each};
    \node[engine, draw=red!70!black, fill=red!6] (l2) at (12.3, -1.65) {Lemma~\ref{lem:capped_distances}: $O(\sqrt{k})$ calls, $m B(m)$ tests each};

    \draw[->, thick] (in) -- (ps);
    \draw[->, thick] (ps) -- (fr);
    \draw[->, thick] (fr) -- (ec);
    \draw[->, thick] (ec) -- (out);

    \draw[->, dashed, green!50!black] (l1.north) -- ++(0, 0.25) -| (ps.south);
    \draw[->, dashed, green!50!black] (l1.north) -- ++(0, 0.25) -| (fr.south);
    \draw[->, dashed, red!70!black] (l2.north) -- (ec.south);
\end{tikzpicture}
\caption{Single-bit reduction architecture. Starting from an integral split $\bar{a} + \bar{b} = v$ and common optimal basis $Z$, doubling and adding the next bit $\beta$ gives $u = 2v + \beta$. Lemma~\ref{lem:price_splitting} produces an integral split $a + b = u$ with a small fractional base difference $d'$; optimal-face cycle-space halving and forest leaf peeling extract actual optimal bases $A, B$ with $O(\sqrt{k})$ disagreements; and Lemma~\ref{lem:capped_distances} removes each disagreement using a weight-independent distance cap $M$.}
\label{fig:pipeline}
\end{figure}

We now highlight the five technical pillars that make this reduction work.

\subparagraph*{1. Integral price splitting and one common circular-gap shift (Sections~\ref{sec:reduction} and~\ref{sec:price_splitting_proof}).}
To apply optimal-face refinement and exact completion, the prices $a$ and $b$ on the two sides must be \emph{integers} satisfying $a + b = a_0 + b_0 = u$ \emph{exactly}.
Given starting integer scores $a_0, b_0$, a target fractional difference $d \in [-1, 1]^m$, and precision $\sigma$, Lemma~\ref{lem:price_splitting} returns either a negative certificate $p$ with $F(0) - F(p) + d \cdot p > k$ (where $F(p) = h_1(a_0 + p) + h_2(b_0 - p)$), or integral scores $a + b = a_0 + b_0$ with $\|a - a_0\|_\infty \le H + 1$ together with a vector $d' \in P_{\M_1}(a) - P_{\M_2}(b)$ satisfying $\|d' - d\|_1 \le \sigma k$, in $m A(m)/\sigma$ expected queries.

How do we obtain \emph{exact} integral prices $a, b$ whose optimal faces contain \emph{every} basis produced by our continuous optimization?
We run $J + 1 = O(\log(n/\sigma))$ stages of smoothed proximal optimization at geometrically shrinking perturbation scales $\gamma_j = 2^{-j - 1}$ and step radii $R_j = H \gamma_j$, re-centering the linear correction at each stage to the slope $g_{j - 1}$ of the previous stage's averaged supporting plane $L_{j - 1} \le f_{j - 1}$.
An inductive stage inequality bounds the approximation gap $E_j$ and the slope drift $\|g_j - g_{j - 1}\|_1 \le O(L k / H)$ at every stage, so the total slope drift $\|g_J - d\|_1 \le O(L J k / H) \le \sigma k$.
At the final stage $J$, every perturbed score vector used to generate a returned basis lies within $\ell_\infty$-distance $(H + K)\gamma_J \le 1/(16n)$ of the incoming center $c_1 = a_0 + p_{J - 1}$ (on side~$1$) or $c_2 = b_0 - p_{J - 1}$ (on side~$2$).
As shown in Figure~\ref{fig:rounding_and_forest}(a), we pick a single real shift $\xi \in [0, 1)$ at the midpoint of a largest circular gap among the $n$ breakpoints $\{-c_{1e} \bmod 1 : e \in E\}$ on $\bR / \bZ$, ensuring that every coordinate of $c_1 + \xi$---and hence also $c_2 - \xi$, because $c_1 + c_2 = u \in \bZ^n$---lies at distance at least $1/(2n) > 1/(16n)$ from every integer.
Setting $a = \lfloor c_1 + \xi \rfloor$ and $b = \lceil c_2 - \xi \rceil = u - a$, applying these monotone roundings to \emph{every} actual last-stage score vector yields the exact same integer pair $(a, b)$.
By greedy prefix saturation (Lemma~\ref{lem:prefix_saturation}), monotone rounding only merges score levels, so every last-stage maximizing basis remains maximizing for $(a, b)$, proving $d' = g_J \in P_{\M_1}(a) - P_{\M_2}(b)$ deterministically!

\begin{figure}[t]
\centering
\begin{tikzpicture}[
    scale=0.92, transform shape,
    >=Stealth,
    vtx/.style={circle, draw=black, fill=white, inner sep=1.7pt, minimum size=5.5pt},
    lbl/.style={font=\small}
]
% (a) Circular gap rounding shift
\begin{scope}[xshift=0cm, yshift=0cm]
    \draw[thick, black!75] (0, 0) circle (1.55);
    % Breakpoints -c_1e mod 1
    \foreach \ang/\lab in {25/{}, 55/{}, 95/{}, 140/{}, 240/{}, 290/{}, 340/{}} {
        \fill[blue!70!black] (\ang:1.55) circle (2.2pt);
    }
    % Largest gap between 140 and 240 -> midpoint 190
    \draw[very thick, green!50!black] (140:1.55) arc (140:240:1.55);
    \fill[red!75!black] (190:1.55) circle (3pt);
    \node[red!75!black, font=\small, left=5pt] at (190:1.55) {$\xi$};
    \draw[->, thick, red!75!black] (190:1.25) -- (190:1.48);

    % Margin arcs around xi
    \draw[thick, orange!80!black] (175:1.72) arc (175:205:1.72);
    \node[font=\scriptsize, text=black!75, align=center] at (0, 0) {$\bR/\bZ$\\[-1pt]gap $\ge 1/n$\\[-1pt]margin $\ge \frac{1}{2n}$};

    \node[font=\small] at (0, -2.25) {(a) Common shift $\xi$ on $\bR/\bZ$};
\end{scope}

% (b) Bipartite multigraph cycle-space halving -> forest
\begin{scope}[xshift=5.6cm, yshift=0cm]
    % Left: multigraph with cycles
    \node[vtx, fill=blue!15] (l1) at (0, 0.85) {};
    \node[vtx, fill=blue!15] (l2) at (0, -0.55) {};
    \node[vtx, fill=green!18] (r1) at (1.9, 0.85) {};
    \node[vtx, fill=green!18] (r2) at (1.9, -0.55) {};
    \draw[thick] (l1) to[bend left=18] (r1);
    \draw[thick] (l1) to[bend right=18] (r1);
    \draw[thick] (l1) -- (r2);
    \draw[thick] (l2) -- (r1);
    \draw[thick] (l2) -- (r2);
    \node[font=\scriptsize, text=black!70] at (0.95, -1.25) {$G$ ($\dim C(G) = s$)};

    % Arrow
    \draw[->, very thick, black!70] (2.5, 0.15) -- node[above=3pt, font=\scriptsize, align=center] {random $w \in \bF_2^m$\\[-1pt]$C(G') \subseteq w^\perp$} (4.9, 0.15);

    % Right: forest
    \node[vtx, fill=blue!15] (fl1) at (5.5, 1.05) {};
    \node[vtx, fill=blue!15] (fl2) at (5.5, 0.15) {};
    \node[vtx, fill=blue!15] (fl3) at (5.5, -0.75) {};
    \node[vtx, fill=green!18] (fr1) at (7.3, 0.9) {};
    \node[vtx, fill=green!18] (fr2) at (7.3, -0.3) {};
    \draw[thick] (fl1) -- (fr1);
    \draw[thick] (fl2) -- (fr1);
    \draw[thick] (fl2) -- (fr2);
    \draw[thick, red!75!black] (fl3) -- node[below right=-2pt, font=\scriptsize] {leaf $e$} (fr2);
    \node[font=\scriptsize, text=black!70] at (6.4, -1.25) {forest ($s = 0$)};

    \node[font=\small] at (3.7, -2.25) {(b) Optimal-face vertex splitting down to a forest};
\end{scope}
\end{tikzpicture}
\caption{Two geometric mechanisms in the reduction. (a) Placing $\xi$ at the midpoint of a largest circular gap among $\{-c_{1e} \bmod 1\}$ guarantees every last-stage perturbed score (within $1/(16n)$ of $c_i$) rounds identically to $a = \lfloor c_1 + \xi \rfloor$ and $b = \lceil c_2 - \xi \rceil = u - a$. (b) Each random-bit refinement splits direct-sum blocks of $\M_1[a], \M_2[b]$ and forces the bipartite cycle space into $w^\perp$ over $\bF_2$, reaching a forest in $O(\log^2(2m))$ calls where leaf peeling recovers an optimal common independent set.}
\label{fig:rounding_and_forest}
\end{figure}

\subparagraph*{2. From a small fractional difference to two actual bases (Section~\ref{sec:forest}).}
After obtaining $(a, b)$ and $d \in P_{\M_1}(a) - P_{\M_2}(b)$ with $\|d\|_1 \le \sigma k$, why do we keep only the \emph{difference} $d = x_1 - x_2$ rather than the individual fractional bases $x_1, x_2$?
Because for any two equal-rank fractional bases $x_1, x_2 \in [0, 1]^m$, their coordinatewise overlap satisfies the exact identity
\begin{equation*}
    \sum_{e \in E} \min(x_{1e}, x_{2e}) = k - \frac{1}{2}\|x_1 - x_2\|_1.
\end{equation*}
Thus we may replace both $x_1$ and $x_2$ completely during subsequent refinements while charging only the $\ell_1$ change in their difference $d$ to our error budget!

Represent the current optimal-face direct sums $\M_1[a], \M_2[b]$ as a bipartite multigraph $G$ whose left and right vertices are the nonempty direct-sum blocks on each side, and whose edges are the $m$ elements $e \in E$.
In one refinement step, we draw fresh i.i.d.\ fair bits $w \in \{0, 1\}^m$ and invoke Lemma~\ref{lem:price_splitting} on the current optimal-face matroids with $(a_0, b_0) = (w, 0)$ and current $d$, receiving integral scores $a' + b' = w$ and a new difference $d'$ with $\|d' - d\|_1 \le \sigma k$.
Splitting each block into its optimal-face minors shrinks the $\bF_2$-cycle space $C(G)$ (even edge sets of $G$).
Crucially, because $a'$ and $b'$ are \emph{integers} constant on each new block on their respective sides, summing $w_e = a'_e + b'_e$ over any even edge set of the refined graph gives an even integer, forcing $C(G_{\mathrm{new}}) \subseteq w^\perp$ over $\bF_2$!

To beat adaptivity across multiple refinements, we prove a purely combinatorial counting lemma: from a frozen graph $G$ with $s = \dim C(G) > 0$, \emph{all possible vertex splittings combined} produce at most $(2m)^{7s}$ distinct cycle subspaces (by peeling leaves/isolated vertices to the $2$-core, where degree-$\ge 3$ vertices have at most $6s$ incidences and degree-$2$ separations contribute at most $s$ basis equations $x_e = 0$).
Consequently, running $D = 32\lceil \log(2m) \rceil$ refinements in an epoch halves $s$ with probability $> 15/16$ via a union bound over all $(2m)^{7s}$ subspaces, even though later refinements depend adaptively on earlier answers!
Retrying failed epochs (and restoring the epoch input on failure) reaches a forest ($s = 0$) in at most $P = O(\log^2(2m))$ accepted calls, with final difference $\|d\|_1 \le P \sigma k$.
On a forest, joining thinned local independent-set distributions along tree edges shows there exists a common independent set of size at least $k - P \sigma k / 2$, and an elementary leaf-peeling algorithm finds a maximum one deterministically in at most $2m$ tests, which extends greedily to optimal bases $A, B$ satisfying $k - |A \cap B| \le P \sigma k / 2$.

\subparagraph*{3. Exact completion with a weight-independent distance cap (Section~\ref{sec:completion}).}
Given optimal bases $A, B$ for $(a, b)$ with $a + b = u$, we form Jo's weighted exchange graph~\cite[Section~12]{jo2026faster} with source $S = A \setminus B$, target $T = B \setminus A$, and two directed bipartite layers:
\begin{itemize}
    \item Layer~1: $x \to y$ of length $a_x - a_y \ge 0$ for $x \in A$, $y \notin A$ with $A - x + y$ a basis of $\M_1$;
    \item Layer~2: $x \to y$ of length $b_y - b_x \ge 0$ for $x \notin B$, $y \in B$ with $B - y + x$ a basis of $\M_2$.
\end{itemize}
In each layer, testing adjacency from a nonbasis element (row) to an arbitrary subset $U$ of the basis (columns) takes a single independence query ($(A \setminus U) + y \in \I_1$ or $(B \setminus U) + x \in \I_2$), and arc lengths separate cleanly into sender and receiver offsets.

A potential update $a' = a + z$, $b' = b - z$ with $z_x = \min(\delta, \dist(S, x))$ (where $\delta = \dist(S, T)$) keeps $A$ and $B$ optimal, makes every shortest-path arc tight, and decreases the support sum $h_1(a) + h_2(b)$ by exactly $|T|\delta$.
Crucially, because Lemma~\ref{lem:price_splitting} guaranteed $\|a - a_0\|_\infty \le H + 1$ and the bit-scaling invariant gave $F(0) - u(Z) \le k$, the initial dual gap $h_1(a) + h_2(b) - u(Z)$ is at most $M = k + 2k(H + 1) = \poly(m)$---completely \emph{independent of $W$}!
Since $h_1(a) + h_2(b) \ge u(Z)$ throughout completion, we obtain the a priori bound $\delta \le M$ at every augmentation.
Replacing every arc length $c$ by $(m + 1)c + 1$ with cap $(m + 1)M + m$ breaks ties by minimum hop count, forbidding forward tight chords and allowing simultaneous exchange on both optimal faces to increase $|A \cap B|$ by $1$ in a single call to Lemma~\ref{lem:capped_distances}.

\subparagraph*{4. Perturbed greedy orders, small-rank trees, and nested-minor variance reduction (Sections~\ref{sec:kinetic} and~\ref{sec:proximal}).}
The main challenge in proving Lemma~\ref{lem:price_splitting} is implementing each proximal optimization step in $n \cdot n^{o(1)}$ queries even when the rank $k \ll n$.
A direct kinetic walk across $T$ time steps on $n$ elements would keep all $n$ elements active in every time step.
To obtain a query cost scaling with $k$ per sampled subproblem---and $n \cdot n^{o(1)}$ per full step---we construct a random perturbation family combining two layers:
\begin{enumerate}[(a)]
    \item \emph{A $b$-ary random-bonus tree of depth $d = \lceil \log_b(n/k) \rceil$ ($b = 2^{\lceil \sqrt{\log(2n)} \rceil}$, $B = b^d \in [n/k, bn/k]$).}
    At each nonroot node, each element is marked independently with probability $1/(16b)$ and receives a geometrically decaying level bonus $\delta_j = C_0 \gamma \Lambda^2 4^{d - j}$.
    At any adaptive snapshot $q$, pruning each child by discarding unmarked elements spanned by earlier marked elements reduces the total number of active incidences across all $B$ leaves to $R n$ (where $R = 2^{O(\sqrt{\log(2n)})}\Lambda^{O(1)}$), while strictly dominating every discarded element throughout a $4\gamma$-ball around $q$.
    \item \emph{Independent dyadic random walks at each leaf.}
    Each leaf $\ell \in [B]$ runs an independent dyadic-interval random walk $W_{\ell i}(t)$ of length $T$.
    Using an externalization argument and a piecewise-translation injectivity proof for the signed-gap map, we prove a uniform near-tie bound holding simultaneously across all prices in a box and all arithmetic progressions (Section~\ref{subsec:random_walk}).
    A dyadic time recursion in each leaf restriction $A_\ell(q)$ then builds nested active sets $S_{\ell, t, r}$ ($r = 1, 1/2, \dots, 1/T$) of average size $\E_{\ell, t}|S_{\ell, t, r}| \le R k r$ outside which element statuses are frozen in a $3\gamma r$-ball (the Snapshot Lemma, Lemma~\ref{lem:snapshot}).
\end{enumerate}
Inside the proximal step (Section~\ref{sec:proximal}), we use these nested minors $S_{t, r}$ to construct an unbiased telescopic stochastic subgradient estimator whose expected query cost at scale $h$ is $O(K k h)$ and whose variance is controlled via the Bregman divergence $D_G$ through a one-element greedy sensitivity bound.
Halving $h$ over $\log T$ stages drives the optimization error to $k / T^2$ using $O(K^2 n \log T)$ expected queries---independent of $k$ because $k / \lambda = n$!

\subparagraph*{5. Exact capped distances from one-sided row tests (Section~\ref{sec:capped_distances}).}
Finally, to implement Lemma~\ref{lem:capped_distances} in $n B(n)$ expected row tests, we adapt the DAG-projection framework of Haeupler, Jiang, and Saranurak~\cite{haeupler2026dag}.
First, a single relaxation (forward or reverse) of a directed bipartite layer with separable arc lengths $\alpha(u) + \beta(v)$ takes only $O(\log(2n))$ row tests per participating vertex by sorting senders by $a(u) + \alpha(u)$ and binary searching over columns.
We build directed acyclic \emph{circuits} of vertex copies that combine implicit relaxation units with explicit zero-length wires and certified shortcuts.
Each projection compresses $Q$-step walks (where $Q = \exp(\Theta(L^{2/3} (\log L)^{1/3}))$) into single steps up to factor $1 + O(h\theta)$ via randomized ordered partitions, binary-merge transfer circuits across $J + 1$ layers, and single suffix shortcuts out of large terminals.
Repeating projection for $h = \lceil \log_Q(2n) \rceil$ rounds gives $(1 + \delta)$-approximate distances ($\delta = 1/(10L)$) in $|V| Q^{O(1)}$ row tests.
A deterministic middle-third cut recursion on the residual cap $D$ then recovers \emph{exact} distances through $M$ in $O(L)$ recursion levels (blowing up total vertex size by only $(1 + O(\delta))^{O(L)} = O(1)$), and a single root relaxation in $G$ deterministically certifies exactness of all finite answers for a Las Vegas guarantee.

% ============================================================================
% reduction.tex
% ============================================================================
\section{The Reduction at a Single Weight Bit} \label{sec:reduction}

In this section, we reduce weighted matroid intersection on arbitrary matroids to equal-rank matroids with nonnegative weights, set up the bit-scaling invariant, and state the Integral Price-Splitting Lemma.
All ranks in this section are ordinary matroid ranks.

\subparagraph*{Padding to equal rank.}
Given arbitrary matroids $\M_1 = (E, \I_1)$ and $\M_2 = (E, \I_2)$ on $n = |E| \ge 1$ common elements with integer weights $|w_e| \le W$ ($W \ge 1$), scan the elements of $E$ once greedily to build an inclusionwise maximal common independent set $I \in \I_1 \cap \I_2$ (costing at most $2n$ independence queries).

Every element $e \in E$ is spanned by $I$ in at least one of $\M_1$ or $\M_2$ (otherwise $I + e \in \I_1 \cap \I_2$, contradicting maximality of $I$).
Therefore, for any common independent set $J \in \I_1 \cap \I_2$, partitioning $J = J_1 \sqcup J_2$ with $J_1 = J \cap \cl_{\M_1}(I)$ and $J_2 \subseteq \cl_{\M_2}(I)$ gives $|J| = |J_1| + |J_2| \le \rk_{\M_1}(I) + \rk_{\M_2}(I) = 2|I|$.
In particular, $r \le \min\{n, 2|I|\}$.

If $I = \emptyset$, then $r = 0$, so we immediately stop and return $\emptyset$ in $2n$ queries.
Otherwise $|I| \ge 1$, and we set
\begin{equation*}
    k = \min\{n, 2|I|\}, \qquad \text{so that } 1 \le r \le k \le 2r.
\end{equation*}
Let $D$ be a set of $k$ fresh free dummy elements disjoint from $E$, set $E' = E \sqcup D$ of size $m = n + k \le 2n$, and replace each $\M_i$ by the rank-$k$ truncation $\M'_i = (\M_i \oplus U_{k, k})|_k$ on $E'$ (where $X \subseteq E'$ is independent in $\M'_i$ if and only if $X \cap E \in \I_i$ and $|X| \le k$).
Since $D$ is a common basis of size $k$, both $\M'_1$ and $\M'_2$ have rank $k$, and every original common independent set $J \in \I_1 \cap \I_2$ (having $|J| \le r \le k$) extends to a common basis of $\M'_1$ and $\M'_2$ by adding $k - |J|$ dummies.

Assign weight $0$ to every dummy $e \in D$, and temporarily replace every negative weight $w_e < 0$ ($e \in E$) by $w^+_e = 0$ (keeping $w^+_e = w_e$ when $w_e \ge 0$), so $w^+ \in \{0, 1, \dots, W\}^{E'}$.
Deleting all dummies and all originally negative-weight elements from a maximum-$w^+$-weight common basis of $(\M'_1, \M'_2)$ yields a common independent set in $\I_1 \cap \I_2$ of the same $w^+$-weight, which maximizes $w$ over all of $\I_1 \cap \I_2$.
By Lemma~\ref{lem:oracle_accounting}, every insertion query into $\M'_i$ costs at most one query to $\M_i$.
In the remainder of Sections~\ref{sec:reduction}--\ref{sec:completion}, we abuse notation slightly and write $\M_1, \M_2$ for these padded rank-$k$ matroids on $E'$ of size $m$.

\subparagraph*{The bit-scaling invariant.}
Write the nonnegative integer weights $w^+ \in \{0, 1, \dots, W\}^m$ in binary using $L_W = \lceil \log(W + 1) \rceil \ge 1$ bits (most significant bit first).
At each weight prefix $v \in \bZ_{\ge 0}^m$, we maintain integral scores $\bar{a}, \bar{b} \in \bZ^m$ satisfying $\bar{a} + \bar{b} = v$ together with a common basis $Z$ of $\M_1$ and $\M_2$ that simultaneously maximizes $\bar{a}$ in $\M_1$ and $\bar{b}$ in $\M_2$.
Initially, at the empty prefix $v = 0$, we set $\bar{a} = \bar{b} = 0$ and $Z = D$ (the dummy basis), which trivially satisfies the invariant.

To advance to the next bit vector $\beta \in \{0, 1\}^m$, define
\begin{equation} \label{eq:bit_advance}
    u = 2v + \beta, \qquad a_0 = 2\bar{a}, \qquad b_0 = 2\bar{b} + \beta, \qquad F(p) = h_1(a_0 + p) + h_2(b_0 - p).
\end{equation}
Because $Z$ maximizes $\bar{a}$ in $\M_1$, it also maximizes $a_0 = 2\bar{a}$, so $h_1(a_0) = a_0(Z)$.
On the second side, for any basis $X$ of $\M_2$, $b_0(X) = 2\bar{b}(X) + \beta(X) \le 2\bar{b}(Z) + k \le b_0(Z) + k$ (since $|X| = k$ and $\beta \in \{0, 1\}^m$).
Moreover, for every $p \in \bR^m$, $F(p) \ge (a_0 + p)(Z) + (b_0 - p)(Z) = (a_0 + b_0)(Z) = u(Z)$.
Therefore,
\begin{equation} \label{eq:bit_invariant}
    F(0) - u(Z) \le k, \qquad \text{and} \qquad F(p) \ge u(Z) \quad \text{for all } p \in \bR^m.
\end{equation}

\subparagraph*{Integral price splitting.}
Our main continuous-to-discrete engine applies to any pair of equal-rank matroids (with no promise that a common basis exists).

\begin{restatable}[Integral price splitting]{lemma}{lempricesplitting} \label{lem:price_splitting}
Given two rank-$k$ matroids $\M_1, \M_2$ on $m$ common elements with $k \ge 1$, integral score vectors $a_0, b_0 \in \bZ^m$, a rational vector $d \in [-1, 1]^m$ (of polynomial bit length), and a precision parameter $0 < \sigma \le 1/2$ of polynomial inverse precision ($1/\sigma \le m^{O(1)}$), there is a Las Vegas algorithm that returns either:
\begin{enumerate}[1.]
    \item a rational price vector $p \in \bR^m$ satisfying $F(0) - F(p) + d \cdot p > k$ (where $F(p) = h_1(a_0 + p) + h_2(b_0 - p)$), or
    \item integral score vectors $a, b \in \bZ^m$ with $a + b = a_0 + b_0$ and $\|a - a_0\|_\infty \le H + 1$, together with a rational vector $d' \in P_{\M_1}(a) - P_{\M_2}(b)$ satisfying $\|d' - d\|_1 \le \sigma k$ (and represented as the difference of averages of explicit lists of certified maximizing bases, with denominator polynomial in $m$ and $1/\sigma$).
\end{enumerate}
Here $H = A(m)/\sigma$ is a deterministic parameter polynomial in $m$ and $1/\sigma$.
The expected query cost is $m A(m)/\sigma$ independence queries (all implemented as insertions into known independent sets), and the expected local computation time is polynomial in the input bit length.
\end{restatable}

We prove Lemma~\ref{lem:price_splitting} in Sections~\ref{sec:price_splitting_proof}--\ref{sec:proximal}.

At the start of a weight bit, we invoke Lemma~\ref{lem:price_splitting} on $(\M_1, \M_2)$ with $(a_0, b_0)$ from~\eqref{eq:bit_advance} and $d = 0$.
By~\eqref{eq:bit_invariant}, for every $p \in \bR^m$ we have $F(0) - F(p) + 0 \cdot p \le (u(Z) + k) - u(Z) = k$, so Outcome~1 is impossible.
Hence Lemma~\ref{lem:price_splitting} deterministically returns Outcome~2: integral prices $a, b \in \bZ^m$ satisfying $a + b = u$ and $\|a - a_0\|_\infty \le H + 1$, together with $d' \in P_{\M_1}(a) - P_{\M_2}(b)$ such that $\|d'\|_1 \le \sigma k$.
We save these prices $a, b$ for the remainder of the current bit.

\subparagraph*{Why keeping only the difference suffices.}
For any two fractional bases $x_1, x_2 \in [0, 1]^m$ of equal rank $k$ (so $\sum_e x_{1e} = \sum_e x_{2e} = k$), the identity $\min(s, t) = \frac{1}{2}(s + t - |s - t|)$ summed over all $e \in E'$ gives
\begin{equation} \label{eq:overlap_identity}
    \sum_{e \in E'} \min(x_{1e}, x_{2e}) = k - \frac{1}{2}\|x_1 - x_2\|_1.
\end{equation}
Thus the difference vector $d = x_1 - x_2$ alone determines the coordinatewise overlap of $x_1$ and $x_2$.
In Section~\ref{sec:forest}, each refinement step is allowed to change both $x_1$ and $x_2$ completely; only the $\ell_1$-change $\|d' - d\|_1$ in their difference is charged to our error budget.

% ============================================================================
% forest.tex
% ============================================================================
\section{From a Small Difference to Two Optimal Bases} \label{sec:forest}

Starting from the integral prices $a, b$ with $a + b = u$ and initial difference $d \in P_{\M_1}(a) - P_{\M_2}(b)$ ($\|d\|_1 \le \sigma k$) produced in Section~\ref{sec:reduction}, we now extract two actual optimal bases $A$ of $\M_1[a]$ and $B$ of $\M_2[b]$ whose disagreement $k - |A \cap B|$ is bounded by $O(\log^2(2m) \cdot \sigma k)$.

\subparagraph*{The optimal-face bipartite multigraph.}
Initialize the current matroids to the optimal-face direct sums $\M_1^{(0)} = \M_1[a]$ and $\M_2^{(0)} = \M_2[b]$ defined by~\eqref{eq:opt_face_def}, maintaining the explicit list of direct-sum blocks on both sides (retaining even rank-zero blocks if their element set is nonempty).
Associate with any current pair of direct-sum decompositions $(\M'_1, \M'_2)$ a bipartite multigraph $G = (L \sqcup R, E')$, where the left vertices $L$ are the nonempty blocks of $\M'_1$, the right vertices $R$ are the nonempty blocks of $\M'_2$, and each element $e \in E'$ is an edge joining its left block to its right block.
Throughout the refinement process, we maintain a rational vector $d \in P_{\M'_1} - P_{\M'_2}$ (the difference of two fractional bases of the current matroids).
Initially this is the vector $d'$ from Section~\ref{sec:reduction}.

\subparagraph*{One refinement step.}
Given current matroids $(\M'_1, \M'_2)$ with graph $G$ and difference $d = x_1 - x_2 \in P_{\M'_1} - P_{\M'_2}$:
\begin{enumerate}[(1)]
    \item Draw fresh independent fair random bits $w \in \{0, 1\}^m$.
    \item Invoke Lemma~\ref{lem:price_splitting} on $(\M'_1, \M'_2)$ with starting scores $(a_0, b_0) = (w, 0)$, current difference $d$, and the same precision $\sigma$.
    \item Split each existing block of $\M'_1$ into the optimal-face minors of its own coordinates of $a'$, and split each existing block of $\M'_2$ into the optimal-face minors of its own coordinates of $b'$, obtaining $\M'_1[a']$ and $\M'_2[b']$; replace $d$ by $d'$.
\end{enumerate}

Let us verify that Outcome~1 of Lemma~\ref{lem:price_splitting} is impossible in Step~(2), and that the refinement shrinks the cycle space into $w^\perp$.

\begin{lemma}[Correctness of one refinement] \label{lem:one_refinement}
In Step~(2) above, Outcome~1 of Lemma~\ref{lem:price_splitting} cannot occur, so the call returns integral scores $a' + b' = w$ and $d' \in P_{\M'_1}(a') - P_{\M'_2}(b')$ with $\|d' - d\|_1 \le \sigma k$.
Moreover, let $C(G) \subseteq \bF_2^m$ denote the cycle space (space of even-degree edge subsets) of $G$, and let $G_{\mathrm{new}}$ be the bipartite multigraph after splitting blocks by $(a', b')$. Then:
\begin{enumerate}[(i)]
    \item $d' \in P_{\M'_1[a']} - P_{\M'_2[b']}$ preserves the invariant;
    \item $C(G_{\mathrm{new}}) \subseteq C(G) \cap w^\perp$, where $w^\perp = \{x \in \bF_2^m : w \cdot x \equiv 0 \pmod{2}\}$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $d = x_1 - x_2$ with $x_1 \in P_{\M'_1}$ and $x_2 \in P_{\M'_2}$, every basis of $\M'_1$ has size $k$ and $w \in \{0, 1\}^m$, we have $F(0) = h_{\M'_1}(w) + h_{\M'_2}(0) \le k$, and for every $p \in \bR^m$,
\begin{equation*}
    F(p) - d \cdot p
    = h_{\M'_1}(w + p) + h_{\M'_2}(-p) - (x_1 - x_2) \cdot p
    \ge (w + p) \cdot x_1 + (-p) \cdot x_2 - (x_1 - x_2) \cdot p
    = w \cdot x_1 \ge 0.
\end{equation*}
Hence $F(0) - F(p) + d \cdot p \le k$ for all $p \in \bR^m$, ruling out Outcome~1.

For~(i), optimization separates over direct sums, so splitting each block of $\M'_1$ (resp.\ $\M'_2$) into the optimal-face minors of $a'$ (resp.\ $b'$) produces $\M'_1[a']$ (resp.\ $\M'_2[b']$), whose base polytope is $P_{\M'_1}(a')$ (resp.\ $P_{\M'_2}(b')$) by Lemma~\ref{lem:prefix_saturation}.
Thus $d' \in P_{\M'_1[a']} - P_{\M'_2[b']}$.

For~(ii), partitioning any vertex of $G$ into sub-vertices can only impose additional even-degree constraints, so $C(G_{\mathrm{new}}) \subseteq C(G)$.
Now take any even edge set $x \in C(G_{\mathrm{new}}) \subseteq \{0, 1\}^m$, so every vertex $u \in L_{\mathrm{new}}$ and $v \in R_{\mathrm{new}}$ has even degree $\deg_x(u), \deg_x(v)$ in $x$.
By definition of optimal-face blocks, $a'$ takes a single integer value $\alpha_u \in \bZ$ on all edges incident to $u \in L_{\mathrm{new}}$, and $b'$ takes a single integer value $\beta_v \in \bZ$ on all edges incident to $v \in R_{\mathrm{new}}$.
Summing $w_e = a'_e + b'_e$ over $e \in x$ in $\bZ$ yields
\begin{equation*}
    \sum_{e \in x} w_e = \sum_{u \in L_{\mathrm{new}}} \alpha_u \deg_x(u) + \sum_{v \in R_{\mathrm{new}}} \beta_v \deg_x(v) \equiv 0 \pmod{2},
\end{equation*}
so $x \in w^\perp$ over $\bF_2$.
\end{proof}

Note also that the denominator of $d'$ from Lemma~\ref{lem:price_splitting} is polynomial in $m$ and $1/\sigma$ (determined solely by the last-stage lists of the current call, not accumulating across refinements), so the polynomial bit-length hypothesis on $d$ is preserved at every call.

\subparagraph*{Counting reachable cycle subspaces.}
Let $s = \dim C(G) = |E'| - |V(G)| + \cc(G)$, where $\cc(G)$ is the number of connected components of $G$.
Notice that any sequence of refinements starting from a frozen graph $G$ produces a graph $G'$ obtained from $G$ by a single vertex splitting (partitioning the incident edges of each vertex of $G$).
The next lemma bounds the number of distinct cycle subspaces reachable by \emph{all} possible vertex splittings of $G$.

\begin{lemma}[Counting cycle subspaces under vertex splittings] \label{lem:subspace_count}
Let $G = (L \sqcup R, E')$ be a bipartite multigraph on $m$ edges with $s = \dim C(G) > 0$.
Over all partitions of the incident edges at every vertex of $G$, the number of distinct resulting cycle spaces $C(G') \subseteq C(G)$ is at most $(2m)^{7s}$.
\end{lemma}

\begin{proof}
Since $G$ is bipartite, it has no self-loops; hence $s > 0$ implies $m \ge 2$ (a cycle requires at least two edges).
Iteratively delete isolated vertices (degree~$0$) and leaf vertices (degree~$1$) together with their incident edges until every remaining vertex has degree at least $2$, yielding the $2$-core $G_{\mathrm{core}} = (V_{\mathrm{core}}, E_{\mathrm{core}})$.
Every removed edge $e$ satisfies $x_e = 0$ for all $x \in C(G)$ (and hence for all $x \in C(G') \subseteq C(G)$), so only the partitions of incidences belonging to $E_{\mathrm{core}}$ can affect $C(G')$.
Moreover, deleting an isolated vertex or a degree-$1$ vertex with its incident edge leaves $|E| - |V| + \cc$ invariant, so $s = |E_{\mathrm{core}}| - |V_{\mathrm{core}}| + \cc(G_{\mathrm{core}})$ with $\cc(G_{\mathrm{core}}) \ge 1$.
Therefore,
\begin{equation*}
    \sum_{v \in V_{\mathrm{core}}} (\deg_{G_{\mathrm{core}}}(v) - 2)
    = 2|E_{\mathrm{core}}| - 2|V_{\mathrm{core}}|
    = 2\bigl(s - \cc(G_{\mathrm{core}})\bigr) < 2s.
\end{equation*}
Since every vertex in $G_{\mathrm{core}}$ has $\deg(v) \ge 2$ and $d \le 3(d - 2)$ for every integer $d \ge 3$, the vertices of degree at least $3$ in $G_{\mathrm{core}}$ have total incidence count
\begin{equation*}
    \sum_{\substack{v \in V_{\mathrm{core}} \\ \deg(v) \ge 3}} \deg(v)
    \le 3 \sum_{\substack{v \in V_{\mathrm{core}} \\ \deg(v) \ge 3}} (\deg(v) - 2)
    \le 6s.
\end{equation*}
Because $G$ is bipartite, each vertex has degree $d_v \le m$, and the number of set partitions of its $d_v$ incidences is at most $d_v^{d_v} \le m^{d_v}$.
Multiplying over all vertices of degree at least $3$ gives at most $\prod_{\deg(v) \ge 3} m^{d_v} \le m^{6s}$ ways to specify all partitions at vertices of degree at least $3$.

Fix any choice of partitions at all vertices of degree at least $3$, which defines a subspace $U \subseteq C(G)$ of dimension $\dim U \le s$.
At any degree-$2$ vertex $v$ of $G_{\mathrm{core}}$ with incident edges $e_1, e_2$, every $x \in C(G)$ satisfies $x_{e_1} = x_{e_2}$; thus keeping $e_1, e_2$ together adds no constraint on $U$, while separating them imposes the single linear equation $x_{e_1} = 0$ on $U$.
Consequently, separating any collection of degree-$2$ vertices intersects $U$ with the common kernel of some subset of coordinate functionals $\{x_e : e \in E'\}$.
Passing to a basis of their restrictions to $U$, at most $\dim U \le s$ coordinate equations from $E'$ suffice to define the resulting subspace.
Choosing an ordered $s$-tuple from $E' \cup \{\bot\}$ (where $\bot$ denotes no equation) specifies all subsets of $E'$ of size at most $s$ in at most $(m + 1)^s$ ways.
Combining the two counts yields at most $m^{6s} (m + 1)^s \le (2m)^{7s}$ distinct cycle subspaces.
\end{proof}

\subparagraph*{Halving the dimension in epochs.}
Algorithm~\ref{alg:forest_recovery} repeatedly halves $s = \dim C(G)$ in epochs of $D = 32\lceil \log(2m) \rceil$ refinements until $G$ is a forest ($s = 0$), and then extracts an integral common independent set by leaf peeling.

\begin{algorithm}[htbp]
    \caption{Optimal-face refinement and forest recovery}
    \label{alg:forest_recovery}
    \KwInput{Rank-$k$ matroids $\M_1, \M_2$ on $m$ elements; integral scores $a, b$ with $a + b = u$; initial $d \in P_{\M_1}(a) - P_{\M_2}(b)$ with $\|d\|_1 \le \sigma k$; precision $\sigma$.}
    \KwOutput{Optimal bases $A$ of $\M_1[a]$ and $B$ of $\M_2[b]$ satisfying $k - |A \cap B| \le P \sigma k / 2$.}
    Initialize $\M'_1 \gets \M_1[a]$, $\M'_2 \gets \M_2[b]$, bipartite multigraph $G$ of their blocks, and $D \gets 32\lceil \log(2m) \rceil$. \\
    \While{$s := \dim C(G) > 0$}{
        Save a checkpoint of $(\M'_1, \M'_2, G, d)$. \\
        \Repeat{$\dim C(G) \le s / 2$}{
            Restore $(\M'_1, \M'_2, G, d)$ from the checkpoint. \\
            \For{$t = 1$ \KwTo $D$}{
                Draw fresh i.i.d.\ fair bits $w \in \{0, 1\}^m$. \\
                Run Lemma~\ref{lem:price_splitting} on $(\M'_1, \M'_2)$ with $(a_0, b_0) = (w, 0)$, current $d$, and precision $\sigma$, receiving $(a', b', d')$. \\
                Split each block of $\M'_1, \M'_2$ into optimal-face minors for $(a', b')$ via greedy scans; update $G$ and $d \gets d'$.
            }
        }
    }
    Initialize $I_{\mathrm{rec}} \gets \emptyset$ and let $G_{\mathrm{cur}} \gets G$ (now a forest). \\
    \While{$G_{\mathrm{cur}}$ has an edge}{
        Pick an edge $e$ incident to a leaf vertex $u$ (and neighbor $v$) in $G_{\mathrm{cur}}$. \\
        \If{$e$ is not a loop in the current local block of either $u$ or $v$}{
            Add $e$ to $I_{\mathrm{rec}}$ and contract $e$ in both endpoint blocks.
        }
        Delete $e$ from $G_{\mathrm{cur}}$ and discard any isolated vertices.
    }
    Extend $I_{\mathrm{rec}}$ greedily in $\M_1[a]$ to a basis $A$ and in $\M_2[b]$ to a basis $B$. \\
    \Return{$(A, B)$.}
\end{algorithm}

\begin{lemma}[Epoch halving and total refinement budget] \label{lem:epoch_halving}
Each epoch attempt in Algorithm~\ref{alg:forest_recovery} reduces $\dim C(G)$ to at most $s/2$ with probability greater than $15/16$ conditional on the epoch input.
The while-loop terminates after at most $J_0 = 1 + \lceil \log m \rceil$ successful epochs with a forest ($s = 0$), and at most $P = 1 + D J_0 = O(\log^2(2m))$ accepted calls to Lemma~\ref{lem:price_splitting} (including the initial split of Section~\ref{sec:reduction}) contribute to the final difference $d$, so $\|d\|_1 \le P \sigma k$.
\end{lemma}

\begin{proof}
Freeze the graph $G$ at the start of an epoch with $s = \dim C(G) > 0$, and let $w^{(1)}, \dots, w^{(D)} \in \bF_2^m$ be the fresh i.i.d.\ uniform bit vectors drawn during the $D$ refinements of the attempt.
By Lemma~\ref{lem:one_refinement}(ii), the final cycle space $V = C(G_{\mathrm{final}})$ satisfies $V \subseteq (w^{(t)})^\perp$ for every $t \in [D]$, and $V$ is one of the at most $(2m)^{7s}$ predetermined subspaces of $C(G)$ counted in Lemma~\ref{lem:subspace_count}.

For any fixed subspace $V \subseteq \bF_2^m$ of dimension $t = \dim V > s/2$, independence of $w^{(1)}, \dots, w^{(D)}$ gives $\Pr[\forall r \in [D],\; V \subseteq (w^{(r)})^\perp] = 2^{-Dt} \le 2^{-Ds/2}$.
Taking a union bound over all at most $(2m)^{7s}$ predetermined reachable subspaces of dimension exceeding $s/2$---which permits the algorithm's choices in later refinements to depend adaptively on all earlier answers---yields
\begin{equation*}
    \Pr\bigl[\dim C(G_{\mathrm{final}}) > s/2\bigr]
    \le (2m)^{7s} 2^{-Ds/2}
    \le (2m)^{7s} (2m)^{-16s}
    = (2m)^{-9s}
    < \frac{1}{16},
\end{equation*}
since $D = 32\lceil \log(2m) \rceil \ge 32\log(2m)$, $s \ge 1$, and $m \ge 2$.

Checking $\dim C(G) = |E'| - |V(G)| + \cc(G)$ directly requires no queries.
Because initially $s \le m - 1 < m$ and each successful epoch replaces $s$ by at most $\lfloor s/2 \rfloor$, after at most $J_0 = 1 + \lceil \log m \rceil$ successful epochs we have $s \le \lfloor m / 2^{J_0} \rfloor = 0$, so $G$ is a forest.
Failed attempts restore the checkpoint and therefore do not contribute to the final vector $d$.
Since the initial split and each of the at most $D J_0$ accepted refinements change $d$ by at most $\sigma k$ in $\ell_1$, the final difference satisfies $\|d\|_1 \le P \sigma k$ where $P = 1 + D J_0$.
\end{proof}

\subparagraph*{Integral recovery on the forest.}
We now show that when $G$ is a forest, the leaf-peeling loop in Algorithm~\ref{alg:forest_recovery} deterministically finds a common independent set of size at least $k - \|d\|_1/2$.

\begin{lemma}[Exact recovery on a forest] \label{lem:forest_recovery}
When $G$ is a forest and $d \in P_{\M'_1} - P_{\M'_2}$, the leaf-peeling loop of Algorithm~\ref{alg:forest_recovery} finds a maximum common independent set $I_{\mathrm{rec}}$ of $(\M'_1, \M'_2)$ using at most $2m$ independence queries, and $|I_{\mathrm{rec}}| \ge k - \|d\|_1 / 2$.
Consequently, the extended bases $A$ of $\M_1[a]$ and $B$ of $\M_2[b]$ maximize the saved prices $a, b$ and satisfy
\begin{equation} \label{eq:basis_overlap}
    k - |A \cap B| \le \frac{P \sigma k}{2}.
\end{equation}
\end{lemma}

\begin{proof}
\emph{Existence of a large common independent set.}
Write $d = x_1 - x_2$ with $x_1 \in P_{\M'_1}$ and $x_2 \in P_{\M'_2}$, and define $y \in [0, 1]^m$ coordinatewise by $y_e = \min(x_{1e}, x_{2e})$.
By~\eqref{eq:overlap_identity}, $\sum_{e \in E'} y_e = k - \|d\|_1 / 2$.
At each vertex $v$ of the forest $G$ (representing a direct-sum block $\N_v$ of $\M'_1$ or $\M'_2$), the restriction of $x_i$ to the incident edges $E(v)$ is a convex combination of bases of $\N_v$, i.e., the marginal vector of a random basis $B_v$ of $\N_v$.
Because $0 \le y_e \le x_{ie}$ for every $e \in E(v)$, thinning $B_v$ by retaining each $e \in B_v$ independently with probability $y_e / x_{ie}$ (whenever $x_{ie} > 0$) produces a random independent set $I_v \in \I(\N_v)$ whose marginals satisfy $\Pr[e \in I_v] = y_e$ for all $e \in E(v)$.

Now join these local distributions on each tree component of the forest $G$: pick an arbitrary root, sample $I_{\mathrm{root}}$ from its local distribution, and recursively at each child $u$ with parent edge $e_p$, sample $I_u$ from its local distribution conditioned on $\one[e_p \in I_u] = \one[e_p \in I_{\mathrm{parent}}]$.
Because both endpoint distributions assign the exact same marginal probability $y_{e_p}$ to $e_p$, this conditioning is always well-defined and preserves the marginal distribution of $I_u$ at every vertex $u$, while ensuring that both endpoints of every edge agree on its membership bit.
Because $\M'_1$ and $\M'_2$ are the direct sums of their left and right blocks, the resulting edge set $I$ is a common independent set of $(\M'_1, \M'_2)$ with $\E[|I|] = \sum_{e \in E'} y_e = k - \|d\|_1/2$.
Hence $\max\{|J| : J \in \I(\M'_1) \cap \I(\M'_2)\} \ge k - \|d\|_1/2$.

\emph{Optimality and cost of leaf peeling.}
Consider any step of the leaf-peeling loop picking an edge $e$ incident to a leaf vertex $u$ and neighbor $v$ (since $G_{\mathrm{cur}}$ is a forest with no cycles or parallel edges, every nonempty component has a leaf).
If $e$ is a loop in $\N_u$ or $\N_v$, no common independent set can contain $e$, so deleting $e$ preserves the maximum size.
Otherwise, $e$ is non-loop in both $\N_u$ and $\N_v$.
Let $J^*$ be any maximum common independent set of the remaining forest; if $e \notin J^*$, then $\{e\}$ is independent at the leaf $u$ (since $e$ is the sole remaining edge at $u$), and at $v$ adding $e$ to $J^* \cap E(v)$ either stays independent (contradicting maximality of $J^*$) or creates a unique fundamental circuit containing some other element $f \in J^* \cap E(v) \setminus \{e\}$.
Then $J^* - f + e$ is a common independent set of the same size $|J^*|$ containing $e$ (removing $f$ preserves independence at its other endpoint as well).
Thus an optimum containing $e$ exists; keeping $e$ and contracting it in both $\N_u$ and $\N_v$ reduces to the remaining forest.
Each edge is tested for being a loop at most twice (once at each endpoint), costing at most $2m$ independence queries in total.

\emph{Extension to optimal bases.}
By induction across all refinements, every basis (and hence every independent set) of $\M'_1$ is independent in $\M_1[a]$, and every independent set of $\M'_2$ is independent in $\M_2[b]$.
Extending $I_{\mathrm{rec}}$ greedily in $\M_1[a]$ and $\M_2[b]$ (costing $2m$ queries) therefore produces bases $A, B$ maximizing the saved prices $a, b$ with $|A \cap B| \ge |I_{\mathrm{rec}}| \ge k - \|d\|_1/2 \ge k - P \sigma k / 2$, proving~\eqref{eq:basis_overlap}.
\end{proof}

\subparagraph*{Total expected query cost of Algorithm~\ref{alg:forest_recovery}.}
By Lemma~\ref{lem:oracle_accounting}, every greedy prefix scan during block splitting costs at most $m$ input queries per refinement, and every insertion query inside Lemma~\ref{lem:price_splitting} costs at most one input query.
Restoring an epoch checkpoint simply restores the saved block partition, contracted prefix bases, and vector $d$ at zero query cost.
Consider any single epoch (conditional on the history up to its checkpoint): the repeated attempts are independent and identically distributed, each attempt $a$ has expected query cost $\E[Q_a] \le D(m A(m)/\sigma + m) = O(D m A(m)/\sigma)$ and succeeds with probability at least $15/16$ (Lemma~\ref{lem:epoch_halving}), so the stopping time $\tau$ until the first successful attempt satisfies $\E[\tau] \le 16/15$.
Because the indicator $\one[\tau \ge a]$ depends only on attempts $1, \dots, a - 1$ and is therefore independent of $Q_a$, Wald's identity gives $\E[\sum_{a = 1}^\tau Q_a] = \E[Q_1]\E[\tau] = O(D m A(m)/\sigma)$ even though $Q_a$ and the success indicator within attempt $a$ may be correlated.
Summing over at most $J_0$ epochs (plus the initial split, leaf peeling, and greedy extensions) yields total expected query cost
\begin{equation} \label{eq:refinement_cost}
    O\!\left(\frac{P m A(m)}{\sigma}\right) \text{ expected independence queries.}
\end{equation}

% ============================================================================
% completion.tex
% ============================================================================
\section{Exact Completion and the Unweighted Case} \label{sec:completion}

We now turn the two optimal bases $A, B$ from Section~\ref{sec:forest} into a common optimal basis $Z$ for the current bit prefix $u$, completing the proof of Theorem~\ref{thm:weighted}, and then present the direct unweighted algorithms establishing Corollary~\ref{cor:unweighted}.

Our exact completion phase uses the following capped-distance primitive in the one-sided bipartite test model, proved in Section~\ref{sec:capped_distances}.

\begin{restatable}[Capped distances]{lemma}{lemcappeddistances} \label{lem:capped_distances}
Let $G$ be a directed graph on $m$ vertices consisting of a constant number of directed bipartite layers.
In each layer, all arcs share the same orientation relative to rows and columns (either all from rows to columns or all from columns to rows), and a row can test in one query whether it has a neighbor in an arbitrary subset of columns.
Every present arc $x \to y$ in a layer has nonnegative integer length $\alpha(x) + \beta(y)$, where $\alpha, \beta$ are known, possibly signed, layer-specific integer functions given in binary.
Given a specified source set $S$ and a polynomial integer cap $1 \le M \le m^{O(1)}$, a Las Vegas algorithm computes all shortest-path distances from $S$ up to $M$ (reporting $\infty$ above $M$) together with an explicit subgraph supporting all finite distances in $m B(m)$ expected row tests and expected local work polynomial in the input bit length.
\end{restatable}

\subsection{Removing one disagreement pair} \label{subsec:one_disagreement}

Suppose $A$ is optimal for $a$ in $\M_1$, $B$ is optimal for $b$ in $\M_2$, $a + b = u$, and $A \neq B$.
Set source set $S = A \setminus B$ and target set $T = B \setminus A$ (note $|S| = |T| = k - |A \cap B| \ge 1$).
Following Jo~\cite[Section~12]{jo2026faster}, form the \emph{weighted exchange graph} on vertex set $E'$ with two directed bipartite layers:
\begin{align*}
    \text{Layer 1:} &\qquad x \to y \quad \text{of length } a_x - a_y, \qquad x \in A,\; y \notin A,\; A - x + y \text{ a basis of } \M_1, \\
    \text{Layer 2:} &\qquad x \to y \quad \text{of length } b_y - b_x, \qquad x \notin B,\; y \in B,\; B - y + x \text{ a basis of } \M_2.
\end{align*}
Because $A$ maximizes $a$ in $\M_1$ and $B$ maximizes $b$ in $\M_2$, every arc length is a nonnegative integer.
Moreover, the two layers match the interface of Lemma~\ref{lem:capped_distances}:
\begin{itemize}
    \item In Layer~1, elements $y \in E' \setminus A$ are rows and elements $x \in A$ are columns (all arcs point from columns to rows).
    Row $y$ has an incoming neighbor in a column subset $U \subseteq A$ if and only if $C_{\M_1}(A, y) \cap U \neq \emptyset$, which holds if and only if $(A \setminus U) + y \in \I(\M_1)$ (one insertion query into the known independent set $A \setminus U$, costing at most one input query by Lemma~\ref{lem:oracle_accounting}).
    The length separates as $\alpha_1(x) + \beta_1(y)$ with $\alpha_1(x) = a_x$ and $\beta_1(y) = -a_y$.
    \item In Layer~2, elements $x \in E' \setminus B$ are rows and elements $y \in B$ are columns (all arcs point from rows to columns).
    Row $x$ has an outgoing neighbor in a column subset $U \subseteq B$ if and only if $(B \setminus U) + x \in \I(\M_2)$ (at most one input query).
    The length separates as $\alpha_2(x) + \beta_2(y)$ with $\alpha_2(x) = -b_x$ and $\beta_2(y) = b_y$.
\end{itemize}

\begin{lemma}[Existence of an $S$--$T$ path] \label{lem:path_exists}
If $\M_1$ and $\M_2$ admit a common basis of size $k$ and $A \neq B$, then there is a directed path from $S = A \setminus B$ to $T = B \setminus A$ in the weighted exchange graph.
More generally, if $R \subseteq E'$ is the set of vertices reachable from $S$ and $R \cap T = \emptyset$, then
\begin{equation} \label{eq:no_path_cert}
    \rk_1(E' \setminus R) + \rk_2(R) = |A \setminus R| + |B \cap R| = k - |S| < k,
\end{equation}
certifying that no common basis of size $k$ exists.
\end{lemma}

\begin{proof}
Suppose $R \cap T = \emptyset$.
Because no Layer-1 arc leaves $R$, no element $y \in (E' \setminus A) \setminus R$ has a fundamental circuit in $A$ intersecting $A \cap R$; hence $E' \setminus R \subseteq \cl_{\M_1}(A \setminus R)$, giving $\rk_1(E' \setminus R) = |A \setminus R|$.
Similarly, because no Layer-2 arc leaves $R$, no element $x \in R \setminus B$ has a fundamental circuit in $B$ intersecting $B \setminus R$; hence $R \subseteq \cl_{\M_2}(B \cap R)$, giving $\rk_2(R) = |B \cap R|$.
Since $S = A \setminus B \subseteq R$ and $T = B \setminus A$ is disjoint from $R$, we have $A \setminus R = (A \cap B) \setminus R$ and $B \cap R = (A \cap B) \cap R$.
Thus $|A \setminus R| + |B \cap R| = |A \cap B| = k - |S| < k$.
Any common basis $Z$ of size $k$ would satisfy $k = |Z \setminus R| + |Z \cap R| \le \rk_1(E' \setminus R) + \rk_2(R) < k$, a contradiction.
\end{proof}

\subparagraph*{Potential update and weight-independent polynomial cap.}
Let $\delta = \min_{t \in T} \dist(S, t)$ be the shortest distance from $S$ to $T$ in the weighted exchange graph, and define
\begin{equation*}
    z_x = \min\bigl\{\delta,\; \dist(S, x)\bigr\} \qquad \text{for all } x \in E'
\end{equation*}
(with $\min\{\delta, \infty\} = \delta$).
Update the scores to $a' = a + z$ and $b' = b - z$; clearly $a' + b' = a + b = u$.
Every arc $x \to y$ of original length $c(x \to y)$ changes length by $z_x - z_y$:
\begin{equation*}
    a'_x - a'_y = (a_x - a_y) + z_x - z_y \quad \text{(Layer 1)}, \qquad
    b'_y - b'_x = (b_y - b_x) + z_x - z_y \quad \text{(Layer 2)}.
\end{equation*}
Because $\dist(S, y) \le \dist(S, x) + c(x \to y)$ and $c(x \to y) \ge 0$, we have $z_y \le z_x + c(x \to y)$, so every arc length remains nonnegative after the update, and every arc on a shortest $S$--$T$ path becomes tight (length $0$).
By Lemma~\ref{lem:critical_price_gap}(i), both old bases $A$ and $B$ remain optimal for $a'$ and $b'$, respectively.
Moreover, because $z_x = 0$ for all $x \in S = A \setminus B$ and $z_y = \delta$ for all $y \in T = B \setminus A$, the sum of the two optimal support values drops by exactly $|T|\delta$:
\begin{equation} \label{eq:support_drop}
    \bigl(h_1(a') + h_2(b')\bigr) - \bigl(h_1(a) + h_2(b)\bigr) = z(A) - z(B) = z(S) - z(T) = -|T|\delta.
\end{equation}

This yields an a priori polynomial upper bound on $\delta$ completely independent of $W$.
At the start of exact completion, Lemma~\ref{lem:price_splitting} gave $\|a - a_0\|_\infty \le H + 1$ (and hence $\|b - b_0\|_\infty = \|a_0 - a\|_\infty \le H + 1$), so by~\eqref{eq:bit_invariant},
\begin{equation} \label{eq:cap_M}
    h_1(a) + h_2(b) - u(Z) \le F(0) + 2k(H + 1) - u(Z) \le k + 2k(H + 1) =: M.
\end{equation}
Throughout exact completion, $a + b = u$ ensures $h_1(a) + h_2(b) \ge u(Z)$, while each update decreases $h_1(a) + h_2(b)$ by $|T|\delta \ge \delta$.
Consequently, $\delta \le M$ holds at \emph{every} augmentation step (an a priori mathematical bound independent of $W$, so computing distances with cap $M$ is exact).

\subparagraph*{Tie-breaking by hop count and simultaneous exchange.}
To guarantee a shortest $S$--$T$ path with no forward tight chords, replace every arc length $c$ by the modified length $\tilde{c} = (m + 1)c + 1$ (which remains separable on each layer by adding $+1$ to each $\alpha_i$ and scaling $\alpha_i, \beta_i$ by $m + 1$) and invoke Lemma~\ref{lem:capped_distances} with source set $S$ (starting labels $0$ on $S$, $\infty$ elsewhere) and polynomial cap
\begin{equation*}
    \widetilde{M} = (m + 1)M + m.
\end{equation*}
Because every modified arc length is at least $1$, every shortest path under $\tilde{c}$ is simple and has at most $m - 1$ arcs.
Hence any vertex $x$ with original distance $\dist(S, x) \le M$ has modified distance $(m + 1)\dist(S, x) + h^*(x) \le (m + 1)M + (m - 1) < \widetilde{M}$ (where $0 \le h^*(x) \le m - 1$), and integer division by $m + 1$ recovers $\dist(S, x)$ exactly; any vertex with original distance $> M$ has modified distance $> \widetilde{M}$ and receives $z_x = \delta$ (since $\delta \le M$).
We retain the layer identity of every arc recorded in the supporting subgraph $H_{\mathrm{sup}}$ (noting that a direct arc $s \to t$ with $s \in S, t \in T$ can exist in both layers).

\begin{lemma}[Simultaneous exchange along a minimum-hop shortest path] \label{lem:simultaneous_exchange}
Let $P = (v_0, v_1, \dots, v_q)$ be a shortest $S$--$T$ path in the supporting subgraph $H_{\mathrm{sup}}$ under the modified lengths $\tilde{c} = (m + 1)c + 1$ (with retained layer identities).
Let $x_1 \to y_1, \dots, x_{p_1} \to y_{p_1}$ be the Layer-1 arcs of $P$ and $u_1 \to w_1, \dots, u_{p_2} \to w_{p_2}$ be the Layer-2 arcs of $P$ in path order.
Define
\begin{equation*}
    A' = \bigl(A \setminus \{x_1, \dots, x_{p_1}\}\bigr) \cup \{y_1, \dots, y_{p_1}\},
    \qquad
    B' = \bigl(B \setminus \{w_1, \dots, w_{p_2}\}\bigr) \cup \{u_1, \dots, u_{p_2}\}.
\end{equation*}
Then $A'$ is a basis maximizing $a'$ in $\M_1$, $B'$ is a basis maximizing $b'$ in $\M_2$, and $|A' \cap B'| = |A \cap B| + 1$ (with $A' \triangle B' = (A \triangle B) \setminus \{v_0, v_q\}$).
\end{lemma}

\begin{proof}
By choice of $\tilde{c}$, $P$ minimizes original cost $\delta$ and, subject to that, minimizes the number of arcs $q$ in the full weighted exchange graph.
Hence $P$ is simple, has no internal vertices in $S \cup T$, and after the potential update $(a', b')$, every arc of $P$ is tight.
Moreover, $P$ has no \emph{forward tight chord}: if an arc $v_i \to v_j$ with $j \ge i + 2$ were tight under $(a', b')$, then its original cost would equal $z_{v_j} - z_{v_i} = \dist(S, v_j) - \dist(S, v_i)$, so shortcutting $P$ via $v_i \to v_j$ would yield an $S$--$T$ path of the same original cost $\delta$ with strictly fewer arcs, contradicting minimality of $\tilde{c}(P)$.

Because Layer-1 arcs go from $A$ to $E' \setminus A$ and Layer-2 arcs go from $E' \setminus B$ to $B$, and every internal vertex $v_1, \dots, v_{q - 1}$ lies in either $A \cap B$ or $E' \setminus (A \cup B)$, the internal vertices strictly alternate between $A \cap B$ and $E' \setminus (A \cup B)$ and the arcs strictly alternate between Layer~1 and Layer~2.
(The source $v_0 \in A \setminus B$ has only outgoing arcs---either Layer~1 or Layer~2---and the target $v_q \in B \setminus A$ has only incoming arcs---either Layer~1 or Layer~2.)

We verify that $A'$ is a basis of the optimal-face matroid $\M_1[a']$.
Every Layer-1 arc $x_i \to y_i$ on $P$ is tight ($a'_{x_i} = a'_{y_i}$) and satisfies $A - x_i + y_i \in \cB(\M_1)$, so $A - x_i + y_i$ is a basis of $\M_1[a']$.
Thus the fundamental circuit $C_i = C_{\M_1[a']}(A, y_i)$ contains $x_i$.
Furthermore, $C_i$ contains no $x_j$ with $j < i$: otherwise $A - x_j + y_i$ would be a basis of $\M_1[a']$, forcing $a'_{x_j} = a'_{y_i}$ and hence making $x_j \to y_i$ a forward tight chord in Layer~1, a contradiction.
Since $|A'| = |A| = k$, it suffices to show $A \subseteq \cl_{\M_1[a']}(A')$.
Every element of $A \setminus \{x_1, \dots, x_{p_1}\}$ already belongs to $A'$.
By descending induction on $i = p_1, p_1 - 1, \dots, 1$, every element of $C_i \setminus \{x_i\}$ is either $y_i \in A'$, an element of $A \setminus \{x_1, \dots, x_{p_1}\} \subseteq A'$, or some $x_\ell$ with $\ell > i$ (already in $\cl_{\M_1[a']}(A')$ by induction); hence $x_i \in \cl_{\M_1[a']}(A')$.
Thus $A'$ is a basis of $\M_1[a']$, i.e., $A'$ maximizes $a'$ in $\M_1$.

Symmetrically, in $\M_2[b']$, no forward tight Layer-2 chord $u_j \to w_i$ ($j < i$) exists, so for every $j \in [p_2]$ the fundamental circuit $C_{\M_2[b']}(B, u_j)$ contains $w_j$ and no $w_i$ with $i > j$.
By ascending induction on $j = 1, \dots, p_2$ (descending order along the reversed path), every $w_j$ lies in $\cl_{\M_2[b']}(B')$, so $B'$ is a basis of $\M_2[b']$.

Finally, check membership changes: every internal vertex in $A \cap B$ leaves both $A$ and $B$; every internal vertex in $E' \setminus (A \cup B)$ enters both $A$ and $B$; $v_0 \in A \setminus B$ either leaves $A$ (if the first arc is Layer~1, ending outside $A' \cup B'$) or enters $B$ (if the first arc is Layer~2, ending in $A' \cap B'$); and $v_q \in B \setminus A$ either enters $A$ (if the last arc is Layer~1, ending in $A' \cap B'$) or leaves $B$ (if the last arc is Layer~2, ending outside $A' \cup B'$).
In all four endpoint-layer combinations, both $v_0$ and $v_q$ leave the symmetric difference $A \triangle B$, and because $|A'| = |B'| = k$, we obtain $|A' \cap B'| = k - \frac{1}{2}|A' \triangle B'| = k - \frac{1}{2}(|A \triangle B| - 2) = |A \cap B| + 1$.
\end{proof}

\subsection{Summing the bit costs and proving Theorem~\ref{thm:weighted}} \label{subsec:sum_bits}

Algorithm~\ref{alg:weighted_full} combines Sections~\ref{sec:reduction}--\ref{sec:completion} into the complete algorithm for weighted matroid intersection.

\begin{algorithm}[htbp]
    \caption{Weighted matroid intersection via integral price splitting and exact completion}
    \label{alg:weighted_full}
    \KwInput{Independence oracles for $\M_1, \M_2$ on $E$ ($|E| = n \ge 1$); integer weights $w \in [-W, W]^E$ ($W \ge 1$).}
    \KwOutput{A maximum-weight common independent set $I^* \in \I_1 \cap \I_2$.}
    Compute a maximal common independent set $I$ by a greedy scan; if $I = \emptyset$, \Return{$\emptyset$}. \\
    Set $k \gets \min\{n, 2|I|\}$, pad $\M_1, \M_2$ with $k$ free dummies $D$ and truncate both to rank $k$ on $E'$ ($m = n + k \le 2n$). Set $w^+_e \gets \max\{0, w_e\}$ for $e \in E$ and $w^+_e \gets 0$ for $e \in D$. \\
    Set $D_{\mathrm{ep}} \gets 32\lceil \log(2m) \rceil$, $J_0 \gets 1 + \lceil \log m \rceil$, $P \gets 1 + D_{\mathrm{ep}} J_0$, and let $\sigma$ be the largest inverse power of two at most $1 / (2 P \lceil \sqrt{k} \rceil)$. \\
    Initialize $v \gets 0$, $\bar{a} \gets 0$, $\bar{b} \gets 0$, $Z \gets D$. \\
    \For{each bit vector $\beta \in \{0, 1\}^m$ of $w^+$ from MSB to LSB ($\lceil \log(W + 1) \rceil$ bits)}{
        Set $u \gets 2v + \beta$, $a_0 \gets 2\bar{a}$, $b_0 \gets 2\bar{b} + \beta$. \\
        Run Lemma~\ref{lem:price_splitting} with $(a_0, b_0)$, $d = 0$, and precision $\sigma$ to obtain $(a, b, d')$. \\
        Run Algorithm~\ref{alg:forest_recovery} on $(a, b, d')$ to obtain optimal bases $A$ of $\M_1[a]$ and $B$ of $\M_2[b]$. \\
        Set $M \gets k + 2k(H + 1)$ and $\widetilde{M} \gets (m + 1)M + m$. \\
        \While{$A \neq B$}{
            Form Jo's two-layer weighted exchange graph for $(A, B, a, b)$ with modified lengths $\tilde{c} = (m + 1)c + 1$. \\
            Run Lemma~\ref{lem:capped_distances} from $S = A \setminus B$ with cap $\widetilde{M}$ to get modified distances and supporting subgraph $H_{\mathrm{sup}}$. \\
            Recover original distances $\dist(S, x) = \lfloor \widetilde{\dist}(S, x) / (m + 1) \rfloor$ (for finite entries), set $\delta \gets \min_{t \in B \setminus A} \dist(S, t)$, $z_x \gets \min\{\delta, \dist(S, x)\}$, and update $a \gets a + z$, $b \gets b - z$. \\
            Find a shortest $S$--$(B \setminus A)$ path $P$ in $H_{\mathrm{sup}}$ under $\tilde{c}$ and update $(A, B)$ by simultaneous exchange (Lemma~\ref{lem:simultaneous_exchange}).
        }
        Set $v \gets u$, $\bar{a} \gets a$, $\bar{b} \gets b$, $Z \gets A$ ($= B$).
    }
    \Return{$I^* = \{e \in Z \cap E : w_e > 0\}$.}
\end{algorithm}

\begin{proof}[Proof of Theorem~\ref{thm:weighted}]
\emph{Correctness.}
If $r = 0$, Line~1 returns $\emptyset$ in $2n$ queries.
Otherwise $1 \le r \le k \le 2r$, and every bit phase maintains the invariant that $\bar{a} + \bar{b} = v$ are integers and $Z$ is a common basis maximizing both $\bar{a}$ in $\M_1$ and $\bar{b}$ in $\M_2$.
At each bit, Lemma~\ref{lem:price_splitting} (with $d = 0$) and Algorithm~\ref{alg:forest_recovery} produce integral prices $a + b = u$ and optimal bases $A, B$ satisfying~\eqref{eq:basis_overlap}, i.e., $k - |A \cap B| \le P \sigma k / 2$.
By Lemma~\ref{lem:path_exists},~\eqref{eq:cap_M}, and Lemma~\ref{lem:simultaneous_exchange}, each iteration of the completion loop maintains $a + b = u$, keeps $A$ and $B$ optimal for $a$ and $b$, and increases $|A \cap B|$ by $1$.
When the loop terminates at $A = B$, the common basis $Z = A$ separately maximizes $a$ in $\M_1$ and $b$ in $\M_2$, restoring the invariant for prefix $u$.
After the final bit ($v = w^+$), for any common basis $X$ we have $w^+(X) = \bar{a}(X) + \bar{b}(X) \le \bar{a}(Z) + \bar{b}(Z) = w^+(Z)$, so $Z$ is a maximum-$w^+$-weight common basis, and deleting dummies and originally nonpositive elements yields an exact maximum-weight common independent set $I^* \in \I_1 \cap \I_2$.
Since both Lemmas~\ref{lem:price_splitting} and~\ref{lem:capped_distances} are Las Vegas, Algorithm~\ref{alg:weighted_full} is Las Vegas.

\emph{Query complexity and bit length.}
With $\sigma$ chosen as the largest inverse power of two at most $1/(2 P \lceil \sqrt{k} \rceil)$, we have $1/\sigma = \Theta(P\sqrt{k}) = \Theta(\sqrt{k}\log^2(2m))$ (polynomial in $m$, with $\sigma \le 1/2$).
By~\eqref{eq:basis_overlap}, the number of exact completion iterations per bit is at most $P \sigma k / 2 \le \frac{1}{4}\sqrt{k} = O(\sqrt{k})$.
By~\eqref{eq:refinement_cost} and Lemma~\ref{lem:capped_distances}, the expected number of input independence queries at one bit is
\begin{equation*}
    O\!\left(\frac{P m A(m)}{\sigma} + P \sigma k \cdot m B(m)\right)
    = O\!\left(P^2 m A(m) \sqrt{k} + m B(m) \sqrt{k}\right)
    = m B(m) \sqrt{k},
\end{equation*}
where the last equality absorbs the polylogarithmic factor $P^2$ and $A(m) = \exp(O(\sqrt{\log(2m)}))$ into $B(m) = \exp(O((\log(2m))^{2/3}(\log\log(4m))^{1/3}))$.
Summing over $\lceil \log(W + 1) \rceil = O(\log(2W))$ bits and using $m \le 2n$ and $k \le 2r$ gives $n B(n)\sqrt{r + 1}\log(2W)$ expected independence queries.

Finally, track the bit length of the integral prices: each bit doubles the starting prices, Lemma~\ref{lem:price_splitting} shifts them by at most $H + 1 = \poly(m)$, and each of the $O(\sqrt{k})$ completion updates shifts them by at most $M = \poly(m)$.
Hence after $t \le \lceil \log(W + 1) \rceil$ bits, $\|\bar{a}\|_\infty, \|\bar{b}\|_\infty \le 2^t \cdot \poly(m)$, so all integral prices have $O(\log(2W) + \log(2m))$ bits throughout the algorithm.
Since the expected local work of Lemmas~\ref{lem:price_splitting} and~\ref{lem:capped_distances} is polynomial in the input bit length, the overall expected local work is polynomial in $n \log(2W)$.
\end{proof}

\subsection{Unit weights without scaling} \label{subsec:unweighted}

With all weights equal to $1$, Theorem~\ref{thm:weighted} already yields $n B(n)\sqrt{r}$ expected independence queries for $r \ge 1$.
We now prove Corollary~\ref{cor:unweighted} via a direct unweighted variant without weight scaling that uses only reachability in completion and yields an $n A(n)/\eps$-query $(1 - \eps)$-approximation bypassing Section~\ref{sec:capped_distances} altogether.

\begin{proof}[Proof of Corollary~\ref{cor:unweighted}]
First scan $E$ once to find a maximal common independent set $I$ ($2n$ queries).
If $I = \emptyset$, return $\emptyset$ ($r = 0$).
Otherwise $1 \le r \le \min\{n, 2|I|\} \le 2r$.

\subparagraph*{A rank trial.}
For a candidate rank $t \in \{1, \dots, \min\{n, 2|I|\}\}$, first check by two greedy scans ($2n$ queries) that $\rk_1(E) \ge t$ and $\rk_2(E) \ge t$; if either fails, reject $t$ (since $t > r$).
Otherwise truncate both $\M_1$ and $\M_2$ to rank $t$ on the original ground set $E$ (no dummies needed, so $m = n$ and $k = t$).
Invoke Lemma~\ref{lem:price_splitting} with $a_0 = b_0 = 0$, $d = 0$, and precision $\sigma$ (specified below).
Note that $F(0) = h_1(0) + h_2(0) = 0$; if a common basis $Z$ of size $t$ existed, then $F(p) \ge p(Z) - p(Z) = 0$ for all $p$, so Outcome~1 ($F(0) - F(p) > t$, i.e., $F(p) < -t < 0$) deterministically certifies $t > r$, in which case we reject $t$.
On Outcome~2, run Algorithm~\ref{alg:forest_recovery} with $k = t$ and $m = n$ to obtain bases $A, B$ of the rank-$t$ truncations satisfying $t - |A \cap B| \le P \sigma t / 2$ (where $P = 1 + 32\lceil\log(2n)\rceil(1 + \lceil\log n\rceil) = O(\log^2(2n))$).

\subparagraph*{(ii) Unweighted $(1 - \eps)$-approximation.}
If $\eps < 1/n$, we simply run the exact unweighted algorithm of part~(i) below, whose expected query cost $n B(n)\sqrt{r} \le n^{3/2} B(n)$ is bounded by $n A(n) / \eps$ (as $B(n) = n^{o(1)} \ll \sqrt{n}$ and $1/\eps > n$).
Assume therefore that $1/n \le \eps < 1$, and let $\sigma$ be the largest inverse power of two at most $\eps / (2P)$; then $1/\sigma = O(P/\eps) = O(n \log^2(2n))$ has polynomial inverse precision and $\sigma \le 1/2$.
In any rank trial $t$ that reaches Outcome~2, the bases $A, B$ yield a common independent set $A \cap B$ of size $|A \cap B| \ge (1 - P\sigma/2) t \ge (1 - \eps) t$, and we accept $t$.

Perform binary search maintaining an accepted lower endpoint $\mathrm{lo}$ (initially $0$, storing $\emptyset$) and an exclusive upper endpoint $\mathrm{hi}$ (initially $\min\{n, 2|I|\} + 1 > r$).
While $\mathrm{hi} - \mathrm{lo} > 1$, run a rank trial at $\mathrm{mid} = \lfloor (\mathrm{lo} + \mathrm{hi})/2 \rfloor$: if accepted, update $\mathrm{lo} \gets \mathrm{mid}$ and keep the returned set of size $\ge (1 - \eps)\mathrm{mid}$; if rejected, update $\mathrm{hi} \gets \mathrm{mid}$.
Because rejection occurs only upon a deterministic certificate that $\mathrm{mid} > r$, the invariant $\mathrm{hi} > r$ is preserved without needing monotonicity for $t > r$.
Upon termination, $\mathrm{hi} = \mathrm{lo} + 1 > r$ forces $\mathrm{lo} \ge r$, so the retained set has size at least $(1 - \eps)\mathrm{lo} \ge (1 - \eps) r$.
There are $O(\log(2n))$ trials, each costing $O(P n A(n)/\sigma) = O(P^2 n A(n)/\eps)$ expected queries; absorbing $P^2 \log(2n)$ into $A(n)$ yields $n A(n)/\eps$ expected queries (and skips Section~\ref{sec:capped_distances} entirely).

\subparagraph*{(i) Exact unweighted optimization via reachability.}
In each rank trial $t$, set $\sigma$ to be the largest inverse power of two at most $1/(2 P \lceil \sqrt{t} \rceil)$, obtaining bases $A, B$ of the rank-$t$ truncations with $t - |A \cap B| \le P \sigma t / 2 = O(\sqrt{t})$.
Reset both score vectors to zero ($a = b = 0$), so every basis of the rank-$t$ truncation is optimal.
While $A \neq B$, test reachability from $S = A \setminus B$ to $T = B \setminus A$ in the unweighted exchange graph (for instance, by invoking Lemma~\ref{lem:capped_distances} with all arc lengths $0$ and cap $1$, or any Las Vegas reachability routine using $n^{1+o(1)}$ expected row tests).
If no $S$--$T$ path exists, then the reachable set $R$ satisfies~\eqref{eq:no_path_cert}, deterministically certifying $t > r$, so we reject $t$.

Otherwise, take any simple $S$--$T$ path $P = (v_0, \dots, v_q)$ in the supporting subgraph with no internal vertices in $S \cup T$ (whose internal vertices strictly alternate between $A \cap B$ and $E \setminus (A \cup B)$ and whose arcs strictly alternate between Layer~1 and Layer~2).
We eliminate all forward chords in two $O(n\log(2n))$-query passes:
\begin{enumerate}[(a)]
    \item \emph{Pass~1 (Layer~1, arcs into rows):} Traverse the surviving path from left to right.
    Whenever we visit the head $v_i$ of a Layer-1 arc $v_{i - 1} \to v_i$, let $c_1, \dots, c_\ell$ be the earlier Layer-1 columns (vertices in $A$) on the currently surviving prefix in path order (note $c_\ell = v_{i - 1}$).
    By binary search over prefixes $\{c_1, \dots, c_j\}$ ($O(\log(2n))$ row tests), find the smallest $j$ such that $v_i$ has an incoming Layer-1 arc from $c_j$; if $c_j \neq v_{i - 1}$, shortcut the path by deleting all vertices strictly between $c_j$ and $v_i$ and replacing the entering arc by the Layer-1 arc $c_j \to v_i$.
    Because $c_j \in A$ cannot be entered by a Layer-1 arc, the shortcut preserves layer alternation, and later shortcuts only delete vertices so no forward Layer-1 chord can remain at the end of Pass~1.
    \item \emph{Pass~2 (Layer~2, arcs out of rows):} Traverse the surviving path from right to left.
    Whenever we visit the tail $v_i$ of a Layer-2 arc $v_i \to v_{i + 1}$, find by binary search its latest Layer-2 out-neighbor $c_j \in B$ among all later Layer-2 columns on the surviving suffix, and shortcut directly from $v_i$ to $c_j$ if that skips any vertices.
    Since shortcuts only remove vertices, no previously excluded Layer-1 chord can be reintroduced, and at the end of Pass~2 the surviving path has no forward Layer-1 chord $x_j \to y_i$ ($j < i$) between its Layer-1 arcs and no forward Layer-2 chord $u_j \to w_i$ ($j < i$) between its Layer-2 arcs, which is all that the proof of Lemma~\ref{lem:simultaneous_exchange} requires.
\end{enumerate}
Applying the simultaneous exchange of Lemma~\ref{lem:simultaneous_exchange} (with $a' = b' = 0$) along the chordless path yields new bases $A', B'$ of the rank-$t$ truncations with $|A' \cap B'| = |A \cap B| + 1$.
Accept $t$ precisely when $A = B$, certifying a common independent set of size $t$.
Each trial runs at most $O(\sqrt{t})$ reachability searches (including a possible final failed search), costing $O(P^2 n A(n)\sqrt{t} + \sqrt{t} \cdot n B(n)) = n B(n)\sqrt{t}$ expected queries.
Binary search over $t \in [1, \min\{n, 2|I|\}]$ uses $O(\log(2n))$ trials with $t \le 2r$ throughout, giving $n B(n)\sqrt{r}$ expected independence queries.
\end{proof}

% ============================================================================
% price_splitting_proof.tex
% ============================================================================
\section{Proof of the Integral Price-Splitting Lemma} \label{sec:price_splitting_proof}

In Sections~\ref{sec:price_splitting_proof}--\ref{sec:proximal}, we prove Lemma~\ref{lem:price_splitting} (restated below).
Throughout these three sections, we let $n$ denote the local ground-set size (written $m$ in Lemma~\ref{lem:price_splitting}), and we set
\begin{equation*}
    Q = [-1, 1]^n \qquad \text{and} \qquad \lambda = \frac{k}{n} \in (0, 1].
\end{equation*}

\lempricesplitting*

Our strategy is to refine the perturbation scale geometrically across $J + 1$ stages, re-centering each stage's linear correction to the slope of the preceding stage's averaged supporting plane so that the total cost across all stages remains within a logarithmic factor of a single stage.
At the end of the final stage, all returned bases are evaluated so close to a single center that one common circular-gap shift rounds every perturbed score vector to the same integral split $(a, b)$ with $a + b = a_0 + b_0$.

\subsection{The single-scale optimization step and parameters} \label{subsec:step_interface}

For a scale $0 < \gamma < 1$ and a power of two $T \ge n + 1$, Section~\ref{sec:kinetic} constructs a finite randomized family of $BT$ pairs of perturbations $(\xi_{1t}, \xi_{2t})$ (indexed by leaf-time pairs $t$) satisfying $\|\xi_{1t}\|_\infty, \|\xi_{2t}\|_\infty \le K \gamma / 2$ deterministically, and defines the smoothed objective
\begin{equation} \label{eq:smoothed_f}
    f(p) = \E_t\bigl[h_1(a_0 + p + \xi_{1t}) + h_2(b_0 - p + \xi_{2t})\bigr],
\end{equation}
where $\E_t$ is the uniform average over the fixed family.
Since every basis has cardinality $k$, we immediately have the uniform approximation bound
\begin{equation} \label{eq:f_vs_F}
    |f(p) - F(p)| \le K \gamma k \qquad \text{for all } p \in \bR^n.
\end{equation}
Here $K$ is a fixed polynomial in $2^{\lceil \sqrt{\log(2n)} \rceil}$ and $\lceil \log(4nT / \gamma) \rceil$.

In Section~\ref{sec:proximal}, we prove the following proximal step guarantee, holding conditional on a \emph{good} perturbation family (defined simultaneously across the box $\|p\|_\infty \le 2H + 4$ around $0$, where $H \le T$, with exponential failure probability) and on all history prior to the step.

\begin{lemma}[Proximal step guarantee; proved in Section~\ref{sec:proximal}] \label{lem:proximal_step}
Condition on a good perturbation family for $(\M_1, \M_2)$ at scale $\gamma$ and on the history before the step.
Given $\|z\|_\infty \le 2H$, $0 < \rho \le \gamma$, and a rational vector $\beta \in \bR^n$, one can compute a rational $u \in Q$ together with the two full lists of maximizing bases at $v = z + \rho u$ in the perturbed supports $a_0 + v + \xi_{1t}$ and $b_0 - v + \xi_{2t}$.
Let $b \in \partial f(v)$ be the difference of their average incidence vectors.
Then:
\begin{enumerate}[(i)]
    \item The step uses at most $K n$ expected independence queries (all insertions into known independent sets).
    \item The observable optimality residual $r = \max_{x \in Q} (b + \beta + \lambda u) \cdot (u - x)$ satisfies
    \begin{equation} \label{eq:step_residual}
        \E[r] \le \frac{K n^{3/2}(1 + \|\beta\|_\infty)}{T}.
    \end{equation}
    \item On the good event, each of the two returned basis lists has total variation (sum of symmetric differences between consecutive bases) at most $K n$.
\end{enumerate}
\end{lemma}

\subparagraph*{Parameter settings.}
Fix a sufficiently large absolute integer constant $C$, and define
\begin{align}
    L &= \Bigl(2^{\lceil \sqrt{\log(2n)} \rceil} \lceil \log(4n/\sigma) \rceil\Bigr)^C,
    & H &= \text{first power of two at least } L^6 / \sigma, \nonumber \\
    T &= \text{first power of two at least } (4nH)^{32},
    & J &= \lceil \log(16nH) \rceil, \label{eq:ps_params} \\
    \gamma_j &= 2^{-j - 1},
    & R_j &= H \gamma_j \qquad (j = 0, 1, \dots, J). \nonumber
\end{align}
Because $\log H = O(\log L + \log(1/\sigma)) = O(\log(4n/\sigma))$, we have $\log(4nT/\gamma_j) = O(\log(4n/\sigma))$ for every stage $j \in \{0, \dots, J\}$.
Since $K$ depends only polynomially on $2^{\lceil \sqrt{\log(2n)} \rceil}$ and $\lceil \log(4nT/\gamma_j) \rceil$ and $J + 1 = O(\log(4n/\sigma))$, taking $C$ sufficiently large guarantees
\begin{equation} \label{eq:L_dom}
    L \ge \max\{100,\; K,\; J + 1\} \qquad \text{at every stage } j \in \{0, \dots, J\}.
\end{equation}
In particular, when $\sigma$ has polynomial inverse precision ($1/\sigma \le n^{O(1)}$), we have $\log(4n/\sigma) = O(\log(2n))$ and therefore $L = \exp(O(\sqrt{\log(2n)}))$ and $H = A(n)/\sigma$ is polynomial in $n$.

\subsection{Averaging the supporting planes} \label{subsec:averaging}

Draw $J + 1$ independent perturbation families for the scales $\gamma_0, \dots, \gamma_J$, and denote the stage-$j$ smoothed objective~\eqref{eq:smoothed_f} by $f_j$.
Initialize $p_{-1} = 0$ and $g_{-1} = d$.

At each stage $j = 0, 1, \dots, J$, abbreviate $c = p_{j - 1}$, $a = g_{j - 1}$, $\gamma = \gamma_j$, $R = R_j$, and define the linearly shifted objective
\begin{equation*}
    \phi(p) = f_j(p) - a \cdot p.
\end{equation*}
Set $N = 8H$, $A_i = H + i$ ($0 \le i \le N$), and $v_0 = c$.
For $i = 1, 2, \dots, N$, invoke Lemma~\ref{lem:proximal_step} at scale $\gamma$ with
\begin{equation} \label{eq:stage_step_inputs}
    z_i = \frac{A_{i - 1} v_{i - 1} + c}{A_i}, \qquad
    \rho_i = \frac{R}{A_i}, \qquad
    \beta_i = \sum_{s = 1}^{i - 1} (b_s - a) - a,
\end{equation}
obtaining outputs $u_i \in Q$, $v_i = z_i + \rho_i u_i$, $b_i \in \partial f_j(v_i)$, and residual $r_i = \max_{x \in Q}(b_i + \beta_i + \lambda u_i) \cdot (u_i - x)$.

Observe first that $A_i v_i = A_i(z_i + \rho_i u_i) = A_{i - 1} v_{i - 1} + c + R u_i$.
Subtracting $A_i c = A_{i - 1} c + c$ gives $A_i(v_i - c) = A_{i - 1}(v_{i - 1} - c) + R u_i$, and unrolling from $v_0 = c$ yields $A_i(v_i - c) = R \sum_{s = 1}^i u_s$.
Since $\|u_s\|_\infty \le 1$, we obtain
\begin{equation} \label{eq:vi_radius}
    \|v_i - c\|_\infty \le \frac{i R}{A_i} \le \frac{N R}{H + N} = \frac{8}{9} R \qquad \text{for all } 1 \le i \le N.
\end{equation}
Because $\sum_{j = 0}^J R_j = H \sum_{j = 0}^J 2^{-j - 1} < H$, every iterate $p_j := v_N$ satisfies $\|p_j\|_\infty < \frac{8}{9} H < H$, every center $z_i$ satisfies $\|z_i\|_\infty < 2H$, and $\rho_i = H\gamma_j / (H + i) < \gamma_j$, verifying the hypotheses of Lemma~\ref{lem:proximal_step}.

At the end of stage $j$, set $p_j = v_N$ and define the averaged supporting hyperplane, average slope, and approximation error:
\begin{equation} \label{eq:Lj_def}
    L_j(x) = \frac{1}{N} \sum_{i = 1}^N \bigl[f_j(v_i) + b_i \cdot (x - v_i)\bigr], \qquad
    g_j = \frac{1}{N} \sum_{i = 1}^N b_i, \qquad
    E_j = f_j(p_j) - L_j(p_j).
\end{equation}
By convexity of $f_j$ and $b_i \in \partial f_j(v_i)$, we have $L_j(x) \le f_j(x)$ for all $x \in \bR^n$, the gradient of the affine function $L_j$ is $g_j$, and $E_j \ge 0$.
At the end of stage $j = 0$, we check directly by four greedy scans ($4n$ queries) whether $F(0) - F(p_0) + d \cdot p_0 > k$; if so, we immediately return $p = p_0$ as Outcome~1 of Lemma~\ref{lem:price_splitting}.

\begin{lemma}[Stage inequality and slope tracking] \label{lem:stage_ineq}
Suppose $\sum_{i = 1}^N r_i \le k$ during stage $j$. Then
\begin{equation} \label{eq:stage_ineq}
    E_j + \frac{R_j}{9} \|g_j - g_{j - 1}\|_1 \le \frac{1}{8}\bigl(\phi(p_{j - 1}) - \phi(p_j)\bigr) + \frac{3}{16} \gamma_j k.
\end{equation}
Moreover, if stage $0$ does not produce Outcome~1 and every stage $j \in \{0, \dots, J\}$ satisfies $\sum_{i = 1}^N r_i \le k$, then for every $j \in \{0, \dots, J\}$,
\begin{equation} \label{eq:stage_induction}
    E_j + \frac{R_j}{9}\|g_j - g_{j - 1}\|_1 \le 3 L \gamma_j k,
\end{equation}
and consequently $\|g_J - d\|_1 \le \sigma k$.
\end{lemma}

\begin{proof}
Fix stage $j$ and write $c = p_{j - 1}$, $a = g_{j - 1}$, $\gamma = \gamma_j$, $R = R_j$.
For $0 \le i \le N$ and $x \in Q$, define the convex quadratic potential
\begin{equation*}
    \psi_i(x) = \frac{R \lambda}{2}\|x\|_2^2 + \sum_{s = 1}^i \bigl[\phi(v_s) + (b_s - a) \cdot (c + R x - v_s)\bigr].
\end{equation*}
Note that $\min_{x \in Q} \psi_0(x) = 0$.
For each $1 \le i \le N$, the gradient at $u_i$ is $\nabla \psi_i(u_i) = R\bigl(\lambda u_i + \sum_{s = 1}^i (b_s - a)\bigr) = R(b_i + \beta_i + \lambda u_i)$ by~\eqref{eq:stage_step_inputs}.
By convexity of $\psi_i$, for every $x \in Q$,
\begin{equation*}
    \psi_i(x) \ge \psi_i(u_i) + \nabla \psi_i(u_i) \cdot (x - u_i) \ge \psi_i(u_i) - R r_i,
\end{equation*}
and hence $\min_Q \psi_i \ge \psi_i(u_i) - R r_i$.
On the other hand, using $A_i v_i = A_{i - 1} v_{i - 1} + c + R u_i$ and $A_i = A_{i - 1} + 1$, we have $c + R u_i - v_i = A_{i - 1}(v_i - v_{i - 1})$.
Since $b_i - a \in \partial \phi(v_i)$, the supporting-hyperplane inequality for $\phi$ at $v_i$ gives $(b_i - a) \cdot (v_i - v_{i - 1}) \ge \phi(v_i) - \phi(v_{i - 1})$.
Therefore,
\begin{align*}
    \min_Q \psi_i
    &\ge \psi_{i - 1}(u_i) + \phi(v_i) + A_{i - 1}(b_i - a) \cdot (v_i - v_{i - 1}) - R r_i \\
    &\ge \min_Q \psi_{i - 1} + A_i \phi(v_i) - A_{i - 1} \phi(v_{i - 1}) - R r_i.
\end{align*}
Summing over $i = 1, \dots, N$ telescopes to
\begin{equation*}
    \min_Q \psi_N \ge A_N \phi(p_j) - A_0 \phi(c) - R \sum_{i = 1}^N r_i \ge (H + N)\phi(p_j) - H \phi(c) - R k,
\end{equation*}
using $v_0 = c$, $v_N = p_j$, and $\sum_{i = 1}^N r_i \le k$.
Now evaluate $\psi_N(x)$ at an arbitrary $x \in Q$.
Since $\|x\|_2^2 \le n$ and $\lambda n = k$, we have $\frac{R\lambda}{2}\|x\|_2^2 \le \frac{1}{2} R k$.
Moreover, expanding $\phi(v_s) = f_j(v_s) - a \cdot v_s$ simplifies the sum in $\psi_N(x)$ to
\begin{equation*}
    \sum_{s = 1}^N \bigl[f_j(v_s) + b_s \cdot (c + R x - v_s)\bigr] - N a \cdot (c + R x)
    = N\bigl[L_j(c + R x) - a \cdot (c + R x)\bigr].
\end{equation*}
Substituting into $\psi_N(x) \ge (H + N)\phi(p_j) - H\phi(c) - R k$ and rearranging gives
\begin{equation*}
    N\bigl[\phi(p_j) - L_j(c + R x) + a \cdot (c + R x)\bigr] \le H\bigl[\phi(c) - \phi(p_j)\bigr] + \frac{3}{2} R k.
\end{equation*}
Because $L_j$ is affine with slope $g_j$, we have $L_j(c + R x) = L_j(p_j) + g_j \cdot (c + R x - p_j)$, so the bracket on the left equals
\begin{equation*}
    \bigl[f_j(p_j) - L_j(p_j)\bigr] + (g_j - a) \cdot (p_j - c) - R (g_j - a) \cdot x
    = E_j + (g_j - a) \cdot (p_j - c) - R(g_j - a) \cdot x.
\end{equation*}
Maximizing over $x \in Q = [-1, 1]^n$ sets $-R(g_j - a) \cdot x = R\|g_j - a\|_1$, and~\eqref{eq:vi_radius} gives $(g_j - a) \cdot (p_j - c) \ge -\|p_j - c\|_\infty \|g_j - a\|_1 \ge -\frac{8}{9} R \|g_j - a\|_1$, leaving interior margin $\frac{R}{9}\|g_j - a\|_1$.
Dividing by $N = 8H$ (and recalling $R = H \gamma$) proves~\eqref{eq:stage_ineq}.

We now prove~\eqref{eq:stage_induction} by induction on $j = 0, \dots, J$.
For $j = 0$, $c = 0$, $a = d$, and $\gamma_0 = 1/2$.
Because stage~$0$ did not return Outcome~1, $F(0) - F(p_0) + d \cdot p_0 \le k$, so~\eqref{eq:f_vs_F} yields
\begin{equation*}
    \phi(0) - \phi(p_0) = f_0(0) - f_0(p_0) + d \cdot p_0 \le k + 2 K \gamma_0 k = (2 + 2K)\gamma_0 k.
\end{equation*}
Plugging this into~\eqref{eq:stage_ineq} gives $E_0 + \frac{R_0}{9}\|g_0 - d\|_1 \le \bigl(\frac{2 + 2K}{8} + \frac{3}{16}\bigr)\gamma_0 k \le 3 L \gamma_0 k$ by~\eqref{eq:L_dom}.

For $j \ge 1$, the affine lower bound $L_{j - 1} \le f_{j - 1}$ has slope $a = g_{j - 1}$, so $L_{j - 1}(p_j) - a \cdot p_j = L_{j - 1}(c) - a \cdot c = f_{j - 1}(c) - E_{j - 1} - a \cdot c$.
Consequently, $f_{j - 1}(c) - f_{j - 1}(p_j) - a \cdot (c - p_j) \le E_{j - 1}$.
Using~\eqref{eq:f_vs_F} and $\gamma_{j - 1} = 2\gamma_j$, we have $\|f_j - f_{j - 1}\|_\infty \le K(\gamma_j + \gamma_{j - 1})k = 3 K \gamma_j k$, and therefore
\begin{equation*}
    \phi(c) - \phi(p_j) \le E_{j - 1} + 2\|f_j - f_{j - 1}\|_\infty \le E_{j - 1} + 6 K \gamma_j k.
\end{equation*}
By the induction hypothesis, $E_{j - 1} \le 3 L \gamma_{j - 1} k = 6 L \gamma_j k$.
Substituting into~\eqref{eq:stage_ineq} and using $K \le L$ from~\eqref{eq:L_dom} gives
\begin{equation*}
    E_j + \frac{R_j}{9}\|g_j - g_{j - 1}\|_1
    \le \frac{1}{8}(6 L + 6 K)\gamma_j k + \frac{3}{16}\gamma_j k
    \le \left(\frac{3}{2} L + \frac{3}{16}\right)\gamma_j k
    \le 3 L \gamma_j k,
\end{equation*}
completing the induction.

Finally, since $R_j = H \gamma_j$,~\eqref{eq:stage_induction} implies $\|g_j - g_{j - 1}\|_1 \le 27 L k / H$ for every $j$.
Summing over $j = 0, \dots, J$ and using $H \ge L^6/\sigma$ and $L \ge \max\{100, J + 1\}$ from~\eqref{eq:ps_params}--\eqref{eq:L_dom} yields
\begin{equation*}
    \|g_J - d\|_1 \le \sum_{j = 0}^J \|g_j - g_{j - 1}\|_1 \le \frac{27 L(J + 1)k}{H} \le \frac{27}{L^4} \sigma k \le \sigma k. \qedhere
\end{equation*}
\end{proof}

\subsection{One common shift for every basis, verification, and finite arithmetic} \label{subsec:common_shift}

\subparagraph*{Rounding to exact integer prices.}
Let $c = p_{J - 1}$ be the incoming center of the final stage $J$, and set $c_1 = a_0 + c$, $c_2 = b_0 - c$, and $u = a_0 + b_0 = c_1 + c_2 \in \bZ^n$.
Every maximizing basis returned during stage~$J$ (across all $i \in [N]$ and all indices $t$) is evaluated at a score vector $a_0 + v_i + \xi_{1t}$ (on side~$1$) or $b_0 - v_i + \xi_{2t}$ (on side~$2$).
By~\eqref{eq:vi_radius},~\eqref{eq:ps_params}, and $K \le L < H$, every such score vector differs from $c_1$ (resp.\ $c_2$) in $\ell_\infty$-norm by at most
\begin{equation*}
    \|v_i - c\|_\infty + \frac{K \gamma_J}{2} \le (H + K)\gamma_J < 2H \cdot 2^{-J - 1} \le \frac{2H}{32 n H} = \frac{1}{16n}.
\end{equation*}

Consider the $n$ breakpoints $\{-c_{1e} \bmod 1 : e \in [n]\}$ on the unit circle $\bR / \bZ$ of circumference~$1$.
The largest circular gap between consecutive breakpoints has length at least $1/n$; let $\xi \in [0, 1)$ be its midpoint (computed exactly in rational arithmetic by sorting the fractional parts).
Then every coordinate of $c_1 + \xi$ lies at distance at least $1/(2n)$ from every integer.
Because $(c_1 + \xi) + (c_2 - \xi) = u \in \bZ^n$, every coordinate of $c_2 - \xi$ also lies at distance at least $1/(2n)$ from every integer.
Define the integer score vectors
\begin{equation} \label{eq:common_rounding}
    a = \lfloor c_1 + \xi \rfloor, \qquad b = \lceil c_2 - \xi \rceil = u - a,
\end{equation}
where the equality $\lfloor c_{1e} + \xi \rfloor + \lceil u_e - (c_{1e} + \xi) \rceil = u_e$ holds because $c_{1e} + \xi \notin \bZ$.
Since $\|c\|_\infty < H$, $a_0 \in \bZ^n$, and $\xi \in [0, 1)$, we have $\|a - a_0\|_\infty = \|\lfloor c + \xi \rfloor\|_\infty \le H \le H + 1$.

Moreover, for \emph{every} actual last-stage score vector $s_1 = a_0 + v_i + \xi_{1t}$, since $\|s_1 - c_1\|_\infty \le 1/(16n) < 1/(2n)$, each coordinate $s_{1e} + \xi$ falls in the exact same open unit interval $(a_e, a_e + 1)$ as $c_{1e} + \xi$, so $\lfloor s_1 + \xi \rfloor = a$ identically.
Similarly, $\lceil s_2 - \xi \rceil = b$ for every last-stage score vector $s_2$ on side~$2$.
Because $t \mapsto \lfloor t + \xi \rfloor$ and $t \mapsto \lceil t - \xi \rceil$ are nondecreasing functions, Lemma~\ref{lem:prefix_saturation} guarantees that \emph{every} maximizing basis returned on side~$1$ (resp.\ side~$2$) in stage~$J$ maximizes $a$ in $\M_1$ (resp.\ $b$ in $\M_2$).
Hence $d' = g_J = \frac{1}{N} \sum_{i = 1}^N b_i$ belongs to $P_{\M_1}(a) - P_{\M_2}(b)$.

\subparagraph*{Acceptance, Las Vegas verification, and expected query cost.}
By increasing the absolute constants in the exponential tail bounds of Section~\ref{sec:kinetic} (noting that $\log(2(J + 1)) = O(\log T)$), a union bound over all $J + 1$ stages and both matroids ensures that all stage perturbation families are simultaneously good with probability at least $0.9$.
Conditional on all families being good, because each $b_s$ and $a = g_{j - 1}$ belong to $[-1, 1]^n$, we have $\|\beta_i\|_\infty \le 2(i - 1) + 1 \le 16H + 1$ for all $1 \le i \le N = 8H$.
Summing~\eqref{eq:step_residual} across all $J + 1$ stages and $N = 8H$ steps per stage yields
\begin{equation*}
    \E\!\left[\sum_{j = 0}^J \sum_{i = 1}^{8H} r_{j, i}\right]
    \le \frac{8H(J + 1) K n^{3/2}(16H + 2)}{T}
    \le \frac{144 H^4 n^{3/2}}{(4nH)^{32}}
    \le \frac{1}{16}
    \le \frac{k}{16}.
\end{equation*}
By Markov's inequality on the uncapped computation, conditional on all families being good: (i) the sum of all residuals exceeds $k$ with probability at most $1/16$ (so every stage simultaneously satisfies $\sum_{i = 1}^N r_i \le k$ with probability at least $15/16$), (ii) total queries exceed $32 \cdot 8H(J + 1) K n$ with probability at most $1/32$, and (iii) by Lemma~\ref{lem:proximal_step}(iii), the total list variation across the last stage is deterministically at most $8 H K n$ on each side.
Thus, with constant probability (exceeding $0.8$), an uncapped trial stays within a constant multiple of $8 H(J + 1) K n$ queries and list variation and produces a valid Outcome~1 or Outcome~2.

We cap each trial's query count and list variation at these bounds, restarting independently with fresh perturbation families on overflow or failed verification.
To obtain a \emph{Las Vegas} guarantee without ever certifying any probabilistic event:
\begin{itemize}
    \item \emph{Verifying Outcome~1:} Compute $h_1(a_0)$, $h_2(b_0)$, $h_1(a_0 + p_0)$, and $h_2(b_0 - p_0)$ by four greedy scans ($4n$ queries) and check $F(0) - F(p_0) + d \cdot p_0 > k$ in exact rational arithmetic.
    \item \emph{Verifying Outcome~2:} Check in exact rational arithmetic that $a, b \in \bZ^n$, $a + b = a_0 + b_0$, $\|a - a_0\|_\infty \le H + 1$, $\|d' - d\|_1 \le \sigma k$, and that $d'$ equals the difference of the uniform averages of the incidence vectors in the last stage's two basis lists.
    Compute $h_1(a)$ and $h_2(b)$ by two greedy scans ($2n$ queries).
    For each of the $N = 8H$ steps of stage~$J$ and each side, verify the first basis $B_1$ by $k$ insertions (checking $|B_1| = k$ and $B_1 \in \I$); for each consecutive basis $B_t$ ($t \ge 2$), check $|B_t| = k$, retain the known independent set $B_{t - 1} \cap B_t$, and test the $|B_t \setminus B_{t - 1}|$ new elements by insertions; and check locally that $a(B_t) = h_1(a)$ (resp.\ $b(B_t) = h_2(b)$).
    By the variation cap, checking all lists of stage~$J$ costs at most $O(H(k + Kn)) = O(HKn)$ insertion queries.
\end{itemize}
Reject on any overflow, excessive residual, or failed check, and restart.
Because each trial costs $O(H(J + 1) K n) = n A(n) / \sigma$ queries and succeeds with constant probability, the expected Las Vegas query cost is $n A(n)/\sigma$.

\subparagraph*{Finite rational implementation and bit-length accounting.}
All perturbations constructed in Section~\ref{sec:kinetic} use finitely many uniform random bits (rounded to multiples of $1/(128 T^2)$).
The tree size $B$, discrete time horizon $T$, stage count $J + 1$, and number of projected iterations per proximal step (Section~\ref{sec:proximal}) are all bounded by explicit polynomials in $n$ and $1/\sigma$; we take integer upper bounds on all algorithm parameters ($K, H, N$, etc.).
Notice that the stochastic updates in Section~\ref{sec:proximal} never multiply two unknown iterates: all random basis incidence vectors are $\{0, 1\}$-valued, their averages over a snapshot have denominator dividing $B T$, the rescaling factors $J_r / (h/r) \in \{0, r/h\}$ are integers, averaging over $N$ steps introduces denominator $N$, and every update coefficient ($\eta, \lambda, c$) is a prescribed rational of polynomial bit length.
Therefore, maintaining a single common denominator---multiplied at each of the polynomially many projected iterations by the denominator of the prescribed update coefficient, and preserved by coordinatewise clipping $\proj_Q$---adds only polynomially many bits across an entire proximal step.
Crucially, the returned gradient $b_i$ at the end of a step is computed from actual $\{0, 1\}$ basis lists and resets to denominator dividing $B T$, so denominators do not compound across outer steps or refinements (and $d'$ always has denominator dividing $N B T$).
All vector magnitudes are bounded by $\poly(n, 1/\sigma)$ times the supplied input magnitudes, and all checks use exact rational comparisons, giving expected local work polynomial in the input bit length.
Finally, because the good events in a fixed call to Lemma~\ref{lem:price_splitting} hold simultaneously at all prices in the box for the fixed input matroids, they allow adaptive snapshots within a call, while later calls on refined minors draw fresh perturbation families independent of the past.

% ============================================================================
% kinetic.tex
% ============================================================================
\section{Perturbed Greedy Orders and Kinetic Snapshots} \label{sec:kinetic}

In this section, we construct and analyze the randomized perturbation family used in Section~\ref{sec:price_splitting_proof}: first a dyadic random walk that controls the number of near-tie critical prices uniformly across all prices and arithmetic progressions (Section~\ref{subsec:random_walk}), and then a $b$-ary random-bonus tree that adapts this walk to small-rank matroids and proves the Snapshot Lemma (Section~\ref{subsec:small_rank_tree}).

\subsection{Counting near ties in a perturbed greedy order} \label{subsec:random_walk}

Let $\M = (E, \I)$ be a matroid on $|E| = n$ elements.
Let $T \ge 2$ be a power of two, let $0 < \gamma < 1$, and define
\begin{equation*}
    \Lambda = \left\lceil \log\!\left(\frac{4nT}{\gamma}\right) \right\rceil.
\end{equation*}
Draw independent uniform random variables $U_{i, *}, U_{i, J} \sim \mathrm{Unif}[0, 1)$, one intercept $U_{i, *}$ per element $i \in E$ and one variable $U_{i, J}$ for each $i \in E$ and each dyadic interval $J \subseteq [0, T)$ of integer length at least $1$ (lengths $2^0, 2^1, \dots, T$).
For integer times $0 \le t < T$ and an initial score vector $z \in \bR^n$, define the dyadic random walk and perturbed scores
\begin{equation} \label{eq:dyadic_walk}
    W_i(t) = T U_{i, *} + \sum_{J} \bigl|[0, t) \cap J\bigr|\, U_{i, J},
    \qquad
    Z_i(t; z) = z_i + \frac{\gamma}{T} W_i(t).
\end{equation}
At each of the $1 + \log T$ dyadic levels, exactly one interval covers any given unit step $[t, t + 1)$.
Hence $0 \le W_i(t) \le T(2 + \log T) = O(T\Lambda)$, and successive values satisfy $0 \le W_i(t + 1) - W_i(t) \le 1 + \log T = O(\Lambda)$.
In the finite-precision algorithm, we round each uniform variable $U_{i, *}, U_{i, J}$ down to a multiple of $1 / (128 T^2)$, using exactly $7 + 2 \log T$ independent fair random bits per variable; call the resulting rounded walk $W_i^{\mathrm{rounded}}(t)$.

\begin{lemma}[Uniform near-tie estimate] \label{lem:uniform_walk}
Fix any translated box $\cB \subseteq \bR^n$ of side lengths at most $(4nT/\gamma)^{O(1)}$.
For every $x \ge n$, with probability at least $1 - \exp(-x \Lambda)$, simultaneously for all $z \in \cB$, all $1 \le w \le T$, and all arithmetic progressions $P \subseteq \{0, \dots, T - 1\}$ of step $b \ge 1$,
\begin{equation} \label{eq:uniform_near_ties}
    \#\Bigl\{(i, t) : t \in P,\; i \text{ not loop/coloop},\; \bigl|Z_i(t; z) - q_i(Z_{-i}(t; z))\bigr| \le \frac{\gamma w}{T}\Bigr\}
    \le O\!\left(x \Lambda^3 \left(1 + \frac{w}{b}\right)\right).
\end{equation}
The bound~\eqref{eq:uniform_near_ties} holds for both the continuous walk $W_i(t)$ and the rounded walk $W_i^{\mathrm{rounded}}(t)$ (using the same underlying continuous uniforms before rounding).
\end{lemma}

\begin{proof}
\emph{Reduction to continuous variables on a finite grid.}
Cover the translated box $\cB$ by a price grid $\mathcal{G}$ of mesh $\gamma / (16T)$ anchored at one corner of $\cB$; its cardinality is $|\mathcal{G}| = ((4nT/\gamma)^{O(1)} / (\gamma/(16T)))^n = \exp(O(n\Lambda))$, completely independent of the translation of $\cB$.
Moving any $z \in \cB$ to its nearest grid point $z' \in \mathcal{G}$ changes each coordinate by at most $\gamma / (16T)$.
Rounding each $U_{i, *}$ and $U_{i, J}$ down to a multiple of $1/(128 T^2)$ changes $W_i(t)$ by at most
\begin{equation*}
    \bigl|W_i(t) - W_i^{\mathrm{rounded}}(t)\bigr|
    \le \frac{T + (1 + \log T) t}{128 T^2}
    \le \frac{2 + \log T}{128 T}
    < \frac{1}{4}.
\end{equation*}
Since $Z_i - q_i(Z_{-i})$ is $2$-Lipschitz in $\ell_\infty$ by Lemma~\ref{lem:critical_price_gap}(ii), passing from $z$ (with either walk) to the continuous walk at $z' \in \mathcal{G}$ changes every gap $|Z_i - q_i|$ by less than $2(\frac{1}{16} + \frac{1}{4}) \cdot \frac{\gamma}{T} < \frac{\gamma}{T}$, i.e., less than $1$ in scaled units of $\gamma / T$.
Thus any pair with gap $\le w$ in scaled units has gap $\le w + 1 \le 2w$ at $z'$ in the continuous walk.
Rounding $2w$ up to a power of two shows it suffices to prove~\eqref{eq:uniform_near_ties} for the continuous walk at all grid points $z \in \mathcal{G}$ and all dyadic widths $w \in \{2, 4, \dots, 4T\}$.

\emph{Externalization and joint probability bound.}
Fix a grid point $z \in \mathcal{G}$.
Because the continuous intercepts $U_{i, *}$ are independent, almost surely all scores $Z_i(t; z)$ are pairwise distinct at every time $t \in \{0, \dots, T - 1\}$, so every non-loop, non-coloop pair $(i, t)$ has a unique element $j^*(i, t) \neq i$ attaining $q_i(Z_{-i}(t; z))$.
For a subset $S \subseteq E$, call a pair $(i, t)$ \emph{external} (for $S$) if $i \in S$ and $j^*(i, t) \notin S$.
Choosing each element of $E$ independently into $S$ with probability $1/2$ makes each fixed pair external with probability $1/4$, so some $S \subseteq E$ makes at least $1/4$ of the counted pairs external.

Fix $S \subseteq E$ and prescribe, for each $i \in S$, a strictly increasing list of times $0 \le t_{i, 1} < t_{i, 2} < \cdots < t_{i, a_i} < T$ (allowing $a_i = 0$).
We claim that the probability $\cP$ that every prescribed pair $(i, t_{i, j})$ is external and has scaled gap $\le w$ satisfies
\begin{equation} \label{eq:joint_prob}
    \cP \le \prod_{\substack{i \in S \\ a_i \ge 1}} \left( \frac{2w}{T} \prod_{j = 2}^{a_i} \frac{4w \log(2T)}{t_{i, j} - t_{i, j - 1}} \right).
\end{equation}
To prove~\eqref{eq:joint_prob}, for each $i \in S$ and $2 \le j \le a_i$, partition the integer interval $[t_{i, j - 1}, t_{i, j})$ into its maximal contained dyadic intervals $\mathcal{J}_{i, j}$.
Because $[t_{i, j - 1}, t_{i, j}) \subsetneq [0, T)$ has length at most $T - 1$, at each of the $\log T$ scales $2^0, \dots, T/2$ at most two maximal dyadic intervals appear, so $|\mathcal{J}_{i, j}| \le 2\log T < 2\log(2T)$.
Moreover, as the intervals $[t_{i, j - 1}, t_{i, j})$ are pairwise disjoint for each $i$, the variable sets $\{U_{i, J} : J \in \mathcal{J}_{i, j}\}$ are pairwise disjoint across all $(i, j)$.

Within each cover $\mathcal{J}_{i, j}$, partition the unit cube $[0, 1)^{\mathcal{J}_{i, j}}$ into $|\mathcal{J}_{i, j}|$ subregions according to which variable $U_{i, J}$ ($J \in \mathcal{J}_{i, j}$) is smallest.
In a subregion, write that minimum as $\alpha_{i, j} \in [0, 1)$ and write every other variable in $\mathcal{J}_{i, j}$ as $U_{i, J'} = \alpha_{i, j} + \eta_{i, j, J'}$ with $0 \le \eta_{i, j, J'} \le 1 - \alpha_{i, j} \le 1$; this triangular change of variables has unit Jacobian.

Fix the minimizing index for every $(i, j)$ ($j \ge 2$), and condition on (fix) all variables outside $\{U_{i, *}, \alpha_{i, 2}, \dots, \alpha_{i, a_i} : i \in S,\ a_i \ge 1\}$---including all variables for $i' \notin S$, all $\eta$'s, and all dyadic variables not in any cover.
Notice how $W_i(t)$ depends on the free variables $(U_{i, *}, \alpha_{i, 2}, \dots, \alpha_{i, a_i})$:
\begin{equation*}
    W_i(t) = T U_{i, *} + \sum_{j = 2}^{a_i} \alpha_{i, j} \bigl|[0, t) \cap [t_{i, j - 1}, t_{i, j})\bigr| + \text{const}_i(t).
\end{equation*}
Changing $\alpha_{i, j}$ alters $W_i(t)$ at constant slope over $[t_{i, j - 1}, t_{i, j})$ and zero slope outside it.
Consequently:
\begin{enumerate}[(a)]
    \item Passing from the free variables $(U_{i, *}, \alpha_{i, 2}, \dots, \alpha_{i, a_i})$ to the prescribed walk values $y_{i, r} := W_i(t_{i, r})$ ($1 \le r \le a_i$) has first differences $y_{i, 1} = T U_{i, *} + \text{const}$ and $y_{i, r} - y_{i, r - 1} = (t_{i, r} - t_{i, r - 1})\alpha_{i, r} + \text{const}$, so the absolute Jacobian determinant is exactly
    \begin{equation*}
        \prod_{i \in S,\; a_i \ge 1} \left(T \prod_{j = 2}^{a_i} (t_{i, j} - t_{i, j - 1})\right).
    \end{equation*}
    \item For any two assignments $y^{(1)}, y^{(2)}$ of the prescribed walk values, the difference of their induced walks $\Delta_i(t) = W_i^{(2)}(t) - W_i^{(1)}(t)$ interpolates linearly on each $[t_{i, j - 1}, t_{i, j}]$, is constant for $t \le t_{i, 1}$ and $t \ge t_{i, a_i}$, and vanishes identically for $i \notin S$ (or $a_i = 0$).
    Hence $\max_{k \in E, t} |\Delta_k(t)| = \|y^{(2)} - y^{(1)}\|_\infty$.
\end{enumerate}

Now consider the signed-gap map $\Phi$ mapping $y = (y_{i, r})$ to the scaled signed gaps $\Phi_{i, r}(y) = \tilde{Z}_i(t_{i, r}; y) - q_i(\tilde{Z}_{-i}(t_{i, r}; y))$ (where $\tilde{Z}_k(t; y) = \frac{T}{\gamma} z_k + W_k(t; y)$), restricted to the open region $\Omega$ where all scores at every prescribed time are strictly ordered and every prescribed pair is external.
By Fubini's theorem, ties at prescribed times have measure zero in $y$ for almost all choices of the fixed variables.
On each strict-order cell of $\Omega$, every threshold witness $j^* \notin S$ is fixed and independent of $y$, so $\Phi$ is a pure translation (Jacobian~$1$).

We claim that $\Phi$ is \emph{injective across all of $\Omega$}.
Suppose for contradiction that two distinct vectors $y^{(1)}, y^{(2)} \in \Omega$ satisfy $\Phi(y^{(1)}) = \Phi(y^{(2)})$, and let $D = \|y^{(2)} - y^{(1)}\|_\infty > 0$, attained at some coordinate $(i, r)$ so $|y^{(2)}_{i, r} - y^{(1)}_{i, r}| = D$.
Along the affine segment $y(\theta) = (1 - \theta)y^{(1)} + \theta y^{(2)}$ ($\theta \in [0, 1]$), property~(b) above implies that every score $\tilde{Z}_k(t_{i, r}; y(\theta))$ varies by at most $D|\theta_2 - \theta_1|$.
By Lemma~\ref{lem:critical_price_gap}(ii), the threshold $g(\theta) := q_i(\tilde{Z}_{-i}(t_{i, r}; y(\theta)))$ is $D$-Lipschitz in $\theta$.
Yet at $\theta = 0$, strict order and externality at $y^{(1)} \in \Omega$ imply that for some $\eps > 0$, the threshold witness $j^* \notin S$ stays unchanged on $[0, \eps]$, so $g(\theta) = g(0)$ is \emph{constant} on $[0, \eps]$ (since coordinates outside $S$ do not depend on $y$).
Therefore $|g(1) - g(0)| = |g(1) - g(\eps)| \le D(1 - \eps) < D$, contradicting $\Phi_{i, r}(y^{(1)}) = \Phi_{i, r}(y^{(2)})$ (which forces $|g(1) - g(0)| = |y^{(2)}_{i, r} - y^{(1)}_{i, r}| = D$).

Because $\Phi$ is an injective piecewise translation of unit Jacobian mapping $\Omega \cap \{|\Phi_{i, r}| \le w\}$ into $[-w, w]^{\sum a_i}$, the Lebesgue volume of the preimage in $y$-space is at most $\prod_{i \in S} (2w)^{a_i}$.
Dividing by the Jacobian from~(a), integrating out the fixed variables (each ranging inside $[0, 1]$, costing at most $1$ per coordinate), and summing over the at most $2\log(2T)$ choices of minimizing index per $(i, j)$ ($j \ge 2$) proves~\eqref{eq:joint_prob}.

\emph{Summing over lists and union bound.}
First consider any arithmetic progression $P' \subseteq \{0, \dots, T - 1\}$ with at least two terms ($|P'| \ge 2$) and step $q \ge C w \Lambda^2$ for a sufficiently large absolute constant $C$.
Because $P' \subseteq \{0, \dots, T - 1\}$ has at least two terms, its step necessarily satisfies $q \le T - 1 < T$, so $2w/T < 2w/q$.
Summing the first-time factor in~\eqref{eq:joint_prob} over $t_1 \in P'$ (at most $T/q + 1$ choices) costs at most
\begin{equation*}
    \left(\frac{T}{q} + 1\right)\frac{2w}{T} = 2w\left(\frac{1}{q} + \frac{1}{T}\right) \le \frac{4w}{q} \le \frac{4}{C \Lambda^2} \le \frac{1}{8}.
\end{equation*}
For each subsequent time $t_j > t_{j - 1}$ in $P'$, writing $t_j - t_{j - 1} = \ell q$ ($1 \le \ell \le \lfloor T/q \rfloor$), summing the factor in~\eqref{eq:joint_prob} gives
\begin{equation*}
    \sum_{\ell = 1}^{\lfloor T/q \rfloor} \frac{4w \log(2T)}{\ell q}
    \le \frac{4w \log(2T)(1 + \ln T)}{C w \Lambda^2} \le \frac{1}{8}
\end{equation*}
for large enough $C$ (as $\Lambda \ge \log(2T)$).
Let $X$ be the number of external pairs in $P'$ with scaled gap $\le w$.
If $X \ge m$, there exists a prescribed list $L$ of total length $|L| = m$ occurring; hence $\one[X \ge m] \le 2^{-m} \sum_L 2^{|L|} \one[L \text{ occurs}]$.
Taking expectations and substituting~\eqref{eq:joint_prob} factors cleanly across $i \in S$:
\begin{equation*}
    \Pr[X \ge m]
    \le 2^{-m} \prod_{i \in S} \left(1 + \sum_{a = 1}^\infty 2^a (1/8)^a\right)
    = 2^{-m} (1 - 2/8)^{-|S|}
    \le 2^{-m} (4/3)^n.
\end{equation*}
Set $m = C' x \Lambda$ for a sufficiently large absolute constant $C'$.
There are $|\mathcal{G}| = \exp(O(n\Lambda))$ grid points, $2^n$ subsets $S \subseteq E$, $O(\Lambda)$ dyadic widths $w \le 4T$, and at most $T^3 = \exp(O(\Lambda))$ arithmetic progressions $P'$ in $\{0, \dots, T - 1\}$.
Since $x \ge n$, taking $C'$ sufficiently large makes the union bound over all choices at most $\exp(-x\Lambda)$.
On this event, every progression $P'$ of step $q \ge C w \Lambda^2$ with $|P'| \ge 2$ has fewer than $4m = O(x\Lambda)$ near-tie pairs (recalling the factor $1/4$ from externalization), while any singleton progression ($|P'| \le 1$) trivially contributes at most $n \le x \le O(x\Lambda)$ pairs.

Finally, split an arbitrary progression $P \subseteq \{0, \dots, T - 1\}$ of step $b \ge 1$ into $\lceil C w \Lambda^2 / b \rceil$ subprogressions by residue class of the term index.
Each subprogression either has step $q = b \lceil C w \Lambda^2 / b \rceil \ge C w \Lambda^2$ (with $\ge 2$ terms) or is a singleton, so each contributes $O(x\Lambda)$ near-tie pairs.
Multiplying by $\lceil C w \Lambda^2 / b \rceil \le 1 + C w \Lambda^2 / b$ gives $O(x\Lambda^3(1 + w/b))$, proving~\eqref{eq:uniform_near_ties}.
\end{proof}

\subsection{A family of perturbations for small rank and the Snapshot Lemma} \label{subsec:small_rank_tree}

Let $\M = (E, \I)$ be a matroid on $|E| = n$ elements of rank at most $k$, where $1 \le k \le n$.
Let $0 < \gamma < 1$, let $T \ge n + 1$ be a power of two, and define
\begin{equation} \label{eq:tree_params}
    b = 2^{\lceil \sqrt{\log(2n)} \rceil}, \qquad
    d = \lceil \log_b(n/k) \rceil, \qquad
    B = b^d, \qquad
    \Lambda = \left\lceil \log\!\left(\frac{4nT}{\gamma}\right) \right\rceil.
\end{equation}
Then $n/k \le B < b n / k$, and $d \le \lceil \sqrt{\log(2n)} \rceil$, so $4^d = 2^{2d} \le b^2 = 2^{O(\sqrt{\log(2n)})}$.
Throughout this subsection, $R$ denotes an upper bound of the form $2^{O(\sqrt{\log(2n)})}\Lambda^{O(1)}$ whose absolute constants may increase between estimates.
Fix any box $\cD \subseteq \bR^n$ of side lengths at most $8T + 8$ (for the two matroids in Section~\ref{sec:price_splitting_proof}, we take such boxes centered at $a_0$ and $b_0$, respectively).

\subparagraph*{The $b$-ary perturbation tree.}
Construct a full $b$-ary tree of depth $d$ whose leaves are indexed by $\ell \in [B]$ (see Figure~\ref{fig:tree_kinetic}).
A point in our sampling space is a uniform pair $(\ell, t) \in [B] \times \{0, \dots, T - 1\}$.
All random choices below are made once before the algorithm runs:
\begin{itemize}
    \item Independently for each nonroot node $a$ and each element $i \in E$, place a \emph{mark} $M_{a i} = 1$ with probability $p_0 = 1/(16b)$ and $M_{a i} = 0$ otherwise.
    \item For level $j \in \{1, \dots, d\}$, assign the level bonus $\delta_j = C_0 \gamma \Lambda^2 4^{d - j}$, where $C_0$ is a large absolute constant.
    Let $U_i(a) = \sum_{a' \text{ on root-to-}a \text{ path}} M_{a' i} \delta_{\mathrm{level}(a')}$ (with $U_i(\text{root}) = 0$).
    \item At each leaf $\ell \in [B]$, draw an independent copy $W_{\ell i}(t)$ of the rounded dyadic random walk from Section~\ref{subsec:random_walk} (independent also of the marks).
\end{itemize}
For any score vector $z \in \cD$, define the perturbed scores at leaf $\ell$ and time $t$ by
\begin{equation} \label{eq:tree_scores}
    Z_{\ell i}(t; z) = z_i + U_i(\ell) + \frac{\gamma}{T} W_{\ell i}(t),
\end{equation}
and let $b_{\ell, t}(z) \in \{0, 1\}^n$ denote the incidence vector of the maximizing basis at $Z_\ell(t; z)$ under a fixed lexicographic tie-breaking rule on $E$.
Since $4^d \le b^2$, the total perturbation deterministically satisfies $\|U(\ell) + (\gamma/T)W_\ell(t)\|_\infty \le R\gamma$.
Notice also that $\sum_{r = j + 1}^d \delta_r < \delta_j / 3$; we choose the absolute constant $C_0$ large enough that for every level $j \in \{1, \dots, d\}$,
\begin{equation} \label{eq:C0_dom}
    \sum_{r = j + 1}^d \delta_r + 2 \max_{\ell, i, t} \left|\frac{\gamma}{T} W_{\ell i}(t)\right| + 8\gamma < \delta_j.
\end{equation}

\begin{figure}[t]
\centering
\begin{tikzpicture}[
    scale=0.92, transform shape,
    >=Stealth,
    tnode/.style={circle, draw=black!80, fill=blue!8, inner sep=1.8pt, minimum size=6pt},
    leafnode/.style={rectangle, draw=green!50!black, fill=green!8, rounded corners=2pt, inner sep=3pt, font=\scriptsize},
    bnode/.style={rectangle, draw=orange!75!black, fill=orange!7, rounded corners=2pt, inner sep=3pt, font=\scriptsize}
]
% Left: b-ary perturbation tree
\begin{scope}[xshift=0cm, yshift=0cm]
    \node[tnode, label=above:{\scriptsize root ($A_{\mathrm{root}} = E$)}] (rt) at (2.2, 2.3) {};
    \node[tnode] (c1) at (0.7, 1.2) {};
    \node[tnode] (c2) at (2.2, 1.2) {};
    \node[tnode] (c3) at (3.7, 1.2) {};
    \draw[thick] (rt) -- (c1);
    \draw[thick] (rt) -- (c2);
    \draw[thick] (rt) -- (c3);

    \node[leafnode] (l1) at (0.0, -0.1) {$\ell=1$};
    \node[leafnode] (l2) at (1.1, -0.1) {$\ell=2$};
    \node[leafnode] (l3) at (2.2, -0.1) {$\cdots$};
    \node[leafnode] (l4) at (3.3, -0.1) {$\cdots$};
    \node[leafnode, draw=red!75!black, fill=red!8] (l5) at (4.45, -0.1) {$A_\ell(q)$};

    \draw[thick, dashed] (c1) -- (l1);
    \draw[thick, dashed] (c1) -- (l2);
    \draw[thick, dashed] (c2) -- (l3);
    \draw[thick, dashed] (c3) -- (l4);
    \draw[thick, dashed] (c3) -- (l5);

    \node[font=\scriptsize, text=black!70, align=left, anchor=west] at (-0.6, 1.75) {depth $d$,\\[-1pt]bonus $\delta_j$};
    \node[font=\scriptsize, text=black!70] at (2.2, -0.78) {$\sum_{\ell=1}^B |A_\ell(q)| \le Rn$};
    \node[font=\small] at (2.2, -1.35) {(a) $b$-ary perturbation tree ($B = b^d \in [n/k, bn/k]$)};
\end{scope}

% Connecting arrow
\draw[->, very thick, red!75!black] (l5.east) to[out=10, in=180] node[above=3pt, sloped, font=\scriptsize] {leaf restriction} (8.2, 2.3);

% Right: dyadic time recursion at leaf l
\begin{scope}[xshift=8.2cm, yshift=0cm]
    \node[bnode] (troot) at (2.1, 2.3) {$[0, T)$: $S_{\ell, t, 1} = A_\ell(q)$};
    \node[bnode] (tl) at (0.7, 1.15) {$[0, T/2)$: $S_{\ell, t, 1/2}$};
    \node[bnode] (tr) at (3.5, 1.15) {$[T/2, T)$: $S_{\ell, t, 1/2}$};
    \node[bnode] (tll) at (0.0, 0.0) {$t=0$};
    \node[bnode] (tlr) at (1.4, 0.0) {$\cdots$};
    \node[bnode] (trl) at (2.8, 0.0) {$\cdots$};
    \node[bnode] (trr) at (4.2, 0.0) {$T-1$};

    \draw[thick] (troot) -- (tl);
    \draw[thick] (troot) -- (tr);
    \draw[thick, dashed] (tl) -- (tll);
    \draw[thick, dashed] (tl) -- (tlr);
    \draw[thick, dashed] (tr) -- (trl);
    \draw[thick, dashed] (tr) -- (trr);

    \node[font=\scriptsize, text=black!70] at (2.1, -0.78) {$\E_{\ell, t}|S_{\ell, t, r}| \le R k r$, frozen in $3\gamma r$-ball};
    \node[font=\small] at (2.1, -1.35) {(b) Dyadic time tree inside leaf $\ell$};
\end{scope}
\end{tikzpicture}
\caption{Two-level kinetic perturbation structure for small rank $k$. (a) The $b$-ary random-bonus tree prunes elements at each snapshot $q$ down to leaf active sets $A_\ell(q)$ of total size $Rn$. (b) Within each leaf restriction $\M|_{A_\ell(q)}$, a dyadic time recursion marks small-gap exchanges and contracts/deletes frozen elements, yielding nested minors $S_{\ell, t, r}$ of average size $Rkr$.}
\label{fig:tree_kinetic}
\end{figure}

\subparagraph*{Pruning the tree at an adaptive snapshot.}
Given any (possibly adaptive) snapshot $q \in \cD$, initialize the root active set $A_{\mathrm{root}}(q) = E$.
At any child $a$ (at level $j \in [d]$) of a node $a'$, scan $A_{a'}(q)$ in nonincreasing order of $q_i + U_i(a')$, breaking ties by the fixed lexicographic rule.
Maintain a greedy independent subset $I_a$ of the \emph{marked} elements ($M_{a i} = 1$) seen so far in this scan.
Keep in $A_a(q)$ all marked elements ($M_{a i} = 1$) together with every unmarked element ($M_{a i} = 0$) that is \emph{not} spanned by the earlier marked elements (i.e., $I_a + i \in \I$).
This uses one insertion query per scanned element.

Observe that if an unmarked element $i$ is discarded at child $a$, it is spanned in $\M$ by a set $S \subseteq I_a$ of marked elements that preceded $i$ in the scan; hence every $e \in S$ satisfies $q_e + U_e(a) = q_e + U_e(a') + \delta_j \ge q_i + U_i(a) + \delta_j$.
By~\eqref{eq:C0_dom}, at every descendant leaf $\ell$ of $a$, every time $t$, and every price $p$ with $\|p - q\|_\infty \le 4\gamma$, we have $Z_{\ell e}(t; p) > Z_{\ell i}(t; p)$ for all $e \in S$.
Thus $i$ is excluded from every maximizing basis of the full matroid $\M$ throughout the $\ell_\infty$-ball of radius $4\gamma$ around $q$ (and has full-matroid critical gap strictly exceeding $4\gamma$ at $q$).
In particular, every leaf restriction $\M|_{A_\ell(q)}$ contains all maximizing bases of $\M$ for all $t$ and all $\|p - q\|_\infty \le 4\gamma$.

\begin{lemma}[Uniform tree size and leaf critical-price bounds] \label{lem:tree_good_event}
For any prescribed constant failure probability (say at most $0.03$, or exponentially small $\exp(-\Omega(n\Lambda))$ upon increasing absolute constants in $R$ and $C_0$), the following two events hold simultaneously for all $q \in \cD$:
\begin{enumerate}[(i)]
    \item \emph{(Tree sizes.)} $\sum_{a \text{ at depth } j} |A_a(q)| \le R n$ for every $0 \le j \le d$, and pruning the entire tree at $q$ takes at most $b \sum_{j = 0}^{d - 1} \sum_{a \text{ at depth } j} |A_a(q)| \le R n$ independence queries.
    \item \emph{(Leaf critical prices.)} Simultaneously for all $q \in \cD$, all $1 \le w \le T$, and all arithmetic progressions $P \subseteq \{0, \dots, T - 1\}$ of step $s \ge 1$,
    \begin{equation} \label{eq:leaf_near_ties}
        \sum_{\ell = 1}^B \sum_{t \in P} \#\Bigl\{i \in A_\ell(q) : \bigl|Z_{\ell i}(t; q) - q_i^\ell(Z_{\ell, -i}(t; q))\bigr| \le \frac{\gamma w}{T}\Bigr\}
        \le R n \left(1 + \frac{w}{s}\right),
    \end{equation}
    where $q_i^\ell$ denotes the critical price in the leaf restriction $\M|_{A_\ell(q)}$ (ignoring loops and coloops of $\M|_{A_\ell(q)}$).
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{Proof of~(i).}
If $d = 0$, no pruning occurs and $A_{\mathrm{root}}(q) = E$ has size $n$.
Assume $d \ge 1$, and first fix a single $q \in \cD$.
Condition on all marks up to depth $j - 1$, and write $N_{j - 1} = \sum_{a' \text{ at depth } j - 1} |A_{a'}(q)|$.
At depth $j$, there are $b N_{j - 1}$ scan positions with fresh i.i.d.\ $\mathrm{Bernoulli}(p_0)$ marks ($p_0 = 1/(16b)$).
The expected number of marked positions is $N_{j - 1}/16$; by the exponential moment bound for Bernoulli sums ($\E[e^X] \le \exp((e - 1)N_{j - 1}/16) < \exp(N_{j - 1}/8)$), the number of marked positions exceeds $N_{j - 1}/4 + u$ with probability at most $\exp(-u)$.

To bound unmarked survivors, reveal the marks at depth $j$ in scan order across all $b^j$ children.
Call a scan position \emph{eligible} if its element is not spanned by earlier marked elements in that child; eligibility is predictable before revealing the position's own mark, and every unmarked survivor must be eligible.
Whenever an eligible position receives a mark, it increases the rank of $I_a$ by $1$; hence at most $k$ eligible positions can receive a mark in each child, and at most $k b^j$ across all $b^j$ children at depth $j$.
Coupling the marks at eligible positions to a separate independent $\mathrm{Bernoulli}(p_0)$ tape, reaching more than $M_{\mathrm{elig}} = C_1 b(k b^j + u)$ eligible positions requires at most $k b^j$ successes in the first $M_{\mathrm{elig}}$ tape entries (whose expectation is $\frac{C_1}{16}(k b^j + u)$), a Chernoff lower-tail event of probability $\exp(-\Omega(u))$ for $C_1 = 64$.
Thus, except with probability $\exp(-\Omega(u))$,
\begin{equation*}
    N_j \le \frac{N_{j - 1}}{4} + u + C_1 b(k b^j + u).
\end{equation*}
Since $k b^j \le k B < b n$, setting $u = C_2 n \Lambda$ and iterating from $N_0 = n$ yields $N_j \le O(b^2 n + b n \Lambda) \le R n$ for all $0 \le j \le d$.

For uniformity over all $q \in \cD$, observe that every bonus $\delta_j$ is an integer multiple of $\delta_d = C_0 \gamma \Lambda^2$.
Write each coordinate as $q_i / \delta_d = \lfloor q_i / \delta_d \rfloor + \{q_i / \delta_d\}$ with fractional part in $[0, 1)$, and replace the fractional parts by their weak-order ranks divided by $n + 1$ (giving equal ranks to equal fractions).
Because every $U_i(a')$ is an integer multiple of $\delta_d$, all $<$, $=$, and $>$ comparisons between $q_i + U_i(a')$ and $q_{i'} + U_{i'}(a')$ are preserved identically for every realization of the tree, so every $q \in \cD$ produces the exact same pruned sets $A_a(q)$ as its grid representative.
Since $\cD$ has side lengths at most $8T + 8$, each $\lfloor q_i / \delta_d \rfloor$ takes at most $O(T/\gamma)$ values, and the weak orders take at most $(n + 1)^n$ values, giving at most $(O(T/\gamma)(n + 1))^n = \exp(O(n\Lambda))$ distinct representatives.
A union bound over all representatives and $d \le \Lambda$ depths with large enough $C_2$ gives failure probability $\exp(-\Omega(n\Lambda))$.
Scanning all children at depths $j < d$ uses at most $b \sum_{j = 0}^{d - 1} N_j \le b d R n \le R' n$ queries (storing empty nodes costs no queries).

\emph{Proof of~(ii).}
Condition on any mark realization satisfying~(i).
Fix one of the at most $\exp(O(n\Lambda))$ possible lists of leaf active sets $(A_1, \dots, A_B)$ produced by the comparison grid above, with total size $N = \sum_{\ell = 1}^B |A_\ell| \le R n$.
Form the direct sum of the leaf restrictions $\bigoplus_{\ell = 1}^B \M|_{A_\ell}$ on $N$ distinct labeled copies, and adjoin $n$ dummy loop elements with independent walks, giving a matroid on $N' = N + n \ge n$ elements whose walk coordinates are all independent.
Its logarithmic parameter $\Lambda' = \lceil \log(4 N' T / \gamma) \rceil$ satisfies $\Lambda \le \Lambda' = O(\Lambda)$.
Apply Lemma~\ref{lem:uniform_walk} in dimension $N'$ with $x = C_3 N'$ to the translated box of side lengths $\le 8T + 8$ (incorporating the fixed bonuses $U_i(\ell)$ into the translation).
The failure probability is at most $\exp(-C_3(N + n)\Lambda') \le \exp(-C_3 n \Lambda)$, which beats the union bound over all $\exp(O(n\Lambda))$ possible lists for large enough $C_3$.
Since $N' \le (R + 1)n$ and $\Lambda' = O(\Lambda)$, absorbing factors into $R$ yields~\eqref{eq:leaf_near_ties}.
\end{proof}

We now prove the Snapshot Lemma, which preprocesses any adaptive snapshot $q \in \cD$ into nested active minors $S_{\ell, t, r}$ in $R n$ queries.

\begin{lemma}[Snapshot Lemma] \label{lem:snapshot}
On the simultaneous good event of Lemma~\ref{lem:tree_good_event}, any (possibly adaptive) snapshot $q \in \cD$ admits preprocessing in $R n$ independence queries (all insertions into known independent sets) that returns every maximizing basis $b_{\ell, t}(q)$ ($(\ell, t) \in [B] \times \{0, \dots, T - 1\}$) together with sets $S_{\ell, t, r} \subseteq E$ for dyadic $r \in \{1, 1/2, \dots, 1/T\}$ satisfying:
\begin{enumerate}[(i)]
    \item $S_{\ell, t, 1} = A_\ell(q)$, $S_{\ell, t, r} \subseteq S_{\ell, t, 2r}$ for all $r < 1$, and
    \begin{equation} \label{eq:snapshot_size}
        \E_{\ell, t}|S_{\ell, t, r}| \le R k r.
    \end{equation}
    \item For every $r$, the membership statuses of all elements outside $S_{\ell, t, r}$ are fixed to their snapshot values in $b_{\ell, t}(q)$ in every maximizing basis of the full matroid $\M$ throughout the $\ell_\infty$-ball of radius $3\gamma r$ around $q$ (and in particular have full-matroid critical gap at least $3\gamma r$ at $q$).
    \item Ordering the basis list $(b_{\ell, t}(q))$ lexicographically by leaf $\ell$ and then time $t$, its total variation $\sum |b_{\mathrm{prev}} \triangle b_{\mathrm{next}}|$ is at most $R n$.
    \item For any two prices $q, p \in \cD$ and any convex combination $b'_{\ell, t}(q)$ of maximizing bases at the snapshot scores $Z_\ell(t; q)$,
    \begin{equation} \label{eq:movement_bound}
        \E_{\ell, t}\bigl\|b_{\ell, t}(p) - b'_{\ell, t}(q)\bigr\|_1 \le R k \left(\frac{\|p - q\|_\infty}{\gamma} + \frac{1}{T}\right).
    \end{equation}
\end{enumerate}
All statements remain valid for two matroids simultaneously after adjusting absolute constants.
\end{lemma}

\begin{proof}
First run the tree-pruning scan at $q$ in $R n$ queries to obtain the leaf active sets $S_{\ell, t, 1} = A_\ell(q)$ (whose elements outside $A_\ell(q)$ are already fixed to $0$ in every maximizing basis throughout the $4\gamma$-ball around $q$).

Next, in each leaf $\ell \in [B]$ separately, execute a top-down dyadic evaluation recursion on the time interval $\{0, \dots, T - 1\}$.
Each dyadic block $I$ of length $r T$ ($r \in \{1, 1/2, \dots, 1/T\}$) carries a common active set $S_{\ell, I}$ (which defines $S_{\ell, t, r} := S_{\ell, I}$ for all $t \in I$) together with a stored independent set $F_{\mathrm{in}}$ of contracted fixed insiders (and deleted fixed outsiders).
If $|I| = 1$ (so $r = 1/T$), compute the maximizing basis $B_0$ of the current minor on $S_{\ell, I}$ at its single time $t$ by one greedy scan ($|S_{\ell, I}|$ queries), return $b_{\ell, t}(q) = F_{\mathrm{in}} \cup B_0$, and stop.

If $|I| = r T \ge 2$ (so $r \ge 2/T$), compute a maximizing basis $B_0$ of the current minor at the first time $t_0 \in I$ by one greedy scan ($|S_{\ell, I}|$ queries).
Since successive walk steps change $Z_{\ell i}$ by $O(\gamma \Lambda / T)$, over the block $I$ of length $r T$ every coordinate varies by at most $D_r := C_4 \gamma r \Lambda^2$ for an absolute constant $C_4 \ge 3$.
We mark all endpoints of valid single exchanges $(x, y)$ ($x \in B_0$, $y \in S_{\ell, I} \setminus B_0$, $B_0 - x + y$ a basis of the current minor) with cost distance $Z_{\ell x}(t_0; q) - Z_{\ell y}(t_0; q) \le 8 D_r$ as follows:
\begin{itemize}
    \item For each outsider $y \in S_{\ell, I} \setminus B_0$, let $E(y) = \{x \in B_0 : Z_{\ell x}(t_0; q) - Z_{\ell y}(t_0; q) \le 8 D_r\}$ be its eligible insiders.
    Test whether $(B_0 \setminus E(y)) + y$ is independent in the current minor ($1$ insertion query per outsider, including already marked insiders so that outsiders whose only eligible neighbors were previously marked are still detected); if independent, mark $y$.
    \item Maintain the set $U \subseteq B_0$ of currently unmarked insiders.
    For each marked outsider $y$, repeatedly test whether $(B_0 \setminus (E(y) \cap U)) + y$ is independent; whenever yes, binary search inside $E(y) \cap U$ ($O(\log(2n))$ insertion queries) to find one unmarked eligible insider $x \in C(B_0, y) \cap E(y) \cap U$, mark $x$, remove $x$ from $U$, and continue for $y$.
\end{itemize}
Because each insider in $B_0$ is discovered and removed from $U$ at most once, marking at block $I$ takes $O(|S_{\ell, I}| \log(2n))$ insertion queries.
Let $M(I) \subseteq S_{\ell, I}$ be the set of marked elements.
Pass $M(I)$ as the active set $S_{\ell, I'} := M(I)$ to both children $I'$ of $I$ (of length $(r/2)T$), contracting the unmarked insiders $B_0 \setminus M(I)$ into $F_{\mathrm{in}}$ and deleting the unmarked outsiders $(S_{\ell, I} \setminus B_0) \setminus M(I)$.

\emph{Ball property~(ii).}
We prove by top-down induction on $r = 1, 1/2, \dots, 1/T$ that outside $S_{\ell, t, r}$, every coordinate is fixed in every maximizing basis of $\M$ throughout the ball $\|p - q\|_\infty \le 3\gamma r$.
The base case $r = 1$ holds by tree pruning (radius $4\gamma > 3\gamma$).
For the inductive step from $r$ to $r/2$, let $I$ be a block of length $r T$ containing $t$, and consider any $p$ with $\|p - q\|_\infty \le 3\gamma (r/2) \le 3\gamma r$.
By the induction hypothesis at scale $r$, maximizing bases of $\M$ at $(t, p)$ coincide with maximizing bases of the minor on $S_{\ell, I}$ (adjoined with $F_{\mathrm{in}}$).
By Lemma~\ref{lem:critical_price_gap}(iii), every unmarked coordinate $i \in S_{\ell, I} \setminus M(I)$ either is a loop/coloop in this minor or has critical gap strictly exceeding $8 D_r$ at $(t_0, q)$.
Moving from $(t_0, q)$ to $(t, p)$ shifts each coordinate by at most $D_r$ (time drift) plus $3\gamma r \le D_r$ (price shift, as $C_4 \ge 3$), totaling at most $2 D_r$, so the gap $|Z_i - q_i|$ changes by at most $4 D_r < 8 D_r$.
Hence every unmarked coordinate remains fixed to its status in $B_0$ for all $t \in I$ and all $\|p - q\|_\infty \le 3\gamma r$ (and in particular agrees with its status at $(t, q)$ in $b_{\ell, t}(q)$), establishing~(ii).

\emph{Active-set size bound~(i) and query cost.}
When $r = 1$, Lemma~\ref{lem:tree_good_event}(i) yields $\E_{\ell, t}|S_{\ell, t, 1}| = \frac{1}{B}\sum_{\ell = 1}^B |A_\ell(q)| \le R n / B \le R k$ (since $n/B \le k$).
For any dyadic $r \in \{1/2, 1/4, \dots, 1/T\}$, the set $S_{\ell, t, r}$ equals the marked set $M(I)$ produced at its parent block $I$ of length $(2r)T$ (whose first time $t_0$ ranges over the arithmetic progression $P_{2r} = \{0, 2rT, 4rT, \dots\}$ of spacing $s = 2rT$).
Every valid exchange in the minor at $t_0$ lifts to a valid exchange of the maximizing basis $F_{\mathrm{in}} \cup B_0$ in the leaf restriction $\M|_{A_\ell(q)}$, so every marked endpoint in $M(I)$ has critical gap in $\M|_{A_\ell(q)}$ at $t_0$ at most $8 D_{2r}$.
Set $w = 8 D_{2r} T / \gamma = 16 C_4 r T \Lambda^2$.
If $w \le T$, applying~\eqref{eq:leaf_near_ties} with spacing $s = 2rT$ yields
\begin{equation*}
    \sum_{\ell = 1}^B \sum_{t_0 \in P_{2r}} |M(I_{\ell, t_0})|
    \le R n \left(1 + \frac{w}{s}\right)
    = R n (1 + 8 C_4 \Lambda^2)
    \le R' n.
\end{equation*}
If $w > T$, then $1/(2r) < 8 C_4 \Lambda^2$, so trivially $\sum_{\ell = 1}^B \sum_{t_0 \in P_{2r}} |M(I_{\ell, t_0})| \le \frac{1}{2r}\sum_{\ell = 1}^B |A_\ell(q)| \le 8 C_4 \Lambda^2 R n \le R' n$.
Thus, at every depth $r$ of the dyadic time tree, the total size of active sets across all leaves and blocks is at most $R' n$.
Since each parent block of length $2rT$ contributes $|M(I)|$ to $2rT$ times, dividing by $BT$ gives
\begin{equation*}
    \E_{\ell, t}|S_{\ell, t, r}|
    = \frac{2rT}{BT} \sum_{\ell = 1}^B \sum_{t_0 \in P_{2r}} |M(I_{\ell, t_0})|
    \le \frac{2r \cdot R' n}{B}
    \le 2 R' k r,
\end{equation*}
proving~\eqref{eq:snapshot_size} after absorbing $2$ into $R$.
Summing $O(\log(2n)) \cdot R' n$ queries over all $1 + \log T \le \Lambda$ depths yields total preprocessing cost $O(\Lambda \log(2n) R' n) \le R'' n$ queries.

\emph{Variation bound~(iii).}
Within each leaf $\ell$, every adjacent pair of times $(t, t + 1)$ ($0 \le t \le T - 2$) has a unique lowest common ancestor block $I$ (of length $2rT$) in the dyadic time tree, and every internal node $I$ accounts for exactly one such adjacency.
Since $b_{\ell, t}(q)$ and $b_{\ell, t + 1}(q)$ are maximizing bases at times inside $I$, they agree outside $M(I)$, so $|b_{\ell, t}(q) \triangle b_{\ell, t + 1}(q)| \le |M(I)|$.
Summing over all internal nodes across all depths and leaves contributes at most $(\log T) R' n$.
Across the $B - 1$ boundaries between consecutive leaves $\ell$ and $\ell + 1$, each symmetric difference has size at most $2k$, contributing at most $2k B < 2 b n$.
Hence total variation is at most $(\log T) R' n + 2 b n \le R'' n$.

\emph{Movement bound~(iv).}
If $\|p - q\|_\infty \le 3\gamma$, let $r \in \{1/T, 2/T, \dots, 1\}$ be the smallest dyadic number at least $\|p - q\|_\infty / (3\gamma)$, so $r \le \max\{1/T,\; 2\|p - q\|_\infty / (3\gamma)\} \le \|p - q\|_\infty/\gamma + 1/T$.
By~(ii), every coordinate outside $S_{\ell, t, r}$ takes the exact same value in $b_{\ell, t}(p)$ and in every maximizing basis at $(q, \ell, t)$ (hence also in any convex combination $b'_{\ell, t}(q)$), so $\|b_{\ell, t}(p) - b'_{\ell, t}(q)\|_1 \le |S_{\ell, t, r}|$.
Taking $\E_{\ell, t}$ and applying~\eqref{eq:snapshot_size} gives~\eqref{eq:movement_bound}.
If $\|p - q\|_\infty > 3\gamma$, then the right-hand side of~\eqref{eq:movement_bound} exceeds $3 R k \ge 2k \ge \|b_{\ell, t}(p) - b'_{\ell, t}(q)\|_1$ trivially.
\end{proof}

% ============================================================================
% proximal.tex
% ============================================================================
\section{Proximal Optimization Step by Sampling Nested Minors} \label{sec:proximal}

In this section, we prove Lemma~\ref{lem:proximal_step} for two rank-$k$ matroids $\M_1, \M_2$ on $n$ elements ($1 \le k \le n$), with no assumption that a common basis exists.
Throughout this section, all occurrences of $K$ may be increased to a fixed polynomial in the overhead factor $R$ of Section~\ref{subsec:small_rank_tree} and $\log(4nT/\gamma)$ (so $K = n^{o(1)}$ when $T$ and $1/\gamma$ are polynomial in $n$).

\subsection{Snapshots, frozen elements, and one-element greedy sensitivity} \label{subsec:frozen_elements}

Condition on a good perturbation tree and good kinetic walks (Lemma~\ref{lem:tree_good_event}) for both matroids simultaneously.
Hereafter, the index $t$ represents a uniform pair $(\ell, \tau) \in [B] \times \{0, \dots, T - 1\}$, and $\E_t$ denotes the uniform average over these $B T$ pairs.
All greedy optimizations use the same fixed lexicographic tie-breaking rule on $E$ (equivalent to an infinitesimal perturbation breaking all ties strictly).
For a single matroid, write $b_t(q) \in \{0, 1\}^n$ for the greedy maximizing basis vector at the perturbed scores with initial prices $q$, and $f(q)$ for the average perturbed support value.

By Lemma~\ref{lem:snapshot}, at any snapshot $q \in \cD$ we compute $b_t(q)$ and nested sets $S_{t, r}$ for dyadic $r \in \{1, 1/2, \dots, 1/T\}$ in at most $K n$ insertion queries, satisfying
\begin{equation} \label{eq:prox_St}
    S_{t, r} \subseteq S_{t, 2r} \quad (r < 1), \qquad \E_t |S_{t, r}| \le K k r,
\end{equation}
where every coordinate outside $S_{t, r}$ has critical gap at least $\gamma r$ at the snapshot (in fact at least $3\gamma r$), and every coordinate outside $S_{t, 1}$ is fixed even under price changes of $\ell_\infty$-norm at most $2\gamma$ (in fact $4\gamma$).

For any $p$ with $\|p - q\|_\infty \le 2\gamma$, define $b_{t, r}(p)$ to be the greedy maximizing basis vector at $p$ subject to fixing all coordinates outside $S_{t, r}$ to their values in $b_t(q)$.
Since the fixed insiders $b_t(q) \setminus S_{t, r}$ form a known independent set, computing $b_{t, r}(p)$ by contracting them and deleting the fixed outsiders takes at most $|S_{t, r}|$ insertion queries; in particular, $b_{t, 1}(p) = b_t(p)$ (both use the same lexicographic rule and all maximizing bases at $p$ agree with $b_t(q)$ outside $S_{t, 1}$).
Define the Bregman divergence of $f$:
\begin{equation*}
    D_f(q, p) = f(q) - f(p) - (\E_t b_t(p)) \cdot (q - p) \ge 0.
\end{equation*}
Writing $s_t(q) = q + \xi_t$ and $s_t(p) = p + \xi_t$, note that $D_f(q, p) = \E_t[h(s_t(q)) - s_t(q) \cdot b_t(p)]$ is precisely the average score loss of $b_t(p)$ evaluated at the snapshot scores $s_t(q)$.

\begin{lemma}[Divergence bounds for nested minors] \label{lem:nested_minor_bounds}
For any $q, p \in \cD$ with $\|p - q\|_\infty \le 2\gamma$ and any dyadic $r, h \in [1/T, 1]$:
\begin{align}
    \E_t \bigl\|b_{t, 2r}(p) - b_{t, r}(p)\bigr\|_2^2 &\le \frac{8 D_f(q, p)}{\gamma r} \qquad (r < 1), \label{eq:minor_diff_var} \\
    \E_t \bigl\|b_{t, r}(p) - b_t(q)\bigr\|_2^2 &\le K k r, \label{eq:minor_base_var} \\
    \E_t \bigl\|b_t(p) - b'_t(q)\bigr\|_2^2 &\le K k h + \frac{2 D_f(q, p)}{\gamma h}, \label{eq:minor_snap_dist}
\end{align}
where $b'_t(q)$ in~\eqref{eq:minor_snap_dist} may be any convex combination of maximizing bases at the snapshot scores $s_t(q)$ for each $t$.
\end{lemma}

\begin{proof}
Since the squared Euclidean distance of two $\{0, 1\}$-vectors equals their $\ell_1$ (Hamming) distance,~\eqref{eq:minor_base_var} follows immediately from~\eqref{eq:prox_St} because $b_{t, r}(p)$ and $b_t(q)$ agree outside $S_{t, r}$.

For~\eqref{eq:minor_diff_var}, fix $t$ and let $d_r$ be the number of coordinates outside $S_{t, r}$ on which $b_t(p)$ and $b_t(q)$ disagree.
Every such disagreed coordinate has critical gap at least $\gamma r$ at the snapshot scores $s_t(q)$.
By Lemma~\ref{lem:critical_price_gap}(i), pair the departures $b_t(q) \setminus b_t(p)$ bijectively with the arrivals $b_t(p) \setminus b_t(q)$ via exchanges valid in $b_t(q)$.
Every pair has nonnegative loss at $s_t(q)$, and by Lemma~\ref{lem:critical_price_gap}(iii) any pair containing one of the $d_r$ counted coordinates loses at least $\gamma r$.
Since each pair contains at most two counted coordinates, the loss of $b_t(p)$ at $s_t(q)$ is at least $\gamma r d_r / 2$:
\begin{equation} \label{eq:dr_loss}
    \frac{\gamma r}{2} d_r \le h(s_t(q)) - s_t(q) \cdot b_t(p).
\end{equation}
We next show that $\|b_{t, r}(p) - b_t(p)\|_1 \le 2 d_r$.
First impose all frozen statuses outside $S_{t, r}$ on which $b_t(p)$ already agrees with $b_t(q)$; $b_t(p)$ remains the unique lexicographic maximizing basis in the resulting minor.
Now impose the remaining $d_r$ frozen statuses one by one (which are jointly feasible since $b_t(q)$ satisfies all of them).
By one-element sensitivity of greedy under strict (lexicographic) score order in the current minor with greedy basis $B$:
\begin{itemize}
    \item A forced insertion (contraction) of $e \notin B$ causes greedy to maintain $B_s + e$ until reaching the cheapest element $x^*$ of $C(B, e) \setminus \{e\}$, where $x^*$ becomes spanned and is dropped; from then on the span coincides with the original greedy run, producing $B - x^* + e$.
    \item Dually, a forced deletion of $e \in B$ causes greedy to omit $e$ and later insert the most expensive element $y^*$ whose fundamental circuit in $B$ contains $e$, after which the span matches the original run, producing $B - e + y^*$.
\end{itemize}
Thus each of the $d_r$ constraints changes the optimal basis by at most one swap ($\ell_1$-distance at most $2$, or $0$ if the current basis already satisfies the constraint), proving $\|b_{t, r}(p) - b_t(p)\|_1 \le 2 d_r$.
Since $S_{t, r} \subseteq S_{t, 2r}$ implies $d_{2r} \le d_r$, the triangle inequality gives
\begin{equation*}
    \|b_{t, 2r}(p) - b_{t, r}(p)\|_2^2 = \|b_{t, 2r}(p) - b_{t, r}(p)\|_1 \le 2 d_{2r} + 2 d_r \le 4 d_r.
\end{equation*}
Combining with~\eqref{eq:dr_loss} and averaging over $t$ yields~\eqref{eq:minor_diff_var}.

Finally, for~\eqref{eq:minor_snap_dist}, every maximizing basis at $s_t(q)$ agrees with $b_t(q)$ outside $S_{t, h}$ (where critical gaps are at least $\gamma h > 0$).
Hence for every optimal basis $b^*_t(q)$ at $s_t(q)$, $\|b_t(p) - b^*_t(q)\|_2^2 = \|b_t(p) - b^*_t(q)\|_1 \le |S_{t, h}| + d_h$.
By convexity of $\|\cdot\|_2^2$, the same bound holds for any convex combination $b'_t(q)$ of optimal bases at $s_t(q)$; applying~\eqref{eq:prox_St} and~\eqref{eq:dr_loss} (with $r = h$) and averaging over $t$ proves~\eqref{eq:minor_snap_dist}.
\end{proof}

\subsection{A stochastic subgradient oracle and its second moment} \label{subsec:stoch_oracle}

Fix $\|z\|_\infty \le 2H$, scale $0 < \rho \le \gamma$, and rational $\beta \in \bR^n$.
Writing $f(p) = f_1(a_0 + p) + f_2(b_0 - p)$ for the smoothed objective~\eqref{eq:smoothed_f}, define on $Q = [-1, 1]^n$:
\begin{equation*}
    G(w) = \frac{f(z + \rho w)}{\rho}, \qquad P(w) = G(w) + \beta \cdot w + \frac{\lambda}{2}\|w\|_2^2 \qquad \left(\lambda = \frac{k}{n}\right).
\end{equation*}
Let $g(w) = \E_t b_t^{(1)}(a_0 + z + \rho w) - \E_t b_t^{(2)}(b_0 - z - \rho w) \in \partial G(w)$ be the canonical subgradient of $G$, and let $D_G(u, w) = G(u) - G(w) - g(w) \cdot (u - w)$.
For any $u, w \in Q$, setting $q_1 = a_0 + z + \rho u$, $p_1 = a_0 + z + \rho w$, $q_2 = b_0 - z - \rho u$, and $p_2 = b_0 - z - \rho w$ gives $\|p_i - q_i\|_\infty = \rho\|w - u\|_\infty \le 2\gamma$ and
\begin{equation} \label{eq:DG_sum}
    D_{f_1}(q_1, p_1) + D_{f_2}(q_2, p_2) = \rho D_G(u, w) \le \gamma D_G(u, w).
\end{equation}
Let $w_* \in Q$ be the unique minimizer of the strongly convex function $P$ over $Q$.
By convex optimality, there exists $g_* \in \partial G(w_*)$ such that
\begin{equation*}
    d_* := g_* + \beta + \lambda w_* \quad \text{satisfies} \quad d_* \cdot (w - w_*) \ge 0 \quad \text{for all } w \in Q.
\end{equation*}
Define the excess error $e(w) = P(w) - P(w_*) - d_* \cdot (w - w_*)$, and observe that $e(w) \ge \frac{\lambda}{2}\|w - w_*\|_2^2$ for all $w \in Q$.

\subparagraph*{The telescopic variance-reduced estimator.}
Given a snapshot $u \in Q$ and a dyadic scale $h \in [1/T, 1]$, preprocess both matroids at $q_1 = a_0 + z + \rho u$ and $q_2 = b_0 - z - \rho u$ via Lemma~\ref{lem:snapshot} ($2 K n$ queries).
For a query point $w \in Q$ (with $p_1 = a_0 + z + \rho w$, $p_2 = b_0 - z - \rho w$), form for each matroid $i \in \{1, 2\}$ the random estimator
\begin{equation} \label{eq:telescopic_est}
    \widehat{b}^{(i)}(w) = \E_t b_t^{(i)}(q_i) + b_{t_0, h}^{(i)}(p_i) - b_{t_0}^{(i)}(q_i) + \sum_{r = h, 2h, \dots, 1/2} \frac{J_r}{h/r}\Bigl(b_{t_r, 2r}^{(i)}(p_i) - b_{t_r, r}^{(i)}(p_i)\Bigr),
\end{equation}
where the sum is empty when $h = 1$, each index $t_0, t_r$ is sampled uniformly from $[B] \times \{0, \dots, T - 1\}$, each $J_r \sim \mathrm{Bernoulli}(h/r)$, and all random draws are fresh and independent across terms, matroids, and requests.
Summands with $J_r = 0$ incur zero queries.
Finally, set $\widehat{d}(w) = \widehat{b}^{(1)}(w) - \widehat{b}^{(2)}(w) + \beta + \lambda w$.

\begin{lemma}[Properties of the stochastic oracle] \label{lem:stoch_oracle}
Conditioned on the good perturbation families and all history prior to the request at $w \in Q$:
\begin{enumerate}[(i)]
    \item $\E[\widehat{d}(w)] = g(w) + \beta + \lambda w$, and computing $\widehat{d}(w)$ uses at most $K k h$ expected insertion queries (after increasing $K$ by $O(\log T)$).
    \item The second moment around $d_*$ satisfies
    \begin{equation} \label{eq:second_moment}
        \E\bigl\|\widehat{d}(w) - d_*\bigr\|_2^2 \le K \left(k h + \frac{D_G(u, w) + D_G(w_*, w)}{h} + e(w)\right).
    \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(i)} Because $\|p_i - q_i\|_\infty \le 2\gamma$, we have $b_{t, 1}^{(i)}(p_i) = b_t^{(i)}(p_i)$, so taking expectations in~\eqref{eq:telescopic_est} telescopes directly to $\E[\widehat{b}^{(i)}(w)] = \E_t b_t^{(i)}(p_i)$.
Hence $\E[\widehat{d}(w)] = g(w) + \beta + \lambda w$.
By~\eqref{eq:prox_St}, the expected query cost of $b_{t_0, h}^{(i)}(p_i)$ is at most $K k h$, and each term $r$ in the sum incurs expected cost $(h/r) \cdot (K k (2r) + K k r) = 3 K k h$ (note that subproblems with $S_{t, r} = \emptyset$ cost zero queries, allowing an expected cost smaller than $1$).
Summing over at most $\log T$ dyadic scales and both matroids gives $O(K k h \log T) \le K' k h$ expected queries.

\emph{(ii)} First bound the conditional variance of $\widehat{b}^{(i)}(w)$.
By independence of $t_0$ and $(t_r, J_r)$ across $r$, the variance is at most the sum of second moments of the random terms: by~\eqref{eq:minor_base_var} and~\eqref{eq:minor_diff_var},
\begin{equation*}
    \E\bigl\|\widehat{b}^{(i)}(w) - \E_t b_t^{(i)}(p_i)\bigr\|_2^2
    \le K k h + \sum_{r = h, 2h, \dots, 1/2} \frac{r}{h} \cdot \frac{8 D_{f_i}(q_i, p_i)}{\gamma r}
    \le K k h + \frac{8 (\log T) D_{f_i}(q_i, p_i)}{\gamma h}.
\end{equation*}
Notice that $r$ cancels identically in every term of the sum.
Combining both matroids via~\eqref{eq:DG_sum} gives $\mathrm{Var}(\widehat{d}(w)) \le K'\bigl(k h + D_G(u, w)/h\bigr)$.

Next, write $\E\|\widehat{d}(w) - d_*\|_2^2 = \mathrm{Var}(\widehat{d}(w)) + \|(g(w) - g_*) + \lambda(w - w_*)\|_2^2$.
Because $G$ is a finite uniform average of maxima of affine functions, subdifferentiating term by term yields for each index $t$ and each matroid $i$ a convex combination $b_t^{(i)*}(q_i^*)$ of maximizing bases at $w_*$'s shifted prices $q_i^*$ such that $g_* = \E_t b_t^{(1)*}(q_1^*) - \E_t b_t^{(2)*}(q_2^*)$.
By Jensen's inequality and~\eqref{eq:minor_snap_dist} (with snapshot $w_*$ and comparison point $w$) together with~\eqref{eq:DG_sum},
\begin{equation*}
    \|g(w) - g_*\|_2^2
    \le 2 \sum_{i = 1}^2 \E_t\bigl\|b_t^{(i)}(p_i) - b_t^{(i)*}(q_i^*)\bigr\|_2^2
    \le 4 K k h + \frac{4 D_G(w_*, w)}{h}.
\end{equation*}
Finally, since $\lambda = k/n \le 1$, we have $\lambda^2\|w - w_*\|_2^2 \le \lambda\|w - w_*\|_2^2 \le 2 e(w)$.
Combining all terms and increasing $K$ proves~\eqref{eq:second_moment}.
\end{proof}

\subsection{Halving the error scale and returning explicit bases} \label{subsec:halving_scale}

Algorithm~\ref{alg:proximal_step} runs $\log T$ variance-reduced stages at halving scales $h \in \{1, 1/2, \dots, 2/T\}$, and then evaluates a final snapshot to return explicit basis lists and the observable residual.

\begin{algorithm}[htbp]
    \caption{Single-scale proximal optimization step (proving Lemma~\ref{lem:proximal_step})}
    \label{alg:proximal_step}
    \KwInput{Center $\|z\|_\infty \le 2H$; scale $0 < \rho \le \gamma$; rational $\beta \in \bR^n$; preprocessed good perturbation families at scale $\gamma$.}
    \KwOutput{Rational $\widehat{w} \in Q$, explicit maximizing basis lists at $\widehat{v} = z + \rho\widehat{w}$, average difference $\widehat{g}$, and residual $\widehat{r}$.}
    Initialize $u \gets 0$ and $c \gets 1/64$. \\
    \For{$h \in \{1, 1/2, 1/4, \dots, 2/T\}$ (total $\log T$ stages)}{
        Preprocess both matroids at snapshot $u$ ($q_1 = a_0 + z + \rho u$, $q_2 = b_0 - z - \rho u$) via Lemma~\ref{lem:snapshot}. \\
        Set $\eta \gets h / (512 K)$, $N_{\mathrm{iter}} \gets \lceil 64 / (\eta \lambda) \rceil$, and $s_0 \gets u$. \\
        \For{$j = 0$ \KwTo $N_{\mathrm{iter}} - 1$}{
            Set $w_j \gets (s_j + c u) / (1 + c)$. \\
            Draw fresh stochastic subgradient $\widehat{d}_j \gets \widehat{d}(w_j)$ via~\eqref{eq:telescopic_est}. \\
            Update $s_{j + 1} \gets \proj_Q(s_j - \eta \widehat{d}_j)$ (coordinatewise clipping to $[-1, 1]^n$).
        }
        Set $u \gets \frac{1}{N_{\mathrm{iter}}} \sum_{j = 0}^{N_{\mathrm{iter}} - 1} w_j$.
    }
    Set $\widehat{w} \gets u$ and $\widehat{v} \gets z + \rho \widehat{w}$. \\
    Run Lemma~\ref{lem:snapshot} at $a_0 + \widehat{v}$ and $b_0 - \widehat{v}$ to compute the full lists of greedy maximizing bases; let $\widehat{g}$ be their average difference and $\widehat{r} \gets \max_{b \in Q} (\widehat{g} + \beta + \lambda\widehat{w}) \cdot (\widehat{w} - b)$. \\
    \Return{$(\widehat{w}, \text{basis lists}, \widehat{g}, \widehat{r})$.}
\end{algorithm}

\begin{proof}[Proof of Lemma~\ref{lem:proximal_step}]
\emph{One halving stage.}
Consider a single stage of Algorithm~\ref{alg:proximal_step} at scale $h$ starting from $u \in Q$ and outputting $u' = \frac{1}{N_{\mathrm{iter}}} \sum_{j = 0}^{N_{\mathrm{iter}} - 1} w_j$.
At iteration $j$, note that $s_j - w_* = (w_j - w_*) + c(w_j - u)$.
Because $e(x) = P(x) - P(w_*) - d_* \cdot (x - w_*)$ has subgradient $g(w_j) + \beta + \lambda w_j - d_*$ at $w_j$, and the linear terms cancel in its Bregman divergence while the quadratic term $\frac{\lambda}{2}\|x\|_2^2$ contributes $\frac{\lambda}{2}\|w_j - x\|_2^2 \ge 0$, every $x \in Q$ satisfies
\begin{equation*}
    \bigl(g(w_j) + \beta + \lambda w_j - d_*\bigr) \cdot (w_j - x)
    = e(w_j) - e(x) + D_G(x, w_j) + \frac{\lambda}{2}\|w_j - x\|_2^2
    \ge e(w_j) - e(x) + D_G(x, w_j).
\end{equation*}
Applying this inequality with $x = w_*$ (using $e(w_*) = 0$) and with $x = u$ (multiplied by $c$), and summing, gives
\begin{equation} \label{eq:stage_lb}
    \bigl(g(w_j) + \beta + \lambda w_j - d_*\bigr) \cdot (s_j - w_*)
    \ge (1 + c) e(w_j) - c e(u) + D_G(w_*, w_j) + c D_G(u, w_j).
\end{equation}
On the other hand, optimality $d_* \cdot (x - w_*) \ge 0$ for all $x \in Q$ implies $w_* = \proj_Q(w_* - \eta d_*)$.
By nonexpansiveness of the Euclidean projection $\proj_Q$,
\begin{equation*}
    \|s_{j + 1} - w_*\|_2^2
    = \bigl\|\proj_Q(s_j - \eta \widehat{d}_j) - \proj_Q(w_* - \eta d_*)\bigr\|_2^2
    \le \|s_j - w_*\|_2^2 - 2\eta(\widehat{d}_j - d_*) \cdot (s_j - w_*) + \eta^2 \|\widehat{d}_j - d_*\|_2^2.
\end{equation*}
Taking conditional expectations given the history up to $s_j$ and using Lemma~\ref{lem:stoch_oracle} yields
\begin{equation} \label{eq:stage_ub}
    \bigl(g(w_j) + \beta + \lambda w_j - d_*\bigr) \cdot (s_j - w_*)
    \le \frac{\|s_j - w_*\|_2^2 - \E\|s_{j + 1} - w_*\|_2^2}{2\eta} + \frac{\eta}{2}\E\|\widehat{d}_j - d_*\|_2^2.
\end{equation}
Since $\eta = h / (512 K)$, $c = 1/64$, and $h \le 1$, substituting~\eqref{eq:second_moment} into $\frac{\eta}{2}\E\|\widehat{d}_j - d_*\|_2^2$ gives
\begin{equation*}
    \frac{\eta}{2}\E\|\widehat{d}_j - d_*\|_2^2
    \le \frac{k h^2}{1024} + \frac{D_G(u, w_j) + D_G(w_*, w_j)}{1024} + \frac{h}{1024} e(w_j),
\end{equation*}
whose last three terms are all strictly absorbed by $c D_G(u, w_j) + D_G(w_*, w_j) + c e(w_j)$ on the right-hand side of~\eqref{eq:stage_lb}.
Combining~\eqref{eq:stage_lb} and~\eqref{eq:stage_ub}, summing over $j = 0, \dots, N_{\mathrm{iter}} - 1$, taking total expectations, dividing by $N_{\mathrm{iter}}$, and applying convexity of $e$ together with $s_0 = u$ and $\|u - w_*\|_2^2 \le 2 e(u)/\lambda$ yields
\begin{equation*}
    \E[e(u')]
    \le \left(\frac{1}{N_{\mathrm{iter}} \eta \lambda} + c\right) \E[e(u)] + \frac{k h^2}{1024}
    \le \frac{1}{32}\E[e(u)] + \frac{k h^2}{1024},
\end{equation*}
since $N_{\mathrm{iter}} \ge 64 / (\eta \lambda)$ and $c = 1/64$.

At initialization $u = 0$, we have
\begin{equation*}
    e(0) = G(0) - G(w_*) + g_* \cdot w_* + \frac{\lambda}{2}\|w_*\|_2^2 \le 2k + 2k + \frac{k}{2} \le 5k,
\end{equation*}
because both $g_*$ and any subgradient $g_0 \in \partial G(0)$ satisfy $\|g_*\|_1, \|g_0\|_1 \le 2k$, $\|w_*\|_\infty \le 1$, and $\lambda \|w_*\|_2^2 \le \lambda n = k$.
After the first stage ($h = 1$), $\E[e(u')] \le \frac{5k}{32} + \frac{k}{1024} < \frac{k}{4} = k(1/2)^2$.
By induction, halving $h$ maintains $\E[e(u)] \le k h^2$ at the start of every stage (as $\frac{1}{32} + \frac{1}{1024} < \frac{1}{4}$).
After all $\log T$ stages (ending with $h = 2/T$), the output $\widehat{w}$ satisfies
\begin{equation*}
    \E[e(\widehat{w})] \le \frac{k}{T^2}, \qquad
    \E\|\widehat{w} - w_*\|_\infty \le \sqrt{\E\|\widehat{w} - w_*\|_2^2} \le \sqrt{\frac{2}{\lambda}\E[e(\widehat{w})]} = \frac{\sqrt{2n}}{T}.
\end{equation*}

\emph{Query cost and list variation.}
One stage at scale $h$ uses $2 K n$ queries for its snapshot plus $N_{\mathrm{iter}} \cdot K k h = O\bigl(\frac{K}{h \lambda} \cdot K k h\bigr) = O(K^2 n)$ expected queries for the stochastic oracle (as $k / \lambda = n$).
Across $\log T$ stages plus the final snapshot ($2 K n$ queries), the expected query cost is $O(K^2 n \log T)$, which is bounded by $K' n$ upon increasing $K$ to a fixed polynomial in $R$ and $\log(4nT/\gamma)$.
The final snapshot lists have total variation at most $R n \le K' n$ by Lemma~\ref{lem:snapshot}(iii).

\emph{Residual bound~\eqref{eq:step_residual}.}
Let $\widehat{v} = z + \rho \widehat{w}$ and $v_* = z + \rho w_*$.
Because $\|a_0 + \widehat{v} - (a_0 + v_*)\|_\infty = \rho\|\widehat{w} - w_*\|_\infty \le \gamma\|\widehat{w} - w_*\|_\infty$ (and identically for side~$2$), applying the movement bound~\eqref{eq:movement_bound} of Lemma~\ref{lem:snapshot} to both matroids (with the optimal mixture representing $g_*$ at $v_*$) gives pointwise on the good event:
\begin{equation*}
    \|\widehat{g} - g_*\|_1 \le K k\left(\|\widehat{w} - w_*\|_\infty + \frac{1}{T}\right).
\end{equation*}
For any $b \in Q$, using $d_* \cdot (w_* - b) \le 0$ and $\|\widehat{w} - b\|_\infty \le 2$, we obtain
\begin{align*}
    (\widehat{g} + \beta + \lambda \widehat{w}) \cdot (\widehat{w} - b)
    &= \bigl(\widehat{g} - g_* + \lambda(\widehat{w} - w_*)\bigr) \cdot (\widehat{w} - b) + d_* \cdot (\widehat{w} - w_*) + d_* \cdot (w_* - b) \\
    &\le 2\|\widehat{g} - g_*\|_1 + 2\lambda\|\widehat{w} - w_*\|_1 + \|d_*\|_1 \|\widehat{w} - w_*\|_\infty.
\end{align*}
Since $g_*$ is a difference of two vectors in $[0, 1]^n$, we have $\|g_*\|_\infty \le 1$, hence $\|g_*\|_1 \le n$; together with $\lambda\|w_*\|_1 \le k \le n$ and $\|\beta\|_1 \le n\|\beta\|_\infty$, this yields $\|d_*\|_1 \le n(2 + \|\beta\|_\infty)$.
Taking expectations (conditional on the good families and prior history) and using $\E\|\widehat{w} - w_*\|_\infty \le \sqrt{2n}/T$ gives
\begin{equation*}
    \E[\widehat{r}] \le K' \frac{n^{3/2}(1 + \|\beta\|_\infty)}{T},
\end{equation*}
establishing~\eqref{eq:step_residual} and completing the proof of Lemma~\ref{lem:proximal_step}.
\end{proof}

% ============================================================================
% capped_distances.tex
% ============================================================================
\section{Exact Capped Distances from One-Sided Tests} \label{sec:capped_distances}

In this section, we adapt the DAG-projection method of Haeupler, Jiang, and Saranurak~\cite{haeupler2026dag} to the one-sided bipartite test model and prove the following theorem, which immediately implies Lemma~\ref{lem:capped_distances} (setting $b(x) = 0$ for $x \in S$ and $b(x) = \infty$ for $x \notin S$, and noting $Q^{O(1)} = B(n)$ when $M \le n^{O(1)}$).

\begin{theorem}[Distance Theorem] \label{thm:distance}
Let $G = (V_G, A_G)$ be a directed graph on $n$ vertices with nonnegative integral arc lengths.
Besides explicit arcs, allow a constant number of implicit directed bipartite parts: in each part, either all arcs point from rows to columns or all point from columns to rows, a row can test in one query whether it has a neighbor in any given subset of the columns, and the length of any present arc $u \to v$ is $\alpha(u) + \beta(v)$ where $\alpha, \beta$ are known, possibly signed, part-specific integer functions given in binary.
Different parts may use different bipartitions.

Given nonnegative integral starting labels $b : V_G \to \bZ_{\ge 0} \cup \{\infty\}$ and an integer cap $1 \le M \le n^{O(1)}$, define
\begin{equation*}
    L = \bigl\lceil \log\bigl(8n(M + 1)\bigr) \bigr\rceil, \qquad
    Q = 2^{\left\lceil \bigl(L^2 \lceil \log(2L) \rceil\bigr)^{1/3} \right\rceil}.
\end{equation*}
There is a Las Vegas algorithm that computes
\begin{equation*}
    d(v) = \min_{x \in V_G} \bigl\{b(x) + \dist_G(x, v)\bigr\}
\end{equation*}
for all $v \in V_G$ (reporting $\infty$ for values above $M$) together with an explicit subgraph $H \subseteq G$ supporting all finite answers, using $n Q^{O(1)} = n B(n) = n^{1+o(1)}$ expected row tests and expected local computation time polynomial in the input bit length.
(On an induced $m$-vertex subgraph with the same global parameters $L, Q$, the bound is $m Q^{O(1)}$ row tests. The magnitudes of the arc lengths do not enter $Q$.)
\end{theorem}

Throughout this section, we may assume $L$ is larger than any fixed absolute constant, since for bounded $L$ we have $n = O(1)$ and can discover the entire graph by testing all vertex pairs in $O(1)$ row tests.

\subsection{One-sided relaxations, circuits, and restrictions} \label{subsec:circuits}

\subparagraph*{Implementing one relaxation in $O(L)$ tests per vertex.}
Given current labels $a : V_G \to \bR_{\ge 0} \cup \{\infty\}$ (or restricted to a subset $U \subseteq V_G$), one \emph{relaxation} computes for each receiving vertex $v$ the value $\min_{u : u \to v} (a(u) + \alpha(u) + \beta(v))$ over each implicit part (and explicit arcs), recording every selected winning arc (in its original orientation) into an explicit graph $H$ initially containing all explicit input arcs.
\begin{itemize}
    \item \emph{Arcs into rows (columns $\to$ rows):} Sort the sending columns $u$ (with $a(u) < \infty$) in nondecreasing order of the key $a(u) + \alpha(u)$ as $u_1, \dots, u_q$.
    For each row $v$, test whether $v$ has an incoming neighbor in $\{u_1, \dots, u_q\}$; if so, find the smallest index $i$ such that $v$ has a neighbor in $\{u_1, \dots, u_i\}$ by binary search ($O(\log(2n)) = O(L)$ row tests), add $u_i \to v$ to $H$, and set its relaxed label to $a(u_i) + \alpha(u_i) + \beta(v)$.
    \item \emph{Arcs out of rows (rows $\to$ columns):} Sort the sending rows $u$ (with $a(u) < \infty$) by nondecreasing key $a(u) + \alpha(u)$, and maintain the set $W_{\mathrm{un}}$ of still-unassigned receiving columns.
    Process rows $u$ in key order: while $u$ has an outgoing neighbor in $W_{\mathrm{un}}$ ($1$ test), binary search inside $W_{\mathrm{un}}$ ($O(L)$ tests) to locate one such column $v$, record $u \to v$ in $H$ with relaxed value $a(u) + \alpha(u) + \beta(v)$, and remove $v$ from $W_{\mathrm{un}}$.
    Each row incurs one unsuccessful test and each assigned column incurs $O(L)$ tests.
\end{itemize}
Either orientation---as well as on any restricted subset $U$ and in \emph{reverse} searches on the transpose $G^T$ (which swaps the two orientations while keeping lengths separable as $\beta(v) + \alpha(u)$, recording selected arcs in $H$ in their original orientation)---costs $O(L)$ row tests per participating vertex in total.

\subparagraph*{Circuits and the induced relation $P_C(U)$.}
A \emph{circuit} $C$ is a directed acyclic graph whose vertices are \emph{copies} of vertices of $G$; the original vertex $v \in V_G$ of a copy $v'$ is its \emph{color}.
In the \emph{initial circuit} of an induced subgraph $G[V]$, each color $v \in V$ has an input copy and an output copy connected by a single implicit relaxation unit carrying the original arcs of $G[V]$.
Larger circuits are built from disjoint copies of existing circuits by adding:
(i) explicit zero-length wires between copies of the same color, and
(ii) explicit shortcut arcs $x' \to y'$ whose lengths are nonnegative integers certified by genuine walks in $H$ between the colors of $x'$ and $y'$.
Every implicit relaxation remains a single unit in topological order, with each copy participating in at most one implicit relaxation unit.
To propagate labels through $C$ (forward or in transpose), we process implicit units and explicit wires in topological order (taking the minimum of an implicit unit's output and any incoming explicit wires at each copy).

For any color subset $U \subseteq V_G$, the \emph{restriction} $C[U]$ keeps only copies whose colors lie in $U$ (along with all explicit wires/shortcuts between surviving copies and each implicit relaxation unit restricted to its copies in $U$); let $s_C(U)$ denote the number of copies in $C[U]$.
Define a directed distance relation $P_C(U)$ on $U$ with step lengths
\begin{equation*}
    \ell_U(x, y) = \min_{x', y'} \dist_{C[U]}(x', y'),
\end{equation*}
where $x'$ and $y'$ range over all copies in $C[U]$ of colors $x$ and $y$, respectively (every color has a copy, so $\ell_U(x, x) = 0$, and a step may start at any copy of the current color).
Relaxing $P_C(U)$ (or its transpose) initializes every copy in $C[U]$ to the current label of its color, propagates minima through $C[U]$, and takes the minimum per color; this costs $O(L s_C(U))$ row tests, and one may add a common step penalty $\kappa$ after each step.
Predecessors witness all attained values in $H$ after removing penalties; explicit shortcuts retain their valid walk certificates in $H$ even if a later restriction deletes an intermediate color of a certifying walk.

Two basic properties make restrictions effective:
(1) copy counts are additive over disjoint color sets ($s_C(U_1 \sqcup U_2) = s_C(U_1) + s_C(U_2)$); and
(2) for any step $u \to v$ of $P_C(U)$ of cost $c$, fixing a shortest copy path in $C[U]$, every color $z$ occurring on that copy path satisfies $\ell_U(u, z) + \ell_U(z, v) \le c$, and whenever a subset $W \subseteq U$ contains every color on that copy path, the entire copy path survives in $C[W]$ with the exact same cost $c$.

\subsection{Projecting walks with a bounded number of steps} \label{subsec:projection}

Fix a circuit $C$ (built on an ambient induced subgraph $G[V]$) and set
\begin{equation*}
    \theta = \frac{1}{1000 L^4}.
\end{equation*}
Given any color subset $U \subseteq V$ of size $m = |U| \ge 1$, we recursively construct a projection circuit $\mathrm{Proj}(C, U)$ with designated input and output ports for $U$ such that, with high probability simultaneously for every pair $(x, y) \in U \times U$ whose minimum cost in at most $Q$ steps of $P_C(U)$ is $p \le 2M$, $\mathrm{Proj}(C, U)$ contains a route from the input port of $x$ to the output port of $y$ of cost at most
\begin{equation} \label{eq:proj_stretch}
    (1 + 4 j \theta) p, \qquad \text{where } j = \lceil \log_Q m \rceil.
\end{equation}
All routes in $\mathrm{Proj}(C, U)$ represent genuine walks in $G[V]$ (witnessed in $H[V]$) regardless of success, and all recursive calls use restrictions of the \emph{same} circuit $C$.

If $m = 1$ (so $j = 0$), $\mathrm{Proj}(C, U)$ is simply an identity wire.
If $m \ge 2$, loop over every dyadic scale $D \in \{1, 2, 4, \dots, 2^{\lceil \log(2M) \rceil}\}$ ($O(L)$ scales).
At each scale $D$, build $L^2$ independent trials in parallel using common input and output ports with zero-length wires, and also include an identity wire for each color.
For a pair with $p > 0$, we analyze the scale $D$ with $p \le D \le 2p$; for $p = 0$, we use $D = 1$.
In a single trial at scale $D$, set
\begin{equation*}
    \rho = \frac{\theta D}{2}, \qquad \kappa = \frac{\rho}{Q}, \qquad t_0 = \max\left\{1,\; \frac{m}{Q}\right\}.
\end{equation*}

\subparagraph*{Ordered partition.}
We recursively partition $W$ (starting at $W = U$) into an ordered sequence of leaves, stopping whenever $|W| \le t_0$ (calling such a leaf \emph{small}).
At each node $W$ with $|W| > t_0$, work with the penalized relation $P_C(W)$ having step costs $\ell_W + \kappa$.
Because every step costs at least $\kappa$ (while $0$ steps cost $0$), initializing a source set to $0$ and running $2Q$ relaxations (retaining previous minima after each step) computes \emph{exact} penalized distances through radius $2\rho = 2Q\kappa$ from or to any subset (these penalties are used only for constructing the partition).
Perform the following randomized step at $W$:
\begin{enumerate}[(1)]
    \item Sample $L^2$ uniform colors of $W$ independently with replacement, and run both a forward search and a reverse search ($2Q$ relaxations each) from each sample.
    Let $A \subseteq W$ consist of all colors $v \in W$ whose out-ball of penalized radius $2\rho$ contains at most $\frac{5}{8} L^2$ samples (counting multiplicities, read directly from the reverse searches of the samples); define $B \subseteq W$ analogously using in-balls (read from the forward searches).
    \item Draw a cutoff radius $r$ uniformly at random from the $Q$-element grid $\{\rho, \rho + \kappa, \dots, 2\rho - \kappa\}$.
    \item Independently of $r$, for every $i \in \{0, 1, \dots, \lceil \log n \rceil + 3\}$, draw $L^2$ independent random subsets of $A$ by retaining each element of $A$ independently with probability $2^{-i}$, and do the same for $B$.
    (Rate $i = 0$ includes the full sets $A$ and $B$.)
    For each sampled subset $A' \subseteq A$, compute the indicator bit $f(v) = \one[\dist_{W, \kappa}(A', v) \le r]$ via one forward set search; for each $B' \subseteq B$, compute $g(v) = \one[\dist_{W, \kappa}(v, B') \le r]$ via one reverse set search.
    \item If some candidate bit ($f$ or $g$) places at least $|W|/256$ vertices on both sides ($0$ and $1$), split $W$ by any such bit, ordering the two children by \emph{increasing $f$} ($\{f = 0\}$ before $\{f = 1\}$) or \emph{decreasing $g$} ($\{g = 1\}$ before $\{g = 0\}$), and recurse on both children.
    \item Otherwise, let $f_*, g_*$ be the full-set bits for $A, B$.
    If either $|\{f_* = 1\}| \ge |W|/8$ or $|\{g_* = 1\}| \ge |W|/8$, \emph{discard} this trial.
    Otherwise, partition $W$ into the nonempty groups among
    \begin{equation*}
        G_1 = \{f_* = 0,\; g_* = 1\}, \qquad G_2 = \{f_* = 0,\; g_* = 0\}, \qquad G_3 = \{f_* = 1\}
    \end{equation*}
    in that order.
    Recurse on the outer groups $G_1$ and $G_3$ (each has size $< |W|/8$), and stop on the middle group $G_2$, calling $G_2$ \emph{small} if $|G_2| \le t_0$ and a \emph{large terminal} if $|G_2| > t_0$.
\end{enumerate}
Every continuing child has size at most $\frac{255}{256}|W|$, so the partition tree has depth $O(\log m) = O(L)$ and at most $O(m L)$ node visits.
Crucially, every color $x$ in a large terminal $G_2$ has $f_*(x) = g_*(x) = 0$; since self-reachability has cost $0 \le r$, $x$ belongs to neither $A$ nor $B$.
Hence both its out-ball and its in-ball of penalized radius $2\rho$ contain strictly more than $\frac{5}{8} L^2$ of the $L^2$ samples; by pigeonhole, some sampled color $z_x$ lies in both balls, giving genuine paths $x \leadsto z_x$ and $z_x \leadsto x$ in $P_C(W)$, each using at most $2Q$ steps and unpenalized cost at most $2\rho$ (witnessed in $H[V]$ by the sample searches).

\begin{lemma}[Trial survival and bad-step bound] \label{lem:trial_survival}
In a single trial at scale $D$:
\begin{enumerate}[(i)]
    \item The probability that the trial is discarded is $2^{-\Omega(L^2)}$.
    \item Fix any walk $v_0 \to v_1 \to \cdots \to v_q$ in $P_C(U)$ of at most $q \le Q$ steps and total cost $p \le D$ (together with a fixed shortest copy path in $C[U]$ for each step).
    There exists $J = O(L^4/\theta) = O(L^8)$ such that, with probability at least $1/2$, the trial survives and encounters at most $J$ \emph{bad} steps along this walk.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(i) Probability of a balanced split.}
At a node $W$, by Hoeffding's inequality and a union bound over all $2|W| \le 2n$ balls of radius $2\rho$, except with probability $2n \exp(-2(1/8)^2 L^2) = 2^{-\Omega(L^2)}$, every center $a \in A$ has out-ball of radius $2\rho$ (and hence of radius $r$) of size at most $\frac{3}{4}|W|$, and symmetrically for every $b \in B$.
Condition on such a sample and fix $r$.
Suppose the full set $A$ covers at least $\frac{1}{8}|W|$ vertices within radius $r$ (the case for $B$ is identical).
For a random subset $A' \subseteq A$ at retention rate $q = 2^{-i}$, let $X$ be the fraction of $W$ covered within radius $r$ and $\mu(q) = \E[X]$.
Because $q \mapsto 1 - (1 - q)^k$ is concave with value $0$ at $0$, halving $q$ reduces $\mu(q)$ by at most a factor of $2$; since $\mu(1) \ge 1/8$ and at $i = \lceil \log n \rceil + 3$ we have $\mu(q) \le n q \le 1/8$, some tested rate $q$ satisfies $1/16 \le \mu(q) \le 1/8$.

Fix that rate $q$ and write $\mu = \mu(q)$.
For any vertex $v \in W$ covered by at least one center in $A$, fix an ordering of the centers in $A$ covering $v$ and condition on which center $c^*$ is the \emph{first} one selected into $A'$.
This forces $c^* \in A'$ (adding at most $\frac{3}{4}$ to the covered fraction), forces earlier centers out (only reducing coverage), and leaves all remaining centers independent at rate $q$ (with expected covered fraction at most $\mu$).
Hence $\E[X \mid v \text{ covered}] \le \mu + \frac{3}{4}$.
Averaging $X \one[v \text{ covered}]$ over $v \in W$ yields
\begin{equation*}
    \E[X^2] \le \mu\left(\mu + \frac{3}{4}\right)
    \implies
    \E[X(1 - X)] = \mu - \E[X^2] \ge \mu\left(\frac{1}{4} - \mu\right) \ge \frac{1}{128}.
\end{equation*}
Since $X(1 - X) \le 1/4$ always and $X(1 - X) < 1/256$ outside $[1/256, 255/256]$, we get $\Pr[X \in [1/256, 255/256]] \ge 1/64$.
Across $L^2$ independent draws at rate $q$, the conditional probability of finding no balanced split (and thus discarding at $W$) is at most $(63/64)^{L^2} = 2^{-\Omega(L^2)}$.
Summing over at most $O(m L)$ node visits (conditioning on the history prior to each node) bounds the discard probability of the trial by $O(m L) 2^{-\Omega(L^2)} = 2^{-\Omega(L^2)}$.

\emph{(ii) Stability of a fixed step.}
Fix a step $u \to v$ of $P_C(U)$ and its chosen shortest copy path of cost $c$.
Follow the unique partition node $W$ containing both $u$ and $v$ until they separate into different children or stop at a leaf.
At each visited node $W$, call the step \emph{stable} at $W$ if every one of the $O(L^3)$ candidate bits ($f$ and $g$, evaluated via their true distance thresholds in $P_C(W)$ even outside $[\rho, 2\rho]$) at both $u$ and $v$ is constant under changing $r$ by up to $\pm(c + \kappa)$.
Call the step \emph{bad} if it encounters instability at any node visited before or at its first split or stop (counting visits actually made even in a discarded trial).

Whenever the copy path survives in $C[W]$ and the step is stable at $W$, every color $z$ on the copy path satisfies $\ell_W(u, z) + \kappa \le c + \kappa$ and $\ell_W(z, v) + \kappa \le c + \kappa$, so for every candidate bit $f, g$:
\begin{equation*}
    f(u) \le f(z) \le f(v) \qquad \text{and} \qquad g(u) \ge g(z) \ge g(v).
\end{equation*}
(For instance, $f(u) = 1$ implies $\dist_{W, \kappa}(A', u) \le r - c - \kappa$ by stability, whence $\dist_{W, \kappa}(A', z) \le r$ and $f(z) = 1$; similarly $f(z) = 1$ implies $\dist_{W, \kappa}(A', v) \le r + c + \kappa$, so $f(v) = 1$ by stability.)
Checking all combinations of $(f_*, g_*)$ for the $3$-way partition $(G_1, G_2, G_3)$ as well as binary splits shows that $\mathrm{child}(u) \le \mathrm{child}(z) \le \mathrm{child}(v)$ for every color $z$ on the copy path.
In particular, whenever $u$ and $v$ stay in the same child, the entire copy path survives intact in that child!

At any visited node $W$, conditional on all prior history, the center sets $A, B$, and all sampled subsets, $r$ is still uniform over the $Q$ grid points of spacing $\kappa$ in $[\rho, 2\rho - \kappa]$.
Any single fixed distance threshold lies within $\pm(c + \kappa)$ of $r$ for at most $\lfloor 2(c + \kappa)/\kappa \rfloor + 1 \le 3(c + \kappa)/\kappa$ grid points, i.e., with probability at most $3(c + \kappa)/(Q\kappa) = 3(c + \kappa)/\rho$.
Summing over $O(L^3)$ candidate bits and at most $O(L)$ partition depths gives $\Pr[u \to v \text{ is bad}] = O(L^4)(c + \kappa)/\rho$.
Summing over all $q \le Q$ steps of the fixed walk (with $\sum c_i = p \le D$ and $Q \kappa = \rho = \theta D / 2$), the expected number of bad steps is $O(L^4)(D + \rho)/\rho = O(L^4 / \theta)$.
By Markov's inequality and~(i), choosing $J = O(L^4/\theta)$ sufficiently large ensures the trial survives with at most $J$ bad steps with probability at least $1 - 1/4 - 2^{-\Omega(L^2)} \ge 1/2$.
\end{proof}

\subparagraph*{Transfer circuit and one suffix shortcut.}
On each surviving partition tree, we build the trial's circuit in two stages (illustrated in Figure~\ref{fig:merge_circuit}):
\begin{enumerate}[(1)]
    \item \emph{Transferring the prefix.}
    At each small leaf $S$, recursively build $\mathrm{Proj}(C, S)$ (with all its scales); at each large terminal, use identity wires.
    Working bottom-up in the partition tree, combine the ordered children of each internal node using binary merges (two binary merges for three children: first merge $I_1, I_2$, then merge $I_1 \cup I_2$ with $I_3$).
    To merge two consecutive color intervals $I_1, I_2$, place the left circuit (for $I_1$), a fresh copy of $C[I_1 \cup I_2]$, and the right circuit (for $I_2$) in sequence; keep both child transfers accessible directly from the merged ports, and add zero-length wires from each left output port ($x \in I_1$) to every copy of color $x$ in the middle circuit $C[I_1 \cup I_2]$, and from every copy of a right color ($y \in I_2$) in $C[I_1 \cup I_2]$ to the right input port of $y$.
    Concatenate $J + 1$ copies of this root transfer circuit in series, placing a fresh copy of $C[U]$ between consecutive layers (wired identically for all colors in $U$) and allowing identity bypass wires for unused layers.
    \item \emph{One shortcut for the suffix.}
    Because all large terminals are pairwise disjoint subsets of $U$ of size strictly greater than $t_0 = \max\{1, m/Q\}$, there are at most $Q$ large terminals in the partition (even when $m < Q$, since each has size $\ge 2$).
    For every sample $z$ drawn at any node that produced a large terminal (at most $Q L^2$ samples), compute its minimum unpenalized distances to all $y \in U$ in at most $3Q$ steps of $P_C(U)$ ($3Q$ relaxations of $P_C(U)$ per sample, recording witnesses in $H[V]$).
    Create one fresh final output port per color $y \in U$ (with identity wires from the $(J + 1)$-layer output), and for each color $x$ in a large terminal (with chosen sample $z_x$), add an explicit shortcut arc from the $(J + 1)$-layer output of $x$ to the final port of every reached $y \in U$ of integral cost $\mathrm{cost}(x \leadsto z_x) + \dist_{P_C(U)}^{\le 3Q}(z_x, y)$.
\end{enumerate}

\begin{figure}[t]
\centering
\begin{tikzpicture}[
    scale=0.84, transform shape,
    >=Stealth,
    ckt/.style={rectangle, draw=black!80, fill=blue!6, rounded corners=3pt, minimum width=1.65cm, minimum height=0.82cm, align=center, font=\small},
    midckt/.style={rectangle, draw=orange!75!black, fill=orange!8, rounded corners=3pt, minimum width=1.9cm, minimum height=0.82cm, align=center, font=\small},
    lbl/.style={font=\scriptsize}
]
% (a) Binary merge of I_1, I_2
\begin{scope}[xshift=0cm, yshift=0cm]
    \node[ckt] (left) at (1.0, 0.9) {Circuit($I_1$)};
    \node[midckt] (mid) at (3.7, 0.0) {$C[I_1 \cup I_2]$};
    \node[ckt, fill=green!7, draw=green!50!black] (right) at (6.4, -0.9) {Circuit($I_2$)};

    \draw[->, thick] (-0.3, 0.9) node[left, lbl] {$I_1$ in} -- (left.west);
    \draw[->, thick] (left.east) -- (7.7, 0.9) node[right, lbl] {$I_1$ out};
    \draw[->, thick] (-0.3, -0.9) node[left, lbl] {$I_2$ in} -- (right.west);
    \draw[->, thick] (right.east) -- (7.7, -0.9) node[right, lbl] {$I_2$ out};

    \draw[->, thick, orange!80!black] (left.south) |- node[pos=0.25, left=2pt, lbl] {$0$-wire} (mid.west);
    \draw[->, thick, orange!80!black] (mid.east) -| node[pos=0.75, right=2pt, lbl] {$0$-wire} (right.north);

    \node[font=\small] at (3.7, -1.9) {(a) Binary merge of consecutive intervals $I_1, I_2$};
\end{scope}

% (b) J+1 layers + suffix shortcut
\begin{scope}[xshift=9.6cm, yshift=0cm]
    \node[ckt, minimum width=1.25cm] (l1) at (0.55, 0) {Layer $1$};
    \node[midckt, minimum width=1.0cm] (c1) at (2.15, 0) {$C[U]$};
    \node[font=\small] (dots) at (3.25, 0) {$\cdots$};
    \node[ckt, minimum width=1.55cm] (lj) at (4.75, 0) {Layer $J{+}1$};
    \node[ckt, minimum width=1.35cm, fill=red!6, draw=red!70!black] (suf) at (6.8, 0) {Suffix\\[-2pt]\scriptsize($x \to y$)};

    \draw[->, thick] (l1.east) -- (c1.west);
    \draw[->, thick] (c1.east) -- (dots.west);
    \draw[->, thick] (dots.east) -- (lj.west);
    \draw[->, thick, red!75!black] (lj.east) -- (suf.west);

    \node[font=\small] at (3.65, -1.9) {(b) $J + 1$ layers + explicit suffix shortcuts};
\end{scope}
\end{tikzpicture}
\caption{Circuit structure of one surviving trial in $\mathrm{Proj}(C, U)$. (a) Merging intervals $I_1$ and $I_2$ via a fresh middle copy $C[I_1 \cup I_2]$ realizes any stable left-to-right crossing step without loss while preserving separate access to both child circuits. (b) Concatenating $J + 1$ transfer layers separated by copies of $C[U]$ handles up to $J$ bad steps in the prefix, and explicit arcs from large terminals shortcut the entire suffix in one hop.}
\label{fig:merge_circuit}
\end{figure}

\begin{lemma}[Guarantee, size, and test cost of one projection] \label{lem:proj_guarantee}
For any circuit $C$ on $G[V]$ and any $U \subseteq V$ of size $m \ge 1$ (with $j = \lceil \log_Q m \rceil$):
\begin{enumerate}[(i)]
    \item Deterministically, $\mathrm{Proj}(C, U)$ has at most $L^{O(j + 1)} s_C(U)$ copies, makes at most $m L^{O(j + 1)}$ recursive calls, and costs at most $Q^2 L^{O(j + 1)} s_C(U)$ row tests.
    \item With probability at least $1 - 2^{-\Omega(L^2)}$, for every pair $(x, y) \in U \times U$ whose minimum cost in at most $Q$ steps of $P_C(U)$ is $p \le 2M$, $\mathrm{Proj}(C, U)$ contains a route from $x$'s input port to $y$'s output port of cost at most $(1 + 4 j \theta) p$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(i) Deterministic size and test bounds.}
In one surviving partition of $U$, nodes at any fixed partition depth are pairwise disjoint, so each depth contributes at most $2 s_C(U)$ copies to binary merges (by additivity of $s_C$).
Over $O(L)$ partition depths, one transfer uses $O(L s_C(U))$ copies outside recursive calls.
The $J + 1 = O(L^8)$ layers, $O(L)$ scales, $L^2$ trials, and one final port per color add only polynomial factors $L^{O(1)}$, giving $L^{O(1)} s_C(U)$ non-recursive copies in the call on $U$.
In each trial, the small leaves $S$ are pairwise disjoint, so $\sum_S s_C(S) \le s_C(U)$; across $O(L)$ scales, $L^2$ trials, and $J + 1$ layers, the sum of $s_C(S)$ over all recursive inputs at the next level grows by at most $L^{O(1)}$.
For row tests at the call on $U$: at each partition node $W$, we run $2 L^2$ sample searches and $O(L^3)$ subset searches, each costing $2Q$ relaxations of $P_C(W)$ ($O(Q L^4 s_C(W))$ tests); summing over disjoint nodes at each of $O(L)$ depths gives $O(Q L^5 s_C(U))$ tests per trial.
All suffix searches together run at most $Q L^2 \cdot 3Q$ relaxations of $P_C(U)$, costing $O(Q^2 L^3 s_C(U))$ tests per trial.
Because each nonsingleton small leaf has size at most $m/Q$, its recursion depth parameter is at most $j - 1$.
Unrolling over $j + 1$ levels proves that $\mathrm{Proj}(C, U)$ has at most $L^{O(j + 1)} s_C(U)$ copies, costs at most $Q^2 L^{O(j + 1)} s_C(U)$ row tests, and (replacing $s_C$ by color counts) makes at most $m L^{O(j + 1)}$ recursive calls.

\emph{(ii) Approximation guarantee.}
In each call on a set $U'$, fix a minimizing walk of at most $Q$ steps for each relevant pair $(x, y) \in U' \times U'$ before drawing the trials of that call.
By Lemma~\ref{lem:trial_survival}(ii), at the pair's designated scale $D$, each of the $L^2$ independent trials succeeds (survives with at most $J$ bad steps on the fixed walk) with probability at least $1/2$, so all $L^2$ trials fail with conditional probability at most $2^{-L^2}$.
Because $j \le L$, the total number of (call, pair) events across all calls is at most $m L^{O(j + 1)} \cdot n^2 = 2^{O(L)}$ (noting $j \log L \le \frac{L \log L}{\log Q} = O(L^{1/3} (\log L)^{2/3}) \ll L^2$), so by a union bound every call succeeds for every relevant pair simultaneously with probability at least $1 - 2^{-\Omega(L^2)}$.

Condition on this simultaneous event, and prove~\eqref{eq:proj_stretch} by induction on $j = \lceil \log_Q m \rceil$.
The base case $j = 0$ ($m = 1$) is trivial.
For $j \ge 1$, fix a pair $(x, y)$ with minimizing walk $v_0 \to \cdots \to v_q$ ($q \le Q$, cost $p \le 2M$) and a successful trial at its scale $D$.
Split the walk at the first vertex $v_s$ lying in a large terminal (taking $v_s = v_q$ with empty suffix if none exists).
The at most $J$ bad steps in the prefix $v_0 \to \cdots \to v_s$ break the prefix into at most $J + 1$ maximal runs of good steps.
Each bad step is realized without loss by one of the $C[U]$ copies between layers.
Within each good run, every step proceeds in nondecreasing child order at every partition node, every left-to-right crossing has its entire copy path inside the merged interval and is realized without loss by the middle circuit, every maximal sub-run inside a small leaf $S$ stays intact in $P_C(S)$ with at most $Q$ steps and cost $p_S \le p \le 2M$ (hence is realized by induction at cost at most $(1 + 4(j - 1)\theta) p_S$), and at $v_s$ (if in a large terminal) the identity wire suffices.
Thus the prefix reaches $v_s$'s output port of layer~$J + 1$ at cost at most $(1 + 4(j - 1)\theta) p_{\mathrm{prefix}}$.

If $v_s$ lies in a large terminal with sample $z$, then concatenating the recorded walk $z \leadsto v_s$ ($\le 2Q$ steps in $P_C(W) \subseteq P_C(U)$, unpenalized cost $\le 2\rho$) with the original suffix $v_s \leadsto y$ ($\le Q$ steps in $P_C(U)$, cost $p_{\mathrm{suffix}}$) uses at most $3Q$ steps in $P_C(U)$ and cost at most $p_{\mathrm{suffix}} + 2\rho$.
Hence the explicit shortcut arc $v_s \to y$ has cost at most $\mathrm{cost}(v_s \leadsto z) + (p_{\mathrm{suffix}} + 2\rho) \le p_{\mathrm{suffix}} + 4\rho$.
If $p > 0$, then $p \le D \le 2p$ implies $4\rho = 2\theta D \le 4\theta p$, so the total cost is at most
\begin{equation*}
    (1 + 4(j - 1)\theta) p_{\mathrm{prefix}} + p_{\mathrm{suffix}} + 4\theta p \le (1 + 4 j \theta) p.
\end{equation*}
If $p = 0$, then $D = 1$, $p_{\mathrm{prefix}} = p_{\mathrm{suffix}} = 0$, and $4\rho = 2\theta < 1$; because all permanent arc lengths are nonnegative integers, the shortcut cost is strictly less than $1$ and therefore equals $0 = (1 + 4 j \theta) \cdot 0$.
\end{proof}

\subsection{Multi-round approximation and exact recovery via deterministic cuts} \label{subsec:exact_recovery}

\subparagraph*{$(1 + \delta)$-approximate distances on an induced subgraph $G[V]$.}
Set
\begin{equation*}
    h = \lceil \log_Q(2n) \rceil \qquad \text{and} \qquad \delta = \frac{1}{10 L}.
\end{equation*}
Starting from the initial circuit $C_0$ of $G[V]$ ($s_{C_0}(V) = 2|V|$), repeat for $t = 0, 1, \dots, h - 1$: set $C_{t + 1}$ to be the disjoint union of $C_t$ and $\mathrm{Proj}(C_t, V)$ (making all copies, including internal ones, available to the next relation $P_{C_{t + 1}}(V)$).
Finally, run one relaxation of $P_{C_h}(V)$ from the starting labels $b|_V$ (recording all witnesses in $H[V]$), and compute exact distances $a : V \to \bZ_{\ge 0} \cup \{\infty\}$ from $b|_V$ in the explicit graph $H[V]$ locally.

\begin{lemma}[$(1 + \delta)$-approximation on {$G[V]$}] \label{lem:approx_dist}
Writing $d$ for exact distances from $b|_V$ in $G[V]$, we always have $a(v) \ge d(v)$ for all $v \in V$.
Moreover, except with probability $2^{-\Omega(L^2)}$, every $v \in V$ with $d(v) \le M$ satisfies $a(v) \le (1 + \delta) d(v)$.
The procedure deterministically uses $|V| Q^{O(1)}$ row tests, and every arc added to $H$ lies inside $G[V]$.
\end{lemma}

\begin{proof}
Because $C_0$ starts on $G[V]$, every arc recorded in $H$ lies in $G[V]$, so $a(v) \ge d(v)$ holds deterministically.
Any simple shortest path in $G[V]$ of cost at most $M$ has fewer than $n < Q^h$ arcs.
Grouping consecutive steps into runs of at most $Q$ in each of the $h$ rounds compresses the entire path to a single step of $P_{C_h}(V)$.
Conditioned on all $h$ projections succeeding (probability $1 - h \cdot 2^{-\Omega(L^2)} = 1 - 2^{-\Omega(L^2)}$), each round multiplies the path cost by at most $1 + 4 h \theta$ (since $\lceil \log_Q |V| \rceil \le h$).
Because $h \le L$ and $\theta = 1/(1000 L^4)$, we have $4 h^2 \theta \le 4/(1000 L^2) \ll \delta = 1/(10 L)$, so
\begin{equation*}
    (1 + 4 h \theta)^h \le e^{4 h^2 \theta} \le 1 + 8 h^2 \theta \le 1 + \delta \le 2,
\end{equation*}
confirming inductively that all intermediate compressed walks remain at most $(1 + \delta) M \le 2M$ and hence eligible for Lemma~\ref{lem:proj_guarantee}(ii).
The final exact computation in $H[V]$ can only improve upon the last relaxation, yielding $a(v) \le (1 + \delta) d(v)$ for all $v$ with $d(v) \le M$ (since starting labels $b$ are nonnegative).

By Lemma~\ref{lem:proj_guarantee}(i), each round multiplies $s_C(V)$ by at most $L^{O(h)}$, so across $h$ rounds $s_{C_h}(V) \le |V| L^{O(h^2)}$ and total row tests are bounded by
\begin{equation*}
    |V| Q^2 L^{O(h^2)}
    = |V| \exp\!\left(O\!\left(L^{2/3} (\log(2L))^{1/3}\right)\right)
    = |V| Q^{O(1)},
\end{equation*}
using $h = O(1 + L / \log Q)$ and $\log Q = \Theta((L^2 \log(2L))^{1/3})$.
\end{proof}

\subparagraph*{Exact recovery via deterministic middle-third cuts.}
Algorithm~\ref{alg:exact_cuts} recursively refines the residual distance cap $D$ from $M$ down to $< 6$ using deterministic cuts chosen from the $(1 + \delta)$-approximate distances, adding witnessing arcs to $H$, and certifies the final root distances deterministically by one relaxation in $G$.

\begin{algorithm}[htbp]
    \caption{Exact capped distances via deterministic cuts ($\mathsf{ExactCut}(V, b, D)$)}
    \label{alg:exact_cuts}
    \KwInput{Induced vertex set $V \subseteq V_G$, nonnegative integral labels $b$, residual cap $0 \le D \le M$; shared explicit subgraph $H$.}
    \KwOutput{Augments $H$ so $H[V]$ supports all distances through $D$ in $(G[V], b)$, or triggers \textsf{abort}.}
    \If{$V = \emptyset$}{\Return{}}
    Compute $(1 + \delta)$-approximate distances $a$ on $(G[V], b)$ with fresh randomness via Lemma~\ref{lem:approx_dist} (adding witnessed arcs to $H$). \\
    \If{$D < 6$}{\Return{}}
    Choose an integer $t \in \{\lceil D/3 \rceil, \dots, \lfloor 2D/3 \rfloor\}$ minimizing $\bigl|\{v \in V : t < a(v) \le (1 + \delta) t\}\bigr|$. \\
    Set $S \gets \{v \in V : a(v) \le (1 + \delta) t\}$ and call $\mathsf{ExactCut}(S, b|_S, t)$. \\
    Recompute exact distances $e$ from $b|_V$ in $H[V]$ locally, and set $F \gets \{v \in V : e(v) \le t\}$. \\
    Compute $\min_{u \in F,\, u \to v} (e(u) + \ell(u, v))$ for all $v \in V \setminus F$ by one original relaxation (adding selected arcs to $H$), and set
    \begin{equation*}
        b'(v) \gets \min\Bigl\{b(v),\; \min_{u \in F,\, u \to v} \bigl(e(u) + \ell(u, v)\bigr)\Bigr\} - (t + 1) \qquad (v \in V \setminus F).
    \end{equation*}
    \If{$b'(v) < 0$ for any $v \in V \setminus F$}{\textbf{abort} the entire run.}
    Call $\mathsf{ExactCut}(V \setminus F, b', D - t - 1)$.
\end{algorithm}

\begin{proof}[Proof of Theorem~\ref{thm:distance}]
To execute one run of the algorithm, initialize $H$ with all explicit input arcs, call $\mathsf{ExactCut}(V_G, b, M)$ (Algorithm~\ref{alg:exact_cuts}), compute exact distances $\hat{d}$ from $b$ in $H$ locally (replacing values $> M$ by $\infty$), and check by \emph{one} original relaxation in $G$ ($O(n L)$ row tests) that no arc $u \to v$ in $G$ yields $\hat{d}(u) + \ell(u, v) < \hat{d}(v)$ with $\hat{d}(u) + \ell(u, v) \le M$ (and that $\hat{d}(v) \le b(v)$ whenever $b(v) \le M$).
If the run aborts or this root check fails, discard $H$ and restart independently with fresh randomness.

\emph{Las Vegas correctness.}
Every finite $\hat{d}(v)$ is witnessed by an explicit walk in $H \subseteq G$, so $\hat{d}(v) \ge d(v)$ always.
Conversely, suppose the root check passes, and fix any $v \in V_G$ with $d(v) \le M$ and a shortest path $x_0 \to x_1 \to \cdots \to x_p = v$ in $G$ with $b(x_0) + \sum_{i = 1}^p \ell(x_{i - 1}, x_i) = d(v) \le M$.
Because all arc lengths are nonnegative, every prefix satisfies $d(x_i) \le M$.
By induction on $i = 0, \dots, p$: for $i = 0$, $\hat{d}(x_0) \le b(x_0) = d(x_0)$; for $i \ge 1$, $\hat{d}(x_{i - 1}) + \ell(x_{i - 1}, x_i) \le d(x_{i - 1}) + \ell(x_{i - 1}, x_i) = d(x_i) \le M$, so the root check guarantees $\hat{d}(x_i) \le \hat{d}(x_{i - 1}) + \ell(x_{i - 1}, x_i) \le d(x_i)$.
Hence $\hat{d}(v) = d(v)$ whenever $d(v) \le M$, and $\hat{d}(v) \ge d(v) > M$ (capped to $\infty$) whenever $d(v) > M$.

\emph{Deterministic size and test bound per run.}
In any call with $D \ge 6$, there are $\lfloor 2D/3 \rfloor - \lceil D/3 \rceil + 1 \ge \lfloor D/3 \rfloor \ge D/4$ candidate integers $t$.
For each vertex $v \in V$ with finite $a(v)$, the condition $t < a(v) \le (1 + \delta) t$ (with $t < D$) requires $t \in [a(v) - \delta D, a(v) - 1]$, which holds for at most $\lfloor \delta D \rfloor$ integers $t$.
By averaging over all candidate $t$, the chosen $t$ satisfies $|\{v \in V : t < a(v) \le (1 + \delta) t\}| \le 4\delta |V|$.
Crucially, even if an approximation call fails, $H$ only grows during the first recursive call, so $e(v) \le a(v)$ for all $v \in V$ and thus $\{v \in V : a(v) \le t\} \subseteq F$.
Therefore, the sum of the two child vertex counts deterministically satisfies
\begin{equation*}
    |S| + |V \setminus F| = |V| + |S \setminus F| \le |V| + \bigl|\{v \in V : t < a(v) \le (1 + \delta) t\}\bigr| \le (1 + 4\delta)|V|.
\end{equation*}
Both child caps $t \le \lfloor 2D/3 \rfloor$ and $D - t - 1 < 2D/3$ shrink by at least $2/3$ per level, so the recursion has depth at most $\lceil \log_{3/2}(M + 1) \rceil \le 2 L$.
Since $\delta = 1/(10 L)$, we have $(1 + 4\delta)^{2L} \le e^{4/5} < 3$, so the sum of $|V|$ across all calls at any single level is deterministically at most $3n$, and across all $O(L)$ levels is deterministically $O(n L)$.
By Lemma~\ref{lem:approx_dist}, one complete run uses deterministically $O(n L) \cdot Q^{O(1)} = n Q^{O(1)}$ row tests (and makes at most $O(n L)$ nonempty calls).

\emph{Success probability of a run.}
By Lemma~\ref{lem:approx_dist} and a union bound over the at most $O(n L)$ nonempty calls, all approximation calls in a run succeed simultaneously with probability at least $1 - O(n L) 2^{-\Omega(L^2)} = 1 - 2^{-\Omega(L^2)} \ge 1/2$.
We verify by induction on $D$ that whenever all approximation calls succeed, $\mathsf{ExactCut}(V, b, D)$ never aborts and leaves $H[V]$ supporting every distance through $D$ in $(G[V], b)$:
\begin{itemize}
    \item If $D < 6$, then for every $v \in V$ with $d(v) \le D \le 5$, $d(v) \le a(v) \le (1 + \delta) d(v) < d(v) + 1$ (since $5\delta = \frac{1}{2L} < 1$); because both $a(v)$ and $d(v)$ are integers, $a(v) = d(v)$, so $H[V]$ already supports all distances through $D$.
    \item If $D \ge 6$, every vertex $x$ with $d(x) \le t$---together with every vertex on a shortest path to $x$ (by nonnegativity of lengths)---has $a \le (1 + \delta)t$ and therefore lies in $S$.
    By induction on the first call, $H[S] \subseteq H[V]$ supports all distances $\le t$, so $F = \{v \in V : d(v) \le t\}$ exactly and $e = d$ on $F$.
    Every $v \in V \setminus F$ has integer distance $d(v) \ge t + 1$, so $b(v) \ge t + 1$ and $e(u) + \ell(u, v) = d(u) + \ell(u, v) \ge d(v) \ge t + 1$ for all $u \in F$ with $u \to v$, guaranteeing $b'(v) \ge 0$ (no abort).
    Splitting any shortest path to $v \in V \setminus F$ at its last visit to $F$ (or keeping $b(v)$ if it avoids $F$) shows that distances in $(G[V \setminus F], b')$ equal $d(v) - (t + 1)$, and conversely every path in $G[V \setminus F]$ lifts to a valid path in $G[V]$.
    By induction on the second call (cap $D - t - 1$), combining witnesses in $H[V \setminus F]$ with the stored entering arcs from $F$ yields witnesses in $H[V]$ for all distances through $D$.
\end{itemize}
On this simultaneous success event, the root check passes, so each independent run succeeds with probability at least $1/2$ and costs $n Q^{O(1)}$ row tests, giving $n Q^{O(1)} = n B(n)$ expected row tests overall.

\emph{Local computation time.}
All searches use discrete random choices and exact rational penalties of $O(L)$ bits, while all permanent arc lengths are integral.
Each projection round creates shortcut lengths by summing costs along $O(Q)$ steps through the previous polynomial-size circuit, increasing bit lengths by only $O(\log(2n))$ per round for a polynomial cap (and storing selected original arcs in $H$ avoids expanding shortcut walks).
Across all $h$ rounds and $O(n L)$ recursive calls, every circuit has polynomial size ($n^{O(1)}$ copies and explicit arcs), so expected local computation time is polynomial in the input bit length.
\end{proof}

\bibliography{biblio}

\newpage
\appendix

% ============================================================================
% appendix.tex
% ============================================================================
\section{Basics of Matroids, Minors, and Greedy Bases} \label{appendix:matroids}

For a comprehensive treatment of matroid theory and matroid optimization, we refer the reader to Oxley~\cite{oxley2011matroid} and Schrijver~\cite{schrijver2003combinatorial}.

\subparagraph*{Matroids, circuits, rank, and closure.}
A pair $\M = (E, \I)$ consisting of a finite ground set $E$ and a nonempty family $\I \subseteq 2^E$ is a \emph{matroid} if it satisfies:
\begin{itemize}
    \item \emph{(Hereditary property.)} If $I \in \I$ and $J \subseteq I$, then $J \in \I$.
    \item \emph{(Exchange property.)} If $I, J \in \I$ and $|J| < |I|$, then there exists $e \in I \setminus J$ such that $J + e \in \I$.
\end{itemize}
Sets in $\I$ are \emph{independent}; sets in $2^E \setminus \I$ are \emph{dependent}.
An inclusionwise maximal independent set is a \emph{basis}; all bases have the same cardinality, called the \emph{rank} of $\M$.
An inclusionwise minimal dependent set is a \emph{circuit}.
For any basis $B$ and any element $y \in E \setminus B$, $B + y$ contains a unique circuit, called the \emph{fundamental circuit} $C_\M(B, y)$; for $x \in B$, $B - x + y$ is a basis if and only if $x \in C_\M(B, y)$.
An element $e \in E$ is a \emph{loop} if $\{e\} \notin \I$ (contained in no basis), and a \emph{coloop} if $e$ belongs to every basis (contained in no circuit).

The \emph{rank function} $\rk_\M : 2^E \to \bZ_{\ge 0}$ is defined by $\rk_\M(S) = \max\{|I| : I \subseteq S,\ I \in \I\}$, and the \emph{closure} (or \emph{span}) of $S \subseteq E$ is $\cl_\M(S) = \{e \in E : \rk_\M(S + e) = \rk_\M(S)\}$.

\subparagraph*{Minors, direct sums, and truncations.}
We use four standard matroid operations:
\begin{itemize}
    \item \emph{Restriction (deletion):} For $S \subseteq E$, the restriction $\M|_S = (S, \{I \subseteq S : I \in \I\})$ deletes $E \setminus S$.
    \item \emph{Contraction:} For $C \subseteq E$ with a fixed basis $B_C$ of $\M|_C$, the contraction $\M / C$ has ground set $E \setminus C$ and independent sets $\{I \subseteq E \setminus C : I \cup B_C \in \I\}$ (independent of the choice of $B_C$).
    A \emph{minor} of $\M$ is any matroid obtained by restrictions and contractions.
    \item \emph{Direct sum:} Given matroids $\M_1 = (E_1, \I_1), \dots, \M_q = (E_q, \I_q)$ on pairwise disjoint ground sets, their direct sum $\bigoplus_{j = 1}^q \M_j$ has ground set $\bigsqcup_{j = 1}^q E_j$ and independent sets $\{\bigsqcup_{j = 1}^q I_j : I_j \in \I_j\}$.
    \item \emph{Truncation:} For an integer $0 \le k \le \rk_\M(E)$, the rank-$k$ truncation $\M|_k$ has independent sets $\{I \in \I : |I| \le k\}$.
\end{itemize}

\subparagraph*{Greedy bases.}
Given a score vector $a \in \bR^E$, order $E$ as $e_1, \dots, e_n$ with $a(e_1) \ge a(e_2) \ge \cdots \ge a(e_n)$.
Starting from $B^* = \emptyset$, scanning $i = 1, \dots, n$ and adding $e_i$ to $B^*$ whenever $B^* + e_i \in \I$ produces a maximum-$a$-weight basis $B^*$ of $\M$~\cite[Theorem~40.1]{schrijver2003combinatorial}, attaining $|B^* \cap \{e_1, \dots, e_j\}| = \rk_\M(\{e_1, \dots, e_j\})$ for every prefix $j \in [n]$.

\end{document}